\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=6.8in,textheight=9.10in,headsep=.50in,centering]{geometry}
\usepackage{lmodern,amssymb,amsthm,mathtools,booktabs,needspace}
\usepackage[shortlabels]{enumitem}
\usepackage{tikz}
\usepackage[pdfencoding=auto,bookmarksdepth=2]{hyperref}
\hypersetup{
 pdftitle={The critical dimension for axially symmetric stable cones in the fractional one-phase problem},
 pdfkeywords={fractional Laplacian, one-phase problem, stable cone, axial symmetry, second variation}}

\renewcommand{\baselinestretch}{1.20}
\allowdisplaybreaks[1]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}{Proposition}[section]
\newtheorem{corollary}{Corollary}[section]
\theoremstyle{definition}
\newtheorem{definition}{Definition}[section]
\newtheorem{remark}{Remark}[section]
\newtheorem{example}{Example}[section]
\numberwithin{equation}{section}

\DeclareMathOperator{\PV}{PV}
\DeclareMathOperator{\dist}{dist}
\newcommand{\R}{\mathbb R}
\newcommand{\Sph}{\mathbb S}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ind}{\mathbf 1}

\newcommand{\HH}{\R^{n+1}_+}

\title[Axially symmetric stable cones]{The critical dimension for axially symmetric stable cones
in the fractional one-phase problem}

\author[J. Jin]{Jiaming Jin}
\address{School of Mathematics and Computer Sciences,
	Nanchang University, Nanchang 330031, China.}
\email{jinjiaming@ncu.edu.cn}

\author[M. Zhao]{Mingfeng Zhao}
\address{School of Mathematics, Southwestern University of Finance
	and Economics, Chengdu, China.}
\email{mingfengzhao@swufe.edu.cn}


\begin{document}

\begin{abstract}
In this paper we study the axially symmetric stable cones of the
fractional one-phase problem for any given $0<s<1$. Under the
assumption that the positive set is locally on one side of a
$C^{2,\alpha}$ graph away from the origin, we prove that in
dimensions three through six the only nonzero axially symmetric
stable cones are the half-space solutions. On the other hand, in
dimension seven we construct a nonflat axially symmetric cone and
prove its stability with respect to arbitrary smooth compactly
supported variations. 
\end{abstract}
\maketitle

\tableofcontents

\section{Introduction}\label{sec:intro}

One of the fundamental problems in the regularity theory of free boundaries
is to determine the least dimension in which a stable solution can have a
singular free boundary. For the classical one-phase problem introduced by
Alt and Caffarelli~\cite{AC}, rigidity results in low dimensions were
obtained by Caffarelli, Jerison and Kenig~\cite{CJK} and by Jerison and
Savin~\cite{JS}. On the other hand, De Silva and Jerison~\cite{DJ}
constructed a singular energy minimizing cone in dimension seven.
More recently, Firester, Tsiamis and Wang~\cite[Theorem~1.1]{FTW}
established the strict stability of a family of classical one-phase cones
in dimensions greater than or equal to seven. They also discussed the
corresponding fractional problem for $s$ close to one
in~\cite[Section~1.2]{FTW}.

In view of the extension theorem of Caffarelli and
Silvestre~\cite{CS}, the fractional one-phase problem can be formulated
as a weighted variational problem in the upper half-space, with the free
boundary lying on its boundary hyperplane. This problem was studied by
Caffarelli, Roquejoffre and Sire~\cite{CRS}. For the regularity of flat and
Lipschitz free boundaries, we refer to De Silva and Roquejoffre~\cite{DR},
De Silva and Savin~\cite{DSflat,DSlips}, and De Silva, Savin and
Sire~\cite{DSS}. The properties of minimizers and their singular sets
were investigated by Engelstein, Kauranen, Prats, Sakellaris and
Sire~\cite{EKPSS}.

Fern\'andez-Real and Ros-Oton~\cite[Theorem~1.2]{FRRO} obtained a
necessary condition for stability on the free boundary. They proved
that stable cones are one-dimensional in dimension two and, under
the assumption of axial symmetry, in dimensions at most five
\cite[Corollary~1.6 and Theorem~1.7]{FRRO}. They conjectured the same
conclusion up to dimension six without any symmetry assumption
\cite[Conjecture~1.8]{FRRO}. They also considered a family of
axially symmetric cones bounded by two sheets. They derived a necessary condition
using radial perturbations and suggested that these cones are stable
in dimensions at least seven~\cite[Sections~1.4 and~7]{FRRO}.

In this paper we prove rigidity in dimension six under axial symmetry
and establish stability in dimension seven for the above family.
Throughout the paper $n$ denotes the dimension of the space in which
the trace is defined. The extension therefore has $n+1$ variables.

\subsection{The problem and the notion of stability}

Let $0<s<1$, $\Lambda>0$, $n\geq3$ and $x=(x',t)\in\R^{n-1}\times\R$.
For a nonnegative function $u\in H^s_{\rm loc}(\R^n)$ with
\begin{align*}
 [u]_{C^s(\R^n)}:=\sup_{x\ne z}\frac{|u(x)-u(z)|}{|x-z|^s}<\infty ,
\end{align*}
we write $\Omega=\{u>0\}$ and $\delta(x)=\dist(x,\partial\Omega)$.
Our normalization of the fractional Laplacian is
\begin{align}\label{eq:lap}
 (-\Delta)^s u(x)
 &=c_{n,s}\,\PV\int_{\R^n}\frac{u(x)-u(z)}{|x-z|^{n+2s}}\dd z,
 \qquad c_{n,s}:=\frac{4^s s\,\Gamma(n/2+s)}{\pi^{n/2}\Gamma(1-s)} .
\end{align}
We write $c=c_{n,s}$ and consider the free boundary problem
\begin{align}\label{eq:problem}
 \begin{cases}
 (-\Delta)^s u=0 &\textnormal{in }\Omega,\\
 u=0 &\textnormal{in }\R^n\setminus\Omega,\\[2pt]
 \displaystyle\lim_{\Omega\ni x\longrightarrow x_0}
 \frac{u(x)}{\delta(x)^s}=q
 &\textnormal{for all }x_0\in\partial\Omega\setminus\{0\},
 \end{cases}
 \qquad q:=\frac{\Lambda}{\Gamma(1+s)}.
\end{align}
The principal value in \eqref{eq:lap} is taken by deleting the ball
$|x-z|\leq\epsilon$ and letting $\epsilon\longrightarrow0^+$.
The boundary constant is the one in \cite[Proposition~2.1]{FRRO}.
For a unit vector $e$, the half-space solution is
$u(x)=q(x\cdot e)_+^s$, where $r_+=\max\{r,0\}$.
Indeed, $\delta(x)=x\cdot e$ in $\{x\cdot e>0\}$, and the
$s$-harmonicity follows from \cite[Lemma~2.6]{FRRO}.
To check the H\"older bound, assume $a\geq b$. The function
$v\mapsto (v+h)^s-v^s$ is decreasing for $v>0$ and $h>0$, since
$s((v+h)^{s-1}-v^{s-1})<0$. With $v=b_+$ and $h=a_+-b_+$,
continuity at zero gives
\begin{align*}
 0\leq a_+^s-b_+^s\leq (a_+-b_+)^s\leq |a-b|^s .
\end{align*}
Thus $|u(x)-u(z)|\leq q|(x-z)\cdot e|^s\leq q|x-z|^s$.
Since the half-space is a regular cone and the profile has degree
$s<2s$, \cite[Proposition~2.7]{TTV} applied with a cutoff equal to one
on $B_R$ gives $u\in H^s(B_R)$ for every $R>0$.

For $\Psi\in C_c^\infty(\R^n;\R^n)$ and $|\tau|$ small, let
\begin{align*}
 T_\tau(x):=x+\tau\Psi(x),\qquad
 u_\tau(x):=u(T_\tau(x)),\qquad
 Df:=f(x)-f(z).
\end{align*}
Since the energy of a cone may be infinite, we take the difference of
the energy densities before integration and define
\begin{align}\label{eq:relative}
 \begin{split}
 E_\Psi(\tau)&:=\frac c2\iint_{\R^n\times\R^n}
 \frac{|Du_\tau|^2-|Du|^2}{|x-z|^{n+2s}}\dd x\dd z,\\
 P_\Psi(\tau)&:=\Lambda^2\int_{\R^n}
 \big(\ind_{\{u_\tau>0\}}-\ind_\Omega\big)\dd x,\\
 F_\Psi(\tau)&:=E_\Psi(\tau)+P_\Psi(\tau).
 \end{split}
\end{align}
Here $\ind_E$ denotes the characteristic function of $E$.
The notation $Df$ in a double integral always means a difference
at two points. We use $\nabla f$ for a spatial derivative.
Notice the sign of the motion of the positive set. If $x_\tau$
satisfies $T_\tau(x_\tau)=x_0$ for a fixed $x_0\in\partial\Omega$,
then $x_\tau\in\partial\{u_\tau>0\}$ and
\begin{align*}
 x_\tau+\tau\Psi(x_\tau)=x_0
 \quad\Longrightarrow\quad
 \left.\frac{\dd x_\tau}{\dd\tau}\right|_{\tau=0}=-\Psi(x_0).
\end{align*}
This sign will enter the first variation of the volume. We justify
\eqref{eq:relative} in \textbf{Section~\ref{sec:relative}}.

\begin{definition}\label{def:stable}
Following \cite[(2.3)--(2.4)]{FRRO}, we call a solution $u$ of
\eqref{eq:problem} stationary if $F_\Psi'(0)=0$
for every $\Psi\in C_c^\infty(\R^n;\R^n)$. It is \emph{stable} if
for every such $\Psi$ the integrals in \eqref{eq:relative} converge
absolutely near $\tau=0$, both variations exist and
\begin{align*}
 F_\Psi'(0)=0\qquad\textnormal{and}\qquad F_\Psi''(0)\geq0 .
\end{align*}
We call $u$ a \emph{cone} if $u(rx)=r^s u(x)$ for all $x\in\R^n$
and $r>0$. A cone is \emph{flat} if it is a half-space solution.
It is \emph{axially symmetric} if in some orthonormal coordinates
\begin{align*}
 u(Qx',t)=u(x',t)\qquad\textnormal{for all }Q\in O(n-1).
\end{align*}
\end{definition}

By a positive set of class $C^{2,\alpha}$ away from the origin we
mean that, near each point of $\partial\Omega\setminus\{0\}$,
$\Omega$ coincides with one side of a $C^{2,\alpha}$ graph, for
some fixed $0<\alpha<1$. We do not assume that
$\Omega\cap\Sph^{n-1}$ is connected. Axial symmetry imposes no
condition on the dependence of $u$ on the sign of $t$.

\subsection{Main results}

The following is our first main result on the classification of
axially symmetric stable cones of problem \eqref{eq:problem}.

\begin{theorem}\label{thm:rigidity}
Let $0<s<1$, $\Lambda>0$ and $3\leq n\leq6$. Let $u$ be a nonzero
axially symmetric stable cone of \eqref{eq:problem} in the sense of
\textbf{Definition~\ref{def:stable}}. Suppose that $\Omega$ is of
class $C^{2,\alpha}$ away from the origin. Then for some
$\sigma\in\{-1,1\}$ we have
\begin{align*}
 u(x',t)=\frac{\Lambda}{\Gamma(1+s)}(\sigma t)_+^s
 \qquad\textnormal{for all }(x',t)\in\R^{n-1}\times\R
\end{align*}
in the coordinates of axial symmetry.
\end{theorem}

On the other hand, the conclusion of \textbf{Theorem~\ref{thm:rigidity}}
does not hold when $n=7$. In order to state our second main
result, for any given $0<b<1$ let
\begin{align*}
 C_b:=\{x\in\R^7:\,|t|<b|x|\},\qquad D_b:=C_b\cap\Sph^6,
 \qquad\mathcal G:=O(6)\times O(1).
\end{align*}
The action of $\mathcal G$ is given by $(x',t)\mapsto(Qx',\pm t)$,
where $Q\in O(6)$. Since $|x|^2=|x'|^2+t^2$, we have
\begin{align*}
 |t|<b|x|\quad\Longleftrightarrow\quad
 (1-b^2)t^2<b^2|x'|^2\quad\Longleftrightarrow\quad
 |x'|>\frac{\sqrt{1-b^2}}{b}|t|.
\end{align*}
Consequently, for the cone $C_{b_s}$ in the following theorem, the
parameter $\beta_{7,s}$ in~\cite[Section~1.4]{FRRO} is given by
$\beta_{7,s}=\sqrt{1-b_s^2}/b_s$.

\Needspace{17\baselineskip}
\begin{theorem}\label{thm:main}
For any $0<s<1$, there exists some $b_s\in(0,1)$ such that for
each $\Lambda>0$, problem~\eqref{eq:problem} admits a nonnegative
solution $u$ with the following properties.
\begin{enumerate}[(I)]
 \item The positive set of $u$ is the nonflat cone $C_{b_s}$. Moreover,
 \begin{align*}
 u(rx)=r^s u(x)\quad\textnormal{for all }r>0,\qquad
 u(gx)=u(x)\quad\textnormal{for all }g\in\mathcal G,\quad x\in\R^7.
 \end{align*}
 \item We have $u\in H^s_{\rm loc}(\R^7)$ and
 \begin{align*}
 [u]_{C^s(\R^7)}:=\sup_{x\ne z}\frac{|u(x)-u(z)|}{|x-z|^s}<\infty .
 \end{align*}
 Furthermore, near each point of $\partial C_{b_s}\setminus\{0\}$,
 $u/\delta^s$ extends smoothly up to the boundary from inside $C_{b_s}$.
 \item The solution $u$ is stable. More precisely, the first and second
 variations exist and satisfy
 \begin{align*}
 F_\Psi'(0)=0\qquad\textnormal{and}\qquad F_\Psi''(0)\geq0
 \qquad\textnormal{for all }\Psi\in C_c^\infty(\R^7;\R^7).
 \end{align*}
\end{enumerate}
\end{theorem}

As a consequence of \textbf{Theorems~\ref{thm:rigidity} and~\ref{thm:main}},
we obtain the following corollary.

\begin{corollary}\label{cor:threshold}
For every $0<s<1$ and $\Lambda>0$, the least dimension $n\geq3$
in which there exists a nonzero nonflat axially symmetric stable
cone of \eqref{eq:problem} with positive set of class $C^{2,\alpha}$
away from the origin is seven.
\end{corollary}

\begin{proof}
By \textbf{Theorem~\ref{thm:rigidity}} the dimension must be at
least seven. The cone of \textbf{Theorem~\ref{thm:main}} is invariant
under $O(6)$ in the first six coordinates. Its positive set is
\begin{align*}
 -\frac{b_s}{\sqrt{1-b_s^2}}|x'|<t<
  \frac{b_s}{\sqrt{1-b_s^2}}|x'| .
\end{align*}
At every nonzero boundary point we have $x'\ne0$. The two graphs are smooth
and disjoint there, and the positive set lies locally on one side
of the corresponding graph. Hence the nonflat cone given by
\textbf{Theorem~\ref{thm:main}} satisfies all the assumptions of
the corollary.
\end{proof}

\begin{remark}
The variations in both theorems are arbitrary. In particular, they
need not preserve the axis and their supports may contain the origin.
The example in \textbf{Theorem~\ref{thm:main}} has the additional
symmetry $u(x',t)=u(x',-t)$. Its minimality is not asserted.
\end{remark}

\begin{remark}
By \textbf{Corollary~\ref{cor:opening}}, we also obtain
\begin{align}\label{eq:limit-intro}
 \lim_{s\longrightarrow0^+} b_s=b_0,\qquad
 15b_0-10b_0^3+3b_0^5=4,\qquad 0<b_0<\frac{29}{100}.
\end{align}
In particular, the measure of the limiting belt $D_{b_0}$ is one
half of the surface measure of $\Sph^6$.
\end{remark}

\subsection{Outline of the proofs}

By \cite[Theorem~1.7]{FRRO}, it suffices to establish the
one-dimensional symmetry in \textbf{Theorem~\ref{thm:rigidity}}
when $n=6$. Let $V$ be the extension of $u$, $\rho=|x'|$ and
$R=(|x'|^2+t^2+y^2)^{1/2}$, where $y>0$ is the extension variable.
The stability inequality in \cite[Proposition~6.1]{FRRO}
contains the weight $\rho^{-2}$. We keep the factor $R^2/\rho^2$ when separating
the radial and angular integrals. In dimension six the radial
quotient for our logarithmic cutoffs tends to $4$, precisely the
coefficient in the stability inequality. Thus the integral of
$(R^2/\rho^2-1)V_\rho^2$ on the unit upper hemisphere with the
extension weight must vanish. Since $R^2/\rho^2>1$ whenever
$y>0$ and $\rho>0$, we obtain $V_\rho=0$.

The main difficulty in the proof of \textbf{Theorem~\ref{thm:main}}
arises from the singularity of $\nabla u$ near the two components of
the free boundary. Indeed, the differentiation in
\textbf{Lemma~\ref{lem:grad-bound}} gives
$\delta^{1-s}\nabla u\longrightarrow sq\nu_{\rm in}(x_0)$
as $x\longrightarrow x_0$ from inside the cone at each regular
boundary point, where $\nu_{\rm in}$ is the inward unit normal.
In normal coordinates the volume element is comparable to
$\dd v\dd S$ for small $v=\delta(x)>0$. Thus the integral of the
square of the gradient in a thin collar involves
\begin{align*}
 \int_\epsilon^{v_0}v^{2s-2}\dd v
 =\begin{cases}
 \displaystyle\frac{v_0^{2s-1}-\epsilon^{2s-1}}{2s-1}
        &\text{if }s\ne1/2,\\[5pt]
 \log(v_0/\epsilon)&\text{if }s=1/2.
 \end{cases}
\end{align*}
This tends to infinity as $\epsilon\downarrow0$ if $0<s\leq1/2$.
In order to overcome this difficulty, we first combine the terms
in the second variation before passing to the limit. By comparing
the resulting angular form with the forms associated with the seven
partial derivatives of $u$ and using the same cutoff on both sheets,
we obtain a cancellation of the singular terms. It then suffices to
establish an inequality for even functions supported in $D_{b_s}$.
Although the coefficient of the constant spherical harmonic may be
negative, the vanishing of the function on the two complementary caps
enables us to estimate its mean in terms of the higher harmonics.

This paper is organized as follows. In \textbf{Section~\ref{sec:relative}}
we study the first and second variations of the relative energy.
In \textbf{Section~\ref{sec:axial}} we prove
\textbf{Theorem~\ref{thm:rigidity}}. From \textbf{Section~\ref{sec:cone}}
onwards we always assume that $n=7$. In \textbf{Sections~\ref{sec:cone}
and~\ref{sec:variation}} we construct a normalized profile and compute
its first and second variations. By studying the properties of the
angular operators in \textbf{Section~\ref{sec:angular}}, we reduce the
stability problem to an inequality on the unit sphere in
\textbf{Section~\ref{sec:reduction}}. In \textbf{Section~\ref{sec:spectral}}
we establish this inequality and determine the limit of $b_s$ as
$s\longrightarrow0^+$. Finally, in \textbf{Section~\ref{sec:proof}}
we give the proof of \textbf{Theorem~\ref{thm:main}}. The details
of the rational computations are given in \textbf{Appendix~\ref{app:code}}.

\section{Variations of the relative energy}\label{sec:relative}

In this section we are going to show that the relative energy
defined in \eqref{eq:relative} is twice continuously differentiable
with respect to $\tau$. We first introduce some notation.

Throughout this paper, $B_h(x)$ denotes the open ball of radius $h$
centered at $x$, and $B_h=B_h(0)$. A function $u$ belongs to
$H^s_{\rm loc}(\R^n)$ if $u\in L^2(B)$ and
\begin{align*}
 [u]_{H^s(B)}^2:=\iint_{B\times B}
 \frac{|u(x)-u(z)|^2}{|x-z|^{n+2s}}\dd x\dd z<\infty
 \qquad\textnormal{for every bounded ball }B.
\end{align*}
For a function $f$ on the unit sphere and a smooth extension
$\widetilde f$ of $f$, the tangential gradient is given by
\begin{align*}
 \nabla_S f(\omega)=\nabla\widetilde f(\omega)
 -(\omega\cdot\nabla\widetilde f(\omega))\omega .
\end{align*}
In fact, if $x=r\omega$ and $h$ is a vector in $\R^n$, then
\begin{align*}
 \left.\frac{\dd}{\dd t}|x+th|\right|_{t=0}
 &=\omega\cdot h,\qquad
 \left.\frac{\dd}{\dd t}\frac{x+th}{|x+th|}\right|_{t=0}
 =\frac{h-(\omega\cdot h)\omega}{r}.
\end{align*}
Thus only the tangential component of $\nabla\widetilde f$ enters
the derivative of $f(x/|x|)$. The product rule gives the useful identity
\begin{align}\label{eq:polar-gradient}
 \nabla_x\big(r^\lambda f(\omega)\big)
 =r^{\lambda-1}\big(\lambda f(\omega)\omega+\nabla_S f(\omega)\big).
\end{align}
In particular, the two vectors in parentheses are orthogonal. We use $C$ to denote a positive
constant which may vary from line to line and may depend on $s$ and
the cone under consideration. The notation $F=O_s(G)$ means that
$|F|\leq C_s G$ with $C_s$ independent of the limiting variable.

For a nonzero cone, the two kinetic energies in \eqref{eq:relative}
would in general be infinite if integrated separately. Indeed, by
homogeneity, for $L>M>0$ we have
\begin{align*}
 \int_{M<|z|<L}\frac{u(z)^2}{|z|^{n+2s}}\dd z
 &=\int_{\Sph^{n-1}}u(\omega)^2\dd\omega\int_M^L\frac{\dd r}r
 =\|u\|_{L^2(\Sph^{n-1})}^2\log\frac LM.
\end{align*}
For fixed $x$ and $M>2|x|$, the kernel $|x-z|^{-n-2s}$ is comparable
to $|z|^{-n-2s}$ on this annulus. Since
$|u(x)-u(z)|^2\geq u(z)^2/2-u(x)^2$ and
$\int_M^\infty r^{-1-2s}\dd r=M^{-2s}/(2s)$, the integral of
$|Du|^2|x-z|^{-n-2s}$ in $z$ diverges. The term $u(z)^2$ cancels
in the difference in \eqref{eq:relative} for $z$ outside the
support of $\Psi$. See also \cite[Definition~2.1 and Remark~2.2]{RW}
for the corresponding convention for minimizers.

For $L>0$, let $F_{\Psi,L}$ be defined by restricting the double
integral in \eqref{eq:relative} to $B_L\times B_L$ and leaving the
volume term unchanged. We also use a regularization of the kernel.
For $m=n+2s$ and $\epsilon\geq0$, let
\begin{align*}
 K=|x-z|^{-m},\qquad k_\epsilon(y)=(|y|^2+\epsilon^2)^{-m/2},
 \qquad K_\epsilon(x,z)=k_\epsilon(x-z).
\end{align*}
Let $E_\Psi^\epsilon$ denote the kinetic energy increment in
\eqref{eq:relative} with $K$ replaced by $K_\epsilon$.
In particular, $E_\Psi^0=E_\Psi$.

\begin{lemma}\label{lem:diff-energy}
Suppose $u\in H^s_{\rm loc}(\R^n)$, $[u]_{C^s(\R^n)}<\infty$ and
$\Psi\in C_c^\infty(\R^n;\R^n)$. For some $\tau_0>0$ the integrals
in \eqref{eq:relative} converge absolutely for $|\tau|\leq\tau_0$,
$u_\tau-u\in H^s(\R^n)$ and $F_\Psi,E^\epsilon_\Psi$ are of class
$C^2$ on $[-\tau_0,\tau_0]$. For all sufficiently large $L$,
\begin{align}\label{eq:truncated}
 \|F_\Psi-F_{\Psi,L}\|_{C^2([-\tau_0,\tau_0])}\leq C L^{-s}.
\end{align}
Furthermore, for $k=1,2$,
\begin{align}\label{eq:reg-derivatives}
 \lim_{\epsilon\longrightarrow0^+}
 \left.\frac{\dd^k}{\dd\tau^k}E_\Psi^\epsilon(\tau)\right|_{\tau=0}
 =\left.\frac{\dd^k}{\dd\tau^k}E_\Psi(\tau)\right|_{\tau=0}.
\end{align}
Let $T_\tau$ now be any smooth family of diffeomorphisms with
$T_0=I$, supported in the sense that $T_\tau-I$ vanishes outside
a fixed compact set. If $\dot T_0=\Psi$ and
$\ddot T_0=Z$, then the corresponding energy increment $F_{\rm path}$
satisfies
\begin{align}\label{eq:path}
 F_{\rm path}''(0)=F_\Psi''(0)+F_Z'(0).
\end{align}
\end{lemma}

\begin{proof}
The function $u$ need not have two classical derivatives. We shall
therefore change variables so that the derivatives with respect to
$\tau$ fall on the kernel and on the Jacobians. Near the diagonal
we use the $H^s$ seminorm of $u$. At infinity we first cancel the
term which would give the divergent integral computed above.

We first consider $T_\tau(x)=x+\tau\Psi(x)$. Choose $R>1$ such that
$\operatorname{supp}\Psi\subset B_{R/2}$ and denote $B=B_R$. For
$\kappa:=|\tau|\|\nabla\Psi\|_\infty<1/2$, we have
\begin{align*}
 (1-\kappa)|x-z|\leq |T_\tau(x)-T_\tau(z)|
                    \leq(1+\kappa)|x-z|.
\end{align*}
Since the mapping $x\mapsto y-\tau\Psi(x)$ is a contraction for each
$y\in\R^n$, it has a unique fixed point $S_\tau(y)$. By the inverse
function theorem, $S_\tau=T_\tau^{-1}$ is smooth. Furthermore, $T_\tau$
and $S_\tau$ are the identity outside $B_{R/2}$, and hence map each
of the balls $B_{R/2}$ and $B$ onto itself. Let
$j_\tau:=\det\nabla S_\tau$. Since $j_0=1$, we have $j_\tau>0$ for
$|\tau|$ sufficiently small. We fix $\tau_0>0$ such that these
bounds hold on a neighborhood of $[-\tau_0,\tau_0]$. Substituting
$S_\tau(x),S_\tau(z)$ for $x,z$ in the preceding inequalities gives
\begin{align*}
 \frac{|x-z|}{1+\kappa}
 \leq |S_\tau(x)-S_\tau(z)|\leq \frac{|x-z|}{1-\kappa}.
\end{align*}
In particular, the singular values of $\nabla S_\tau$ lie between
$(1+\kappa)^{-1}$ and $(1-\kappa)^{-1}$, and their product is $j_\tau$.
Also, $S_\tau(x)-x$ is smooth in $(\tau,x)$ and vanishes outside
$B_{R/2}$ for every $\tau$. All its derivatives are therefore bounded
uniformly on this parameter interval.

\noindent\textbf{Claim I.} The integral defining $E_\Psi$ over
$B\times B$ is twice continuously differentiable with respect to $\tau$.

Indeed, let $y=T_\tau(x)$ and $w=T_\tau(z)$. Then
$\dd x\dd z=j_\tau(y)j_\tau(w)\dd y\dd w$ and
\begin{align*}
 \mathcal K_\tau(y,w)
 &:=j_\tau(y)j_\tau(w)|S_\tau(y)-S_\tau(w)|^{-m}\\
 &\leq (1-\kappa)^{-2n}(1+\kappa)^m |y-w|^{-m}.
\end{align*}
Since $T_\tau(B)=B$, we obtain
\begin{align*}
 \int_B |u_\tau|^2\dd x
 &=\int_B|u(y)|^2j_\tau(y)\dd y\leq 2^n\|u\|_{L^2(B)}^2,\\
 \iint_{B\times B}|Du_\tau|^2 K\dd x\dd z
 &=\iint_{B\times B}|u(y)-u(w)|^2\mathcal K_\tau(y,w)\dd y\dd w
 \leq C[u]_{H^s(B)}^2 .
\end{align*}
Consequently, both terms in the difference are finite on this set.
For simplicity, we still denote $y,w$ by $x,z$, respectively.
Applying the above change of variables also to the regularized
kernel, for any $\epsilon\geq0$ we obtain
\begin{align*}
 &\frac c2\iint_{B\times B}(|Du_\tau|^2-|Du|^2)K_\epsilon\dd x\dd z\\
 &\qquad=\frac c2\iint_{B\times B}|Du|^2
 \big[j_\tau(x)j_\tau(z)k_\epsilon(Y)-K_\epsilon(x,z)\big]\dd x\dd z,
 \qquad Y=S_\tau(x)-S_\tau(z).
\end{align*}
Let $U=|Y|^2+\epsilon^2$. By differentiating with respect to $\tau$, we obtain
\begin{align*}
 \partial_\tau k_\epsilon(Y)
 &=-mU^{-m/2-1}Y\cdot\dot Y,\\
 \partial_\tau^2 k_\epsilon(Y)
 &=m(m+2)U^{-m/2-2}(Y\cdot\dot Y)^2
 -mU^{-m/2-1}(|\dot Y|^2+Y\cdot\ddot Y).
\end{align*}
In order to estimate the right hand sides, we observe that for
$k=1,2$,
\begin{align*}
 \partial_\tau^k Y
 &=\int_0^1\nabla(\partial_\tau^k S_\tau)(z+t(x-z))(x-z)\dd t,\\
 |\partial_\tau^k Y|&\leq C|x-z|\leq C'|Y|.
\end{align*}
Consequently, $|Y\cdot\dot Y|\leq CU$ and
$|\dot Y|^2+|Y\cdot\ddot Y|\leq CU$. For instance, the two terms
in the second derivative are together bounded by
\begin{align*}
 C\big(U^{-m/2-2}U^2+U^{-m/2-1}U\big)=2CU^{-m/2}.
\end{align*}
Using the bounds for $j_\tau$ and its first two derivatives, we conclude that
\begin{align*}
 \left|\partial_\tau^k\big[j_\tau(x)j_\tau(z)k_\epsilon(Y)\big]\right|
 \leq CU^{-m/2}\leq CK\qquad (k=0,1,2).
\end{align*}
Since $|Du|^2K$ is integrable on $B\times B$, the claim follows from
the dominated convergence theorem.

\Needspace{5\baselineskip}
\noindent\textbf{Claim II.} The integral over $B\times B^c$ is
twice continuously differentiable with respect to $\tau$.

Since $T_\tau(z)=z$ for all $z\in B^c$, the integrand vanishes unless
$x\in B_{R/2}$, in which case $|x-z|\geq |z|/2$. By expanding the
two squares and cancelling $u(z)^2$, we obtain
\begin{align*}
 |Du_\tau|^2-|Du|^2
 &=u_\tau(x)^2-u(x)^2-2u(z)(u_\tau(x)-u(x)).
\end{align*}
It follows from $|u(z)|\leq |u(0)|+[u]_{C^s(\R^n)}|z|^s$ that the absolute value of the
above difference is bounded by $C_R(1+|z|^s)$. In particular,
\begin{align*}
 \int_R^\infty(1+r^s)r^{-n-2s}r^{n-1}\dd r
 &=\frac{R^{-2s}}{2s}+\frac{R^{-s}}s .
\end{align*}
For each fixed $z\in B^c$, we may therefore make the change of
variables $x=S_\tau(w)$ in the terms containing $u_\tau(x)$.
For brevity write $A(w,z)=u(w)^2-2u(w)u(z)$. For $|z|>L\geq R$
we have
\begin{align*}
 &\int_{B_{R/2}}\big(|Du_\tau|^2-|Du|^2\big)K(x,z)\dd x\\
 &\quad=\int_{B_{R/2}}A(w,z)j_\tau(w)K(S_\tau(w),z)\dd w
       -\int_{B_{R/2}}A(w,z)K(w,z)\dd w .
\end{align*}
Here $j_\tau(z)=1$ and $S_\tau(z)=z$. In the complement of
$B_L\times B_L$ the only other contribution is obtained by
interchanging $x$ and $z$. This changes the factor $c/2$ to $c$ and gives
\begin{align*}
 F_\Psi(\tau)-F_{\Psi,L}(\tau)
 =c\int_{B_{R/2}}\int_{|z|>L}
 (u(w)^2-2u(w)u(z))
 \big(\mathcal K_\tau(w,z)-K(w,z)\big)\dd z\dd w .
\end{align*}
Since $S_\tau(z)=z$ and $|S_\tau(w)-z|\geq |z|/2$, the bound
in \textbf{Claim I} gives, for $k=0,1,2$,
\begin{align*}
 \left|\partial_\tau^k(F_\Psi-F_{\Psi,L})(\tau)\right|
 &\leq C_R\int_L^\infty(1+r^s)r^{-1-2s}\dd r\\
 &=C_R\left(\frac{L^{-2s}}{2s}+\frac{L^{-s}}s\right).
\end{align*}
The same integrable bound justifies the differentiations by dominated
convergence. Taking $L=R$ proves \textbf{Claim II}, and for
$L\geq\max\{1,R\}$ we obtain \eqref{eq:truncated}.

For the volume term we first restrict the difference of the
characteristic functions to $B$, since $T_\tau$ fixes $B^c$.
As $T_\tau(B)=B$, the change of variables $x=S_\tau(w)$ gives
\begin{align*}
 \Lambda^{-2}P_\Psi(\tau)
 &=\int_B\ind_\Omega(T_\tau(x))\dd x-\int_B\ind_\Omega(x)\dd x\\
 &=\int_{B\cap\Omega}j_\tau(w)\dd w-|B\cap\Omega|
 =\int_{\Omega}(j_\tau-1)\dd w.
\end{align*}
This calculation also applies when $|\Omega|=\infty$. The last
integrand has fixed compact support and is smooth in $\tau$.
Since the kinetic integrand vanishes on $B^c\times B^c$, by
\textbf{Claims I} and \textbf{II} we obtain $F_\Psi\in C^2$
near $\tau=0$.

In \textbf{Claim II} the bound $C|z|^{-n-2s}$ also holds with
$k_\epsilon(S_\tau(x)-z)$ in place of $|S_\tau(x)-z|^{-n-2s}$,
by the same derivative formulas with $S_\tau(z)=z$. For $x\ne z$
each derivative converges to the corresponding one for $\epsilon=0$.
Hence \eqref{eq:reg-derivatives} follows by dominated convergence
on the two regions in \textbf{Claims I} and \textbf{II}.

To prove the assertion concerning $h=u_\tau-u$, observe that
$h\in H^s(B)$ by \textbf{Claim I} and $h=0$ outside $B_{R/2}$.
The remaining part of its squared seminorm is bounded by
\begin{align*}
 2\int_{B_{R/2}} |h(x)|^2\int_{B^c}K\dd z\dd x
 \leq C\|h\|_{L^2(B)}^2\int_R^\infty r^{-1-2s}\dd r<\infty .
\end{align*}

\noindent\textbf{Claim III.} For any smooth family $T_\tau$ as in
the statement of the lemma, we have \eqref{eq:path}.

Since $\nabla T_0=I$ and $T_\tau-I$ has fixed compact support,
we have $\|\nabla T_\tau-I\|_\infty<1/2$ for all $|\tau|$
sufficiently small. Hence the estimates in \textbf{Claims I} and
\textbf{II} still hold. Differentiating $T_\tau(S_\tau(x))=x$ at $\tau=0$, we obtain
$\dot S_0=-\Psi$. Differentiating once more gives
\begin{align*}
 (\partial_\tau^2 T_\tau)(S_\tau)
 +2(\nabla\partial_\tau T_\tau)(S_\tau)\dot S_\tau
 +\nabla^2T_\tau(S_\tau)[\dot S_\tau,\dot S_\tau]
 +\nabla T_\tau(S_\tau)\ddot S_\tau=0.
\end{align*}
Since $T_0=I$, it follows that
$Z-2(\nabla\Psi)\Psi+\ddot S_0=0$, that is,
\begin{align*}
\dot S_0=-\Psi,\qquad \ddot S_0=2(\nabla\Psi)\Psi-Z.
\end{align*}
Let us first consider the volume term. For matrices
$A,B$ the expansion of the determinant in its columns gives
\begin{align*}
 \det(I+\tau A+\tfrac12\tau^2B)
 &=1+\tau\operatorname{tr}A
  +\tau^2\left(\tfrac12\operatorname{tr}B+
       \sum_{i<j}(A_{ii}A_{jj}-A_{ij}A_{ji})\right)+O(\tau^3).
\end{align*}
The sum comes from choosing two columns of $\tau A$. Twice this
sum equals $(\operatorname{tr}A)^2-\operatorname{tr}(A^2)$.
Taking $A=-\nabla\Psi$ and $B=\nabla(2(\nabla\Psi)\Psi-Z)$,
we find
\begin{align*}
 \dot j_0&=-\operatorname{div}\Psi,\\
 \ddot j_0&=\operatorname{div}\big(2(\nabla\Psi)\Psi-Z\big)
   +(\operatorname{div}\Psi)^2-\operatorname{tr}\big((\nabla\Psi)^2\big).
\end{align*}
In particular,
\begin{align*}
 P_\Psi'(0)&=-\Lambda^2\int_\Omega \operatorname{div}\Psi\dd x,\\
 P_{\rm path}''(0)-P_\Psi''(0)&=-\Lambda^2\int_\Omega\operatorname{div}Z\dd x
 =P_Z'(0).
\end{align*}

On the other hand, for any fixed $x\ne z$ the transformed kernel
is a smooth function
of $V_\tau=(\nabla S_\tau(x),\nabla S_\tau(z),Y)$. For any such
function $\Phi$ we have
\begin{align*}
 \left.\frac{\dd^2}{\dd\tau^2}\Phi(V_\tau)\right|_{\tau=0}
 =D^2\Phi(V_0)[\dot V_0,\dot V_0]+D\Phi(V_0)[\ddot V_0].
\end{align*}
Only the last term depends on $Z$. The change in $\ddot V_0$ from
the straight path is $(-\nabla Z(x),-\nabla Z(z),-DZ)$, precisely
the first derivative of $V_\tau$ for the path $I+\tau Z$. This
gives the same identity for the kinetic term as for the volume
term. Integrating over the two regions in \textbf{Claims I} and
\textbf{II} and adding the volume term gives \eqref{eq:path}.
\end{proof}

We now compare this definition of stability with the one in
\cite[(2.1)--(2.4)]{FRRO}. Fix a ball $B\subset\R^n$ and
$\Psi\in C_c^\infty(B;\R^n)$. Let
$D_B=(\R^n\times\R^n)\setminus(B^c\times B^c)$ and for $B\subset B_L$
write
\begin{align*}
 J_{B,L}(f)=\frac c2\iint_{D_B\cap(B_L\times B_L)}
 \frac{|Df|^2}{|x-z|^{n+2s}}\dd x\dd z
 +\Lambda^2|\{f>0\}\cap B|.
\end{align*}
Since $u_\tau=u$ on $B^c$, the two integrands agree on
$B^c\times B^c$ and the volume change is supported in $B$. Thus
\begin{align*}
 J_{B,L}(u_\tau)-J_{B,L}(u)=F_{\Psi,L}(\tau).
\end{align*}
In particular, for $k=1,2$, by \eqref{eq:truncated},
\begin{align*}
 \left|\left.\frac{\dd^k}{\dd\tau^k}J_{B,L}(u_\tau)
 \right|_{\tau=0}-F_\Psi^{(k)}(0)\right|\leq C L^{-s}.
\end{align*}
Thus the variations of the localized energy in
\cite[(2.3)--(2.4)]{FRRO} coincide with those of \eqref{eq:relative},
where for infinite energies the difference is taken under the
integral as in \cite[Remark~2.2]{RW}. Indeed, by \eqref{eq:truncated}
we may first subtract the two truncated energies, differentiate
the difference and then let $L\longrightarrow\infty$. Conversely,
every compactly supported vector field is supported in some such
ball. This proves the equivalence of the stability conditions.

\section{Rigidity through dimension six}\label{sec:axial}

\subsection{The stability inequality for the extension}

In this section we will prove \textbf{Theorem~\ref{thm:rigidity}}.
To begin, we give the following consequence of the stability inequality of
Fern\'andez-Real and Ros-Oton~\cite[Proposition~6.1]{FRRO}.

\begin{lemma}\label{lem:axial}
Let $n\geq3$ and let $u$ be an axially symmetric stable cone as in
\textbf{Definition~\ref{def:stable}}, with $\Omega$ of class $C^{2,\alpha}$ away from
the origin. Write
\begin{align*}
 X=(x',t,y)=(x,y)\in\HH:=\R^n\times(0,\infty),\quad
 \rho:=|x'|,\quad R:=|X|,\quad a:=1-2s .
\end{align*}
Let $V$ be the Poisson extension of $u$, given by
\begin{align}\label{eq:poisson}
 V(x,y):=p_{n,s}\int_{\R^n}
 \frac{y^{2s}u(z)}{(|x-z|^2+y^2)^{(n+2s)/2}}\dd z,\qquad
 p_{n,s}^{-1}:=\int_{\R^n}\frac{\dd z}{(1+|z|^2)^{(n+2s)/2}}.
\end{align}
Then $V$ is smooth in $\HH$, axially symmetric in $x$ and homogeneous
of degree $s$. Moreover $V(x,y)\to u(x)$ as $y\longrightarrow0^+$ for every $x$,
and
\begin{align*}
 \int_{\{R<b,\,y>0\}} y^a|\nabla V|^2\dd X<\infty
 \qquad\text{for all }b>0.
\end{align*}
Denote by $v:=V_\rho$ the radial derivative in $x'$ for $\rho>0$.
For any $\varphi\in C_c^\infty((0,\infty))$, we have
\begin{align}\label{eq:axial}
 (n-2)\int_{\HH}y^a\frac{v^2}{\rho^2}\varphi(R)^2\dd X
 \leq \int_{\HH} y^a v^2\varphi'(R)^2\dd X .
\end{align}
Both integrals are taken off the set $\{\rho=0\}$ of measure zero.
\end{lemma}

\begin{proof}
If $\Omega=\varnothing$, then $u\equiv0$ by nonnegativity.
By \eqref{eq:poisson}, $V\equiv0$, so both sides of
\eqref{eq:axial} vanish and all the assertions hold.
We may therefore assume that $\Omega\ne\varnothing$.

Since $u$ is homogeneous of degree $s$ by
\textbf{Definition~\ref{def:stable}}, we have $u(0)=0$ and
$|u(z)|\leq [u]_{C^s(\R^n)}|z|^s$. Hence
\begin{align*}
 \int_{\R^n}\frac{|u(z)|}{(1+|z|)^{n+2s}}\dd z
 \leq C\left(\int_0^1 r^{n+s-1}\dd r+
                 \int_1^\infty r^{-1-s}\dd r\right)<\infty.
\end{align*}
Since $n>2s$ and $u\in H^s_{\rm loc}(\R^n)$, it follows from
\cite[Lemma~2.1(ii), (2.3)--(2.4)]{HIK} that $V$ has the asserted
local weighted energy and satisfies $\operatorname{div}(y^a\nabla V)=0$
in $\HH$. To see directly that we can differentiate
\eqref{eq:poisson} for $y>0$, put $p=n+2s$ and $\xi=(x-z,y)$.
By homogeneity, $\big|D^k(|\xi|^{-p})\big|\leq C_k|\xi|^{-p-k}$ for $\xi\ne0$,
since the derivatives of order $k$ are bounded on the unit sphere.
On a compact subset of $\HH$ we have $y\geq c_0>0$ and $|x|+y\leq C$.
Hence $1+|z|\leq 1+|x|+|\xi|\leq C'|\xi|$, and
\begin{align*}
 \left|D_X^k\big(y^{2s}|\xi|^{-p}\big)\right|
 \leq C_k'\sum_{j=0}^k|\xi|^{-p-j}
 \leq C_k''(1+|z|)^{-p}.
\end{align*}
The preceding integrability estimate now gives $V\in C^\infty(\HH)$.

For the trace and the symmetries it is convenient to put $z=x-yw$
in \eqref{eq:poisson}. The power of $y$ cancels, since
\begin{align*}
 \frac{y^{2s}\dd z}{(|x-z|^2+y^2)^{(n+2s)/2}}
 =\frac{y^{2s}y^n\dd w}{y^{n+2s}(1+|w|^2)^{(n+2s)/2}}.
\end{align*}
Thus
\begin{align}\label{eq:rescaled}
 V(x,y)=p_{n,s}\int_{\R^n}
 \frac{u(x-yw)}{(1+|w|^2)^{(n+2s)/2}}\dd w.
\end{align}
In particular,
\begin{align*}
 |V(x,y)-u(x)|
 \leq p_{n,s}[u]_{C^s(\R^n)}y^s
 \int_{\R^n}\frac{|w|^s}{(1+|w|^2)^{(n+2s)/2}}\dd w
 \leq Cy^s,
\end{align*}
where we subtracted $u(x)$ inside the integral using the
normalization of $p_{n,s}$. Indeed, after division by
$|\Sph^{n-1}|$ the last integral is bounded by
\begin{align*}
 \int_0^1 r^{n+s-1}\dd r+\int_1^\infty r^{n+s-1-(n+2s)}\dd r
 =\frac1{n+s}+\frac1s.
\end{align*}
For $Q\in O(n-1)$ put $\widetilde Q(x',t)=(Qx',t)$. Using
\eqref{eq:rescaled} and replacing $w$ by $\widetilde Qw$ in the
second line below, we obtain
\begin{align*}
 V(\lambda x,\lambda y)
 &=p_{n,s}\int_{\R^n}\frac{u(\lambda(x-yw))}{(1+|w|^2)^{(n+2s)/2}}\dd w
 =\lambda^s V(x,y),\\
 V(\widetilde Qx,y)
 &=p_{n,s}\int_{\R^n}\frac{u(\widetilde Q(x-yw))}{(1+|w|^2)^{(n+2s)/2}}\dd w
 =V(x,y).
\end{align*}

We next apply \cite[Proposition~6.1]{FRRO}. In Section~6 of
that paper the normalization is $\Lambda_0=\Gamma(1+s)$.
Let $\widehat u=u/q$, where $q=\Lambda/\Lambda_0$. The positive
set is unchanged, and the boundary value of $\widehat u/\delta^s$
is one. Denote by $\widehat F_\Psi$ the increment computed with
$\widehat u$ and $\Lambda_0$. Since $D\widehat u_\tau=q^{-1}Du_\tau$
and $\Lambda_0^2=q^{-2}\Lambda^2$, we have
\begin{align*}
 \widehat F_\Psi(\tau)
 &=q^{-2}E_\Psi(\tau)+\frac{\Lambda_0^2}{\Lambda^2}P_\Psi(\tau)
 =q^{-2}F_\Psi(\tau),\\
 \widehat F_\Psi'(0)&=0,\qquad
 \widehat F_\Psi''(0)=q^{-2}F_\Psi''(0)\geq0 .
\end{align*}
By \textbf{Lemma~\ref{lem:diff-energy}} and the calculation following
it, $\widehat u$ is a stable critical point in the sense of
\cite[(2.3)--(2.4)]{FRRO}. Its global $C^s$ seminorm is finite,
and it is axially symmetric in the sense of \cite[(6.1)]{FRRO}.
The $C^{2,\alpha}$ assumption away from the origin is local at each
boundary point. In \cite[proof of Proposition~6.1]{FRRO} the boundary
expansions are used on the regular patches, and the integrals are
taken over the full positive set and its boundary. No separation
of the nonlocal equation into equations on connected components
is needed.

By \eqref{eq:poisson} the extension of $\widehat u$ is $V/q$,
whose radial derivative in $x'$ is $v/q$. For
$\varphi\in C_c^\infty((0,\infty))$, take
$\eta(X)=\varphi(|X|)$ and $\eta(0)=0$. This function is smooth
and compactly supported in $\R^{n+1}$, since it vanishes near zero.
It satisfies
\begin{align*}
 \nabla\eta(X)=\frac X R\varphi'(R)\quad(R>0),\qquad
 \partial_y\eta(x,0)=0,\qquad |\nabla\eta(X)|^2=\varphi'(R)^2
 \quad(R>0).
\end{align*}
Thus $\eta$ is admissible in \cite[(6.3)]{FRRO}. Multiplying the
resulting inequality by $q^2$ gives \eqref{eq:axial}. The right
hand side is finite since $|v|\leq|\nabla V|$ and $\varphi'$ is supported
in an annulus.
\end{proof}

\subsection{Proof of \textbf{Theorem~\ref{thm:rigidity}}}

\begin{proof}[Proof of \textbf{Theorem~\ref{thm:rigidity}}]
We first show that $u(x',t)=u(0,t)$. We distinguish two cases.

\noindent\textbf{Case I.} $3\leq n\leq5$. By
\textbf{Lemma~\ref{lem:diff-energy}} and the comparison following
it, $u$ is a global stable solution in the sense of
\cite[(2.3)--(2.4)]{FRRO}. Since $u$ is $s$-homogeneous and
axially symmetric, by \cite[Theorem~1.7]{FRRO} we have
$u(x)=f(x\cdot e)$ for some unit vector $e=(e',e_n)$.
If $e'\ne0$, for any $\lambda\in\R$ take
$x'=\lambda e'/|e'|^2$. Since $n-1\geq2$, we can choose some
$Q\in O(n-1)$ such that $Qx'\perp e'$. By axial symmetry,
\begin{align*}
 f(\lambda)=u(x',0)=u(Qx',0)=f(0)=0 .
\end{align*}
This contradicts $u\not\equiv0$. Thus $e'=0$, as desired.

\noindent\textbf{Case II.} $n=6$. Let $V,v,a,\rho$ and $R$ be as in
\textbf{Lemma~\ref{lem:axial}}. We retain the full weight
$\rho^{-2}$ in \eqref{eq:axial}. Write $X=R\omega$, where
\begin{align*}
 \omega=(\omega',\omega_t,\omega_y)\in
 \Sigma:=\{\omega\in\Sph^6:\omega_y>0,\ |\omega'|>0\}.
\end{align*}
The omitted part of the upper hemisphere has surface measure zero.
Let
\begin{align*}
 A=\int_\Sigma\omega_y^a v(\omega)^2\dd\omega,\qquad
 B=\int_\Sigma\frac{\omega_y^a v(\omega)^2}{|\omega'|^2}\dd\omega .
\end{align*}

\Needspace{7\baselineskip}
\noindent\textbf{Claim I.} We have $A\leq B<\infty$. Moreover, for any
$\varphi\in C_c^\infty((0,\infty))$, we have
\begin{align}\label{eq:separated}
 4B\int_0^\infty R^3\varphi^2\dd R
 \leq A\int_0^\infty R^5(\varphi')^2\dd R .
\end{align}

Since $0<|\omega'|\leq1$ on $\Sigma$, we have $A\leq B$.
To differentiate the homogeneity identity, keep the dilation
parameter $\lambda$ fixed. For $1\leq i\leq5$ the chain rule gives
\begin{align*}
 \lambda V_{x_i}(\lambda X)
 =\partial_{x_i}[V(\lambda X)]
 =\lambda^s V_{x_i}(X).
\end{align*}
In particular, at $X=\omega$ and $\lambda=R$,
\begin{align*}
 v(R\omega)
 &=\sum_{i=1}^5\frac{R\omega_i}{R|\omega'|}
                   V_{x_i}(R\omega)
 =R^{s-1}\sum_{i=1}^5\frac{\omega_i}{|\omega'|}V_{x_i}(\omega)
 =R^{s-1}v(\omega).
\end{align*}
The extension has seven variables, so that the volume element is
$R^6\dd R\dd\omega$. Combining this factor with $y=R\omega_y$
and $\rho=R|\omega'|$ gives
\begin{align*}
 y^a v(X)^2\dd X
 &=R^{1-2s+2(s-1)+6}\omega_y^a v(\omega)^2\dd R\dd\omega
 =R^5\omega_y^a v(\omega)^2\dd R\dd\omega,\\
 y^a\frac{v(X)^2}{\rho^2}\dd X
 &=R^3\frac{\omega_y^a v(\omega)^2}{|\omega'|^2}\dd R\dd\omega .
\end{align*}
By Tonelli's theorem and \textbf{Lemma~\ref{lem:axial}},
\begin{align*}
 \frac{2^6-1}{6}A
 &=\int_{\{1<R<2,\,y>0\}}y^a v^2\dd X
 \leq\int_{\{R<2,\,y>0\}}y^a|\nabla V|^2\dd X<\infty .
\end{align*}
For any nonzero $\varphi\in C_c^\infty((0,\infty))$, by substituting
the above two expressions in \eqref{eq:axial} and integrating first
with respect to $\omega$, we obtain \eqref{eq:separated}.
Since the integral multiplying $4B$ is strictly positive and
the right hand side is finite, we must have $B<\infty$. Thus
\eqref{eq:separated} holds also when $\varphi\equiv0$.
This proves \textbf{Claim I}.

\Needspace{5\baselineskip}
\noindent\textbf{Claim II.} We have $A=B$.

For $\varphi(R)=R^{-2}$ both weights $R^3\varphi^2$ and
$R^5(\varphi')^2$ are multiples of $R^{-1}$. In order to use
\eqref{eq:separated}, take any nonzero $\chi\in C_c^\infty((-2,2))$
and for $L>0$ let
\begin{align*}
 \xi=\frac{\log R}{L},\qquad \varphi_L(R)=R^{-2}\chi(\xi).
\end{align*}
Then $\varphi_L$ is supported in $[e^{-2L},e^{2L}]$ and we have
\begin{align*}
 \varphi_L'(R)
 &=R^{-3}\left(-2\chi(\xi)+\frac1L\chi'(\xi)\right),
 \qquad \frac{\dd R}{R}=L\dd\xi,\\
 \int_0^\infty R^3\varphi_L^2\dd R
 &=L\int_\R\chi^2\dd\xi,\\
 \int_0^\infty R^5(\varphi_L')^2\dd R
 &=L\int_\R\left(4\chi^2-\frac4L\chi\chi'
                         +\frac1{L^2}(\chi')^2\right)\dd\xi\\
 &=4L\int_\R\chi^2\dd\xi+\frac1L\int_\R(\chi')^2\dd\xi .
\end{align*}
Here we used $\int_\R\chi\chi'\dd\xi=[\chi^2/2]_{-2}^2=0$.
Substituting these identities in \eqref{eq:separated} and
dividing by $4L\int_\R\chi^2\dd\xi$, we obtain
\begin{align}\label{eq:angular-rigidity}
 0\leq B-A\leq\frac{A}{4L^2}
       \frac{\int_\R(\chi')^2\dd\xi}{\int_\R\chi^2\dd\xi}.
\end{align}
Letting $L\longrightarrow\infty$ proves \textbf{Claim II}.

Since $1-|\omega'|^2=\omega_t^2+\omega_y^2$, by the two claims
we obtain
\begin{align*}
 0=B-A
 &=\int_\Sigma \omega_y^a v(\omega)^2
            \left(\frac1{|\omega'|^2}-1\right)\dd\omega\\
 &=\int_\Sigma \omega_y^a v(\omega)^2
            \frac{\omega_t^2+\omega_y^2}{|\omega'|^2}\dd\omega .
\end{align*}
The coefficient of $v^2$ is strictly positive on $\Sigma$ since
$\omega_y>0$. Hence $v=0$ almost everywhere on $\Sigma$ and
by continuity everywhere there. By homogeneity, $V_\rho=0$
for all $y>0$ and $\rho>0$. By axial symmetry and continuity
at $\rho=0$, $V(x',t,y)=V(0,t,y)$. Taking the trace gives
\begin{align*}
 u(x',t)=\lim_{y\longrightarrow0^+}V(x',t,y)
        =\lim_{y\longrightarrow0^+}V(0,t,y)=u(0,t).
\end{align*}

\Needspace{6\baselineskip}
Thus in both cases $u$ depends only on $t$.
Using homogeneity for $t>0$ and $t<0$
separately, and $u(0,0)=0$, we obtain
\begin{align*}
 u(x',t)=c_+t_+^s+c_-(-t)_+^s,\qquad
 c_+:=u(0,1),\quad c_-:=u(0,-1).
\end{align*}
Indeed, for $t>0$ we use $(0,t)=t(0,1)$ and for $t<0$ we use
$(0,t)=(-t)(0,-1)$. The two constants are independent at this point
because reflections of $t$ were never assumed.
Since $u\geq0$ and $u\not\equiv0$, at least one of $c_+$ and $c_-$ is
positive. If both were positive, $\Omega=\{t\ne0\}$ and its complement
would have empty interior near each $(x'_0,0)$ with $x'_0\ne0$.
This contradicts the one-sided domain assumption. Thus
$u(x',t)=c_*(\sigma t)_+^s$ for some $c_*>0$ and $\sigma\in\{-1,1\}$.
Now $\Omega=\{\sigma t>0\}$ and $\delta(x',t)=|t|$ in $\Omega$.
Taking any $x'_0\ne0$, we conclude from \eqref{eq:problem} that
\begin{align*}
 c_*=\lim_{r\longrightarrow0^+}\frac{u(x'_0,\sigma r)}{\delta(x'_0,\sigma r)^s}
   =\frac{\Lambda}{\Gamma(1+s)}.
\end{align*}
This completes the proof.
\end{proof}

\section{The normalized profile in dimension seven}\label{sec:cone}

In this section we are going to show that for any given $0<s<1$,
there exists some $0<b_s<1$ such that problem \eqref{eq:problem}
has a positive homogeneous solution in $C_{b_s}$ with zero exterior
values. In the rest of the paper, we always assume that $n=7$ and
write $x=(x',t)\in\R^6\times\R$, $c=c_{7,s}$ and
$\mathcal G=O(6)\times O(1)$.

\subsection{The distance to the free boundary}

For any given $0<b<1$, let $\alpha=\sqrt{1-b^2}$. We first show that
\begin{align}\label{eq:cone-distance}
 \delta(x)=b|x'|-\alpha|t|\qquad\textnormal{for all }x=(x',t)\in C_b .
\end{align}
In fact, each boundary point can be written as $r(\alpha\xi,\sigma b)$,
where $r\geq0$, $\xi\in\Sph^5$ and $\sigma\in\{-1,1\}$. Since
$\alpha^2+b^2=1$, we have
\begin{align*}
 |x-r(\alpha\xi,\sigma b)|^2
 &=|x'|^2+t^2+r^2-2r(\alpha x'\cdot\xi+\sigma bt)\\
 &\geq |x'|^2+t^2+r^2-2r(\alpha|x'|+b|t|)\\
 &=(r-\alpha|x'|-b|t|)^2+(b|x'|-\alpha|t|)^2.
\end{align*}
Since $x\in C_b$, we have $b|x'|>\alpha|t|$ and hence $x'\ne0$.
Taking $\xi=x'/|x'|$, $\sigma t=|t|$ and $r=\alpha|x'|+b|t|$,
we obtain \eqref{eq:cone-distance}. In particular, if $t=0$,
there are two nearest boundary points. In a neighborhood of either
sheet away from the origin, $t$ has a fixed sign, which implies that
$\delta$ is smooth up to that sheet from inside $C_b$.

Let $u$ be a nonnegative homogeneous function of degree $\kappa$
with $\{u>0\}=C_b$. Since $\delta(rx)=r\delta(x)$ by
\eqref{eq:cone-distance}, we obtain
\begin{align*}
 \frac{u(rx)}{\delta(rx)^s}=\frac{r^\kappa u(x)}{r^s\delta(x)^s}
 =r^{\kappa-s}\frac{u(x)}{\delta(x)^s}
       \qquad\textnormal{for all }x\in C_b,\quad r>0.
\end{align*}
Let $x_0\in\partial C_b\setminus\{0\}$. If $u$ satisfies the boundary
condition in \eqref{eq:problem}, by letting $x\longrightarrow x_0$
from inside $C_b$ and noting that $rx\longrightarrow rx_0$,
we obtain
$q=r^{\kappa-s}q$ for all $r>0$. Since $q>0$, we must have $\kappa=s$.

\begin{definition}\label{def:profile}
We call a nonnegative function $u\in H^s_{\mathrm{loc}}(\mathbb R^7)$
a \emph{normalized profile} on $C_b$ if $[u]_{C^s(\mathbb R^7)}<\infty$,
\begin{align*}
 u(rx)&=r^su(x),\qquad u(gx)=u(x)
      \qquad\textnormal{for all }x\in\mathbb R^7,\quad r>0,\quad g\in\mathcal G,\\
 \{u>0\}&=C_b,\qquad (-\Delta)^s u=0\qquad\textnormal{in } C_b,
\end{align*}
and the function $u/\delta^s$ extends smoothly from inside $C_b$ to
each point of $\partial C_b\setminus\{0\}$ with boundary value
$q=\Lambda/\Gamma(1+s)$. Here $\delta(x)=\operatorname{dist}(x,\partial C_b)$.
\end{definition}

\subsection{Existence of a normalized profile}

In the proofs of \textbf{Proposition~\ref{prop:opening}} and
\textbf{Lemma~\ref{lem:first-var}} we shall apply results for bounded
smooth domains to functions defined on a cone. For this purpose we
use the following elementary observation.

\begin{lemma}\label{lem:truncation}
Let $0<b<1$ and $0<r_1<r_2$. There exists a bounded smooth domain
$\Omega_0\subset C_b$ with $0\notin\overline{\Omega_0}$ which agrees
with $C_b$ on $r_1\leq|x|\leq r_2$.
\end{lemma}

\begin{proof}
Let $\psi(v)=v^2e^{-1/v}$ for $v>0$ and $\psi(v)=0$ for $v\leq0$.
To see that $\psi$ is smooth, observe that for $v>0$,
\begin{align*}
 \frac{\dd}{\dd v}(v^m e^{-1/v})=(mv^{m-1}+v^{m-2})e^{-1/v}.
\end{align*}
Thus each derivative on the right of zero is a finite sum of
multiples of $v^m e^{-1/v}$ with integral $m$. Since
$\lim_{y\to\infty}y^{-m}e^{-y}=0$ for every such $m$, all the
derivatives extend by zero at $v=0$.
For $x=(x',t)$, set
\begin{align*}
 \Omega_0=\left\{x\ne0:\,
 \frac{t^2}{b^2|x|^2}
 +\psi\left(\log\frac{r_1}{|x|}\right)
 +\psi\left(\log\frac{|x|}{r_2}\right)<1\right\}.
\end{align*}
The last two terms vanish on the indicated annulus. Since
$\psi'(v)=(2v+1)e^{-1/v}>0$ for $v>0$ and $\psi(v)\to\infty$
as $v\longrightarrow\infty$, there exists a unique $v_0>0$ such
that $\psi(v_0)=1$. Denote the sum of the two radial terms by $p(r)$.
By the definition of $\psi$, we have
\begin{align*}
 p(r)<1\quad &\Longleftrightarrow\quad
 r_1e^{-v_0}<r<r_2e^{v_0},\\
 p'(r)&=\begin{cases}
 -r^{-1}\psi'(\log(r_1/r))<0&\textnormal{if }0<r<r_1,\\
 0&\textnormal{if }r_1\leq r\leq r_2,\\
 r^{-1}\psi'(\log(r/r_2))>0&\textnormal{if }r>r_2 .
 \end{cases}
\end{align*}
For each $r$ in the above open interval, the angular section of
$\Omega_0$ is given by $|\omega_7|<b\sqrt{1-p(r)}$, where
$\omega=x/|x|$. Writing $\omega=(\sqrt{1-z^2}\,\xi,z)$ with $\xi\in\Sph^5$,
we join $r\omega$ to the equator by the path
\begin{align*}
 \lambda\longmapsto r\big(\sqrt{1-\lambda^2 z^2}\,\xi,\lambda z\big)
 \qquad\textnormal{for }0\leq\lambda\leq1.
\end{align*}
Indeed, $(\lambda z)^2/b^2+p(r)\leq z^2/b^2+p(r)<1$ along this
path. In the equatorial plane we can vary $r$ in the above interval
and $\xi$ on the path connected sphere $\Sph^5$. Thus $\Omega_0$
is a bounded domain and $0\notin\overline{\Omega_0}$.
By the formula for $p'(r)$ the defining function has nonzero radial
derivative outside the closed annulus. On the level set in the annulus we have
$|\omega_7|=b$ and
\begin{align*}
 |\nabla_S(\omega_7^2/b^2)|
 =\frac{2|\omega_7|}{b^2}|e_7-\omega_7\omega|
 =\frac{2\sqrt{1-b^2}}b>0 .
\end{align*}
Thus the boundary is smooth.
\end{proof}

\begin{proposition}\label{prop:opening}
For any $0<s<1$, there exists $b_s\in(0,1)$ such that $C_{b_s}$
admits a normalized profile for each $\Lambda>0$.
\end{proposition}

\begin{proof}
We first choose the opening of the cone. For $n=7$ the family
considered by Fern\'andez-Real and Ros-Oton
in~\cite[Section~1.4, before Figure~1.1]{FRRO} is
$\{|x'|>\beta|t|\}$. We use their choice of $\beta_{7,s}>0$ for which
the positive homogeneous solution with zero exterior values has degree
$s$. In our notation
\begin{align*}
 b_s=(1+\beta_{7,s}^2)^{-1/2},\qquad
 |x'|>\beta_{7,s}|t|\quad\Longleftrightarrow\quad |t|<b_s|x|.
\end{align*}
Denote this solution by $u$ and normalize it so that
$\sup_{\Sph^6}u=1$. Since $D_{b_s}$ is connected, with two smooth
boundary components, $C_{b_s}$ is a regular cone in the sense of
\cite[Definition~2.1]{TTV}. In fact, the map
$(\xi,t)\mapsto(\sqrt{1-t^2}\,\xi,t)$ parametrizes $D_{b_s}$
by $\Sph^5\times(-b_s,b_s)$.

\Needspace{5\baselineskip}
\noindent\textbf{Claim I.} We have $u(gx)=u(x)$ for all $g\in\mathcal G$
and $x\in\R^7$, and $u\in H^s_{\rm loc}(\R^7)$.

In fact, for any given $g\in\mathcal G$, we have $gC_{b_s}=C_{b_s}$,
$|\det g|=1$ and $|x-z|=|gx-gz|$. Making the change of variables
$w=gz$ in \eqref{eq:lap}, for all $x\in C_{b_s}$ we obtain
\begin{align*}
 (-\Delta)^s(u\circ g)(x)
 &=c\lim_{\epsilon\downarrow0}\int_{|gx-w|>\epsilon}
       \frac{u(gx)-u(w)}{|gx-w|^{7+2s}}\dd w
 =(-\Delta)^s u(gx)=0 .
\end{align*}
By the uniqueness result in \cite[Section~2, following Definition~2.1]{TTV},
there exists some $c_g>0$ such that $u\circ g=c_g u$. Taking the supremum
on $\Sph^6$, we have $1=c_g\cdot1$, which implies that $u\circ g=u$.

We recall two estimates of Terracini, Tortone and Vita. Since the
homogeneity exponent $\gamma_s(C_{b_s})=s$, the factor
$|x|^{\gamma_s(C_{b_s})-s}$ in~\cite[(2.2)]{TTV} equals one. Thus
\begin{align}\label{eq:cone-growth}
 c_1\delta(x)^s\leq u(x)\leq c_2\delta(x)^s
 \qquad\textnormal{for all }x\in C_{b_s}
\end{align}
for some $c_1,c_2>0$. Furthermore, for $R>0$ we take $\eta_R(x)=\eta(x/R)$,
where $\eta\in C_c^\infty(B_2)$ is radial, $0\leq\eta\leq1$ and
$\eta=1$ on $B_1$. Applying \cite[Proposition~2.7]{TTV} with $s_0=s/2$ gives
\begin{align*}
 [u]_{H^s(B_R)}^2
 \leq[\eta_R u]_{H^s(\R^7)}^2
 \leq C_{R,s}\left(1+\frac{c_{7,s}}{2s-\gamma_s(C_{b_s})}\right)
 = C_{R,s}\left(1+\frac{c_{7,s}}s\right)<\infty .
\end{align*}
Here the constant absorbs the normalization of the seminorm.
On the other hand, since $u(r\omega)=r^su(\omega)\leq r^s$, we have
\begin{align*}
 \int_{B_R}u^2\dd x\leq |\Sph^6|\int_0^Rr^{6+2s}\dd r
 =\frac{|\Sph^6|}{7+2s}R^{7+2s}.
\end{align*}
This proves \textbf{Claim I}, including the local integrability at the vertex.

\Needspace{5\baselineskip}
\noindent\textbf{Claim II.} The function $u/\delta^s$ is smooth up
to $\partial C_{b_s}\setminus\{0\}$ from inside $C_{b_s}$, and its
boundary value there is a positive constant.

For any given $x_0\in\partial C_{b_s}\setminus\{0\}$, take $a>0$
so small that $\overline{B_{2a}(x_0)}$ meets only one smooth sheet.
Let $\widetilde u(x)=a^{-s}u(x_0+ax)$ and
$\widetilde\Omega=(C_{b_s}-x_0)/a$. Denoting the distance to
$\partial\widetilde\Omega$ by $\widetilde\delta$, we have
\begin{align*}
 \widetilde\delta(x)&=a^{-1}\delta(x_0+ax),&
 \frac{\widetilde u(x)}{\widetilde\delta(x)^s}
 &=\frac{u(x_0+ax)}{\delta(x_0+ax)^s}\qquad (x\in\widetilde\Omega).
\end{align*}
Moreover, by taking $w=x_0+az$ in \eqref{eq:lap}, we obtain
\begin{align*}
 (-\Delta)^s\widetilde u(x)
 &=c\,a^{-s}a^{7+2s}a^{-7}
 \PV\int_{\R^7}\frac{u(x_0+ax)-u(w)}{|x_0+ax-w|^{7+2s}}\dd w\\
 &=a^s(-\Delta)^su(x_0+ax)=0\qquad\textnormal{for all }x\in\widetilde\Omega .
\end{align*}
For simplicity, we still denote $\widetilde u$ by $u$. Let
$\chi\in C_c^\infty(\mathbb R^7)$ be equal to one in $B_2$. Since
\begin{align*}
 \chi(x)u(x)-\chi(z)u(z)=u(x)-u(z)+(1-\chi(z))u(z)
 \qquad\textnormal{for all }x\in B_1,
\end{align*}
by \eqref{eq:lap} and the equation $(-\Delta)^su=0$ in the positive
set, we have
\begin{align*}
 (-\Delta)^s(\chi u)(x)=c\int_{\mathbb R^7}
 \frac{(1-\chi(z))u(z)}{|x-z|^{7+2s}}\,dz
 \qquad\textnormal{for all }x\in B_1\cap\{u>0\}.
\end{align*}
We claim that the right hand side is smooth in $B_{3/2}$. In fact,
for all $|x|\leq3/2$ and $|z|\geq2$, we have $|x-z|\geq |z|/4$,
and after the translation and dilation we still have $|u(z)|\leq C|z|^s$
for $|z|\geq2$. Thus, for the derivatives of order $k$, the integral
of the absolute value is bounded by
\begin{align*}
 C_k\int_2^\infty r^{6+s}r^{-7-2s-k}\,dr=C_k\frac{2^{-s-k}}{s+k}<\infty.
\end{align*}
This proves the claim.

Denote the integral on the right hand side by $f(x)$ and choose
$\eta\in C_c^\infty(B_{3/2})$ equal to one on $B_1$. Then
$\eta f$, extended by zero, belongs to $C_c^\infty(\R^7)$ and
coincides with the right hand side on $B_1$. In the original coordinates, choose an annulus containing
the closed neighborhood under consideration. Apply
\textbf{Lemma~\ref{lem:truncation}} with $b=b_s$ and transform
$\Omega_0$ by the same translation and dilation. Then $\Omega_0$
agrees with $\{u>0\}$ throughout $B_1$.
Since $\chi u$ is bounded in $\mathbb R^7$,
$\chi u=0$ in $B_1\setminus\Omega_0$ and the angular part of the
kernel is constant, by \cite[Theorem~1.4]{ARO} we have
$\chi u/d_0^s\in C^\beta$ up to the boundary in a smaller ball for
any $\beta>s$ such that $\beta,\beta+s,\beta-s$ are nonintegral.
Here $d_0$ is a smooth positive extension into $\Omega_0$ of the
distance to its boundary in a sufficiently small collar. If $|x|<1/4$, the distance from $x$ to the boundary point $0$
is less than $1/4$, whereas the distance from $x$ to any point
outside $B_1$ is greater than $3/4$. Thus in a sufficiently small
neighborhood the two distance functions agree. Since $\chi=1$
there and $\beta$ can be taken arbitrarily large,
by returning to the original coordinates we obtain the smoothness of
$u/\delta^s$ up to the sheet.

Since $u/\delta^s$ is homogeneous of degree zero, it suffices to
determine its boundary values on $\partial D_{b_s}$. By a rotation
in the first six coordinates and, if necessary, a reflection of the
last coordinate, we can map any point of $\partial D_{b_s}$ to any
other point of $\partial D_{b_s}$. By the invariance of $u$ and
$\delta$ under $\mathcal G$ and by \eqref{eq:cone-growth}, there exists
some $q_0\geq c_1>0$ such that
\begin{align*}
 \lim_{C_{b_s}\ni x\longrightarrow x_0}\frac{u(x)}{\delta(x)^s}=q_0
 \qquad\textnormal{for all }x_0\in\partial C_{b_s}\setminus\{0\}.
\end{align*}

\Needspace{5\baselineskip}
\noindent\textbf{Claim III.} We have $[u]_{C^s(\mathbb R^7)}<\infty$.

By the interior smoothness and the local $C^s$ regularity up to
the boundary away from the vertex stated in
\cite[Section~2, after (2.2)]{TTV}, the zero extension is locally
$C^s$ off the origin. Indeed, if $x\in C_{b_s}$ and
$z\notin C_{b_s}$, then by \eqref{eq:cone-growth},
\begin{align*}
 |u(x)-u(z)|=u(x)\leq c_2\delta(x)^s\leq c_2|x-z|^s .
\end{align*}
On the closed annulus $1/2\leq|x|\leq1$, by compactness there
exists some $\eta>0$ such that every pair with $|x-z|<\eta$ lies
in one of finitely many neighborhoods with a local $C^s$ bound.
For the remaining pairs, $|u(x)-u(z)|\leq2\leq 2\eta^{-s}|x-z|^s$.
It remains to pass from this annulus to the whole space.

For any $x,z\in\mathbb R^7$ with $x\ne z$, let $R:=\max\{|x|,|z|\}$.
If $\min\{|x|,|z|\}\geq R/2$, by homogeneity we obtain
\begin{align*}
 |u(x)-u(z)|=R^s|u(x/R)-u(z/R)|\leq C R^s|(x-z)/R|^s=C|x-z|^s.
\end{align*}
On the other hand, if $\min\{|x|,|z|\}<R/2$, then $|x-z|\geq R/2$.
Hence $|u(x)-u(z)|\leq |u(x)|+|u(z)|\leq C R^s\leq2^sC|x-z|^s$.
This proves \textbf{Claim III}.

Finally, let $u_*=(q/q_0)u$. Since $q/q_0>0$, by
\textbf{Claims I}--\textbf{III} and the linearity of $(-\Delta)^s$,
all the above properties are preserved under this multiplication and
\begin{align*}
 \lim_{C_{b_s}\ni x\longrightarrow x_0}\frac{u_*(x)}{\delta(x)^s}
 =\frac{q}{q_0}\,q_0=\frac{\Lambda}{\Gamma(1+s)}
 \qquad\textnormal{for all }x_0\in\partial C_{b_s}\setminus\{0\}.
\end{align*}
Hence $u_*$ is a normalized profile in the sense of
\textbf{Definition~\ref{def:profile}}.
\end{proof}

\section{The first and second variations of the energy}\label{sec:variation}

In this section we study the first and second variations of the
energy for a normalized profile $u$ on $C_b$. We apply
\textbf{Lemma~\ref{lem:diff-energy}} and retain the notation $K_\epsilon$,
$E_\Psi^\epsilon$ and $S_\tau=T_\tau^{-1}$ of
\textbf{Section~\ref{sec:relative}} and write
\begin{align*}
 K=K(x,z):=|x-z|^{-7-2s},\qquad
 g(x)=g_x:=\nabla u(x)\cdot\Psi(x),\qquad g_z:=g(z).
\end{align*}
Here $Df=f(x)-f(z)$, and both $x$ and $z$ range over $\R^7$ unless otherwise specified.

\begin{proposition}\label{prop:variation}
Let $u$ be a normalized profile on $C_b$ and $\Psi\in C_c^\infty(\R^7;\R^7)$.
Then $u$ is smooth in $C_b$, and its weak gradient is the extension by zero
of $\nabla u|_{C_b}$. The function $F_\Psi$ in~\eqref{eq:relative} is of class $C^2$ near $\tau=0$.
Moreover, $F_\Psi'(0)=0$ and
\begin{align}\label{eq:hessian}
 \frac{F_\Psi''(0)}c
  =\iint\big(g_x\nabla u(z)-g_z\nabla u(x)\big)\cdot D\Psi\,K\dd x\dd z ,
\end{align}
where the double integral converges absolutely. The second variation is
the same for any smooth family of diffeomorphisms through the identity
with initial velocity $\Psi$ and displacement supported in a fixed compact
set. Furthermore, in order to prove the stability of $u$, it suffices
to show that $F_\Psi''(0)\geq0$ for all $\Psi$ supported away from the origin.
\end{proposition}

To see the difficulty in differentiating the energy, fix a regular
boundary point $y$ and write $x=y+v\nu_{\rm in}(y)$, where
$\nu_{\rm in}$ is the inward unit normal. For small $v>0$ we have
$\delta(x)=v$. Since $Q=u/\delta^s$ is smooth up to the boundary and
$Q(y)=q$, we have
\begin{align*}
 \frac{\dd}{\dd v}u(y+v\nu_{\rm in}(y))
 &=s v^{s-1}Q(x)+v^s\nabla Q(x)\cdot\nu_{\rm in}(y)
 =sqv^{s-1}+O(v^s).
\end{align*}
The first derivative is locally integrable, whereas its square has
infinite integral in $v$ when $2s\leq1$. For example, differentiating
$u_\tau(x)^2$ twice at an interior point would give the term
$2g_x^2$. We shall keep this square inside a change of variables.
The product $g_xg_z$ that remains after the change of variables
involves two independent variables, so for a bounded kernel we can
estimate it using $\|g\|_1^2$. To recover the singular kernel we
shall use the two differences in \eqref{eq:hessian}.

\subsection{Estimates for the gradient of the solution}

To begin, we establish an integral estimate of $|\nabla u|$ on
an arbitrary ball. In particular, the constant in the estimate
is independent of the distance from the center of the ball to the
free boundary.

\begin{lemma}\label{lem:grad-bound}
The extension of $\nabla u|_{C_b}$ by zero is the weak gradient of $u$
in $\R^7$. Furthermore, letting $\dd\mu:=\ind_{C_b}\delta^{s-1}\dd x$,
we have
\begin{align}\label{eq:ball}
 \int_{B_h(x)}|\nabla u(z)|\dd z\leq C\mu(B_h(x))\leq Ch^{6+s}
 \qquad\textnormal{for all }x\in\R^7,\quad h>0 .
\end{align}
\end{lemma}

\begin{proof}
First, any normalized profile is smooth in $C_b$. Indeed, by homogeneity
and continuity, $|u(z)|\leq C|z|^s$, and hence
\begin{align*}
 \int_{\R^7}\frac{|u(z)|}{(1+|z|)^{7+2s}}\dd z
 \leq C\left(\int_0^1r^{6+s}\dd r+\int_1^\infty r^{-1-s}\dd r\right)<\infty.
\end{align*}
Thus the Poisson formula in \cite[Theorem~2.10]{Bucur} applies on every
ball $\overline{B_R(x_0)}\subset C_b$. Writing $\rho=|z-x_0|$, it gives
for $x\in B_{R/2}(x_0)$
\begin{align*}
 u(x)=C_{7,s}\int_{\rho>R}
 \frac{(R^2-|x-x_0|^2)^s}{(\rho^2-R^2)^s}
 \frac{u(z)}{|x-z|^7}\dd z ,
\end{align*}
where $C_{7,s}$ is the normalizing constant of the Poisson kernel.
The numerator in the first factor has bounded derivatives of every
order since $R^2-|x-x_0|^2\geq3R^2/4$. Each $x$-derivative of order
$j$ of $|x-z|^{-7}$ is bounded by $C_j|x-z|^{-7-j}$, and
$|x-z|\geq\rho/2\geq R/2$. By the product rule, the derivative of
order $k$ in $x$ of the Poisson kernel is bounded by
\begin{align*}
 C_{R,k}(\rho^2-R^2)^{-s}\rho^{-7}.
\end{align*}
After multiplication by $|u(z)|$ this bound is integrable, by
$\int_R^{2R}(\rho-R)^{-s}\dd\rho<\infty$ and the preceding tail
estimate. This justifies differentiation under the integral sign.

By \textbf{Definition~\ref{def:profile}}, in a neighborhood of each point of
$\partial C_b\setminus\{0\}$ we can write $u=\delta^s Q$ in $C_b$,
where $Q$ is smooth up to the free boundary. Differentiating, we obtain
\begin{align*}
 \nabla u=\delta^{s-1}(sQ\nabla\delta+\delta\nabla Q).
\end{align*}
Since $u$ is smooth in $C_b$, it follows that
$\delta^{1-s}|\nabla u|$ is bounded on $D_b$. Differentiating the
identity $u(rx)=r^s u(x)$ with respect to $x$, we have
$r\nabla u(rx)=r^s\nabla u(x)$. This, together with
$\delta(rx)=r\delta(x)$, implies that
\begin{align*}
 \frac{|\nabla u(r\omega)|}{\delta(r\omega)^{s-1}}
  =\frac{|\nabla u(\omega)|}{\delta(\omega)^{s-1}}\leq C.
\end{align*}

To estimate $\mu(B_h(x))$, write $z=(z',t)$ and
$\alpha=\sqrt{1-b^2}$. By \eqref{eq:cone-distance}, on each vertical
line in $C_b$ we have $\delta(z)=b|z'|-\alpha|t|$. For fixed $z'$,
the section of $B_h(x)\cap C_b$ in each of $t>0$ and $t<0$ is an
interval $I$ of length at most $2h$, possibly empty. On a nonempty
interval put $v=b|z'|-\alpha|t|$. Its image has endpoints $a$ and
$a+\alpha|I|$ with $a\geq0$. Since $v^{s-1}$ decreases for $v>0$,
\begin{align*}
 \int_I\delta(z',t)^{s-1}\dd t
 &=\frac1\alpha\int_a^{a+\alpha|I|}v^{s-1}\dd v
 \leq\frac1\alpha\int_0^{2\alpha h}v^{s-1}\dd v
 =\frac{(2\alpha h)^s}{s\alpha}.
\end{align*}
Adding the two intervals and integrating over $|z'-x'|<h$ gives
\begin{align*}
 \mu(B_h(x))\leq\frac{2(2\alpha h)^s}{s\alpha}
       \int_{|z'-x'|<h}\dd z'\leq Ch^{6+s}.
\end{align*}
This proves \eqref{eq:ball} even for balls meeting the vertex.
We record also the bound with one extra power of $|x|^{-1}$.
Indeed, $\dd\mu(r\omega)=r^{5+s}\dd r\,\delta(\omega)^{s-1}\dd\omega$
in the cone, so
\begin{align*}
 \int_{D_b}\delta(\omega)^{s-1}\dd\omega
   &=(6+s)\mu(B_1)<\infty,\\
 \int_{B_T}|x|^{-1}\dd\mu(x)
   &=(6+s)\mu(B_1)\int_0^T r^{4+s}\dd r
    =\frac{6+s}{5+s}\mu(B_1)T^{5+s}.
\end{align*}

It remains to check that no boundary term appears in the weak
gradient. Fix $\varphi\in C_c^\infty(B_R)$ and take $0<\eta<bR$.
The domain
\begin{align*}
 U_\eta&=\{x\in C_b:\ \delta(x)>\eta,\ |x'|<R\}\\
 &=\left\{(x',t):\ \eta/b<|x'|<R,\quad
      -\frac{b|x'|-\eta}{\alpha}<t<\frac{b|x'|-\eta}{\alpha}\right\}
\end{align*}
has closure in $C_b$. Its two graphs meet along a set of surface
measure zero, and $\varphi$ vanishes on the cylindrical side.
Integrating by parts with exterior unit normal $\nu_\eta$ gives
\begin{align*}
 \int_{U_\eta}\big(u\,\partial_i\varphi+\varphi\,\partial_i u\big)\dd x
 =\int_{\partial U_\eta} u\varphi\,(\nu_\eta)_i\dd S .
\end{align*}
On either graph $\dd S=\sqrt{1+b^2/\alpha^2}\dd x'=\alpha^{-1}\dd x'$.
Since $u=0$ on $\partial C_b$, the H\"older bound gives
$|u|\leq [u]_{C^s}\eta^s$ on the two graphs. Hence
\begin{align*}
 \left|\int_{\partial U_\eta}u\varphi\,(\nu_\eta)_i\dd S\right|
 &\leq\frac{2}{\alpha}[u]_{C^s}\eta^s\|\varphi\|_\infty
         \int_{|x'|<R}\dd x'
 \longrightarrow0\qquad\textnormal{as }\eta\downarrow0 .
\end{align*}
By \eqref{eq:ball} the volume integrands are dominated by locally
integrable functions on the fixed support of $\varphi$.
Letting $\eta\downarrow0$ and using $u=0$ off $C_b$,
we obtain
\begin{align*}
 \int_{\R^7} u\,\partial_i\varphi\dd x
 =-\int_{C_b}(\partial_i u)\varphi\dd x
 \qquad\textnormal{for all }1\leq i\leq7.
\end{align*}
This completes the proof.
\end{proof}

We now show that for each $h>0$,
\begin{align}\label{eq:shell}
 \begin{aligned}
 \int_{|x-z|<h}|x-z|^{-5-2s}\dd\mu(z)&\leq C h^{1-s},\\
 \int_{|x-z|>h}|x-z|^{-7-2s}\dd\mu(z)&\leq C h^{-1-s}.
 \end{aligned}
\end{align}
In fact, by~\eqref{eq:ball}, the $\mu$-measure of a shell of radius
$R$ and thickness comparable to $R$ is bounded by $CR^{6+s}$. On the
shell $2^{-k-1}h\leq|x-z|<2^{-k}h$, the first integral is bounded
by $CR^{6+s}R^{-5-2s}=CR^{1-s}$ with $R=2^{-k}h$. Similarly, on
$2^kh<|x-z|\leq2^{k+1}h$, the bound for the second integral is
$CR^{6+s}R^{-7-2s}=CR^{-1-s}$ with $R=2^kh$. Summing over $k\geq0$
gives the estimates
\begin{align*}
 C h^{1-s}\sum_{k\geq0}2^{-k(1-s)}
 \quad\textnormal{and}\quad C h^{-1-s}\sum_{k\geq0}2^{-k(1+s)}.
\end{align*}
Both series converge since $0<s<1$, which proves~\eqref{eq:shell}.

\subsection{The first variation}

By the boundary condition in \eqref{eq:problem} we have
$\Gamma(1+s)^2q^2=\Lambda^2$. In the following lemma we will see
how this equality gives the cancellation of the two boundary
integrals in the first variation.

\begin{lemma}\label{lem:first-var}
Let $u$ be a normalized profile on $C_b$. Then
\begin{align*}
 F_\Psi'(0)=0\qquad\textnormal{for all }\Psi\in C_c^\infty(\R^7;\R^7).
\end{align*}
\end{lemma}

\begin{proof}
\Needspace{5\baselineskip}
\noindent\textbf{Case I.} $0\notin\operatorname{supp}\Psi$.
The Pohozaev
identity on a bounded domain will give the boundary term in the
first variation. Cutting off $u$ to apply the identity also changes
its fractional Laplacian where $\Psi\ne0$. We compute this change
and its contribution to the kinetic energy.

Let $\zeta$ be a smooth radial function supported in an
annulus such that $\zeta\equiv1$ in a neighborhood of
$\operatorname{supp}\Psi$, and let $w:=\zeta u$. Applying
\textbf{Lemma~\ref{lem:truncation}} to a slightly larger annulus, we
obtain a bounded smooth domain $\Omega_0\subset C_b$ which agrees
with $C_b$ in a neighborhood of $\operatorname{supp}\zeta$. Hence
$w=0$ outside $\Omega_0$.

\Needspace{5\baselineskip}
\noindent\textbf{Claim I.} We have $w\in H^s(\R^7)$ and
$(-\Delta)^s w\in L^\infty(\Omega_0)\cap C^\infty(\Omega_0)$.

\noindent (a) Choose $R>0$ such that
$\operatorname{supp}\zeta\subset B_{R/2}$. Using
$Dw=\zeta(x)Du+u(z)D\zeta$ and then polar coordinates centered
at $z$, we obtain
\begin{align*}
 |Dw|^2
 &\leq2\|\zeta\|_\infty^2|Du|^2+
      2\|\nabla\zeta\|_\infty^2|u(z)|^2|x-z|^2,\\
 \iint_{B_R\times B_R}|Dw|^2K\dd x\dd z
 &\leq C[u]_{H^s(B_R)}^2+
 C\|u\|_{L^2(B_R)}^2\int_0^{2R}r^{1-2s}\dd r<\infty .
\end{align*}
For $x\in B_{R/2}$ and $z\notin B_R$, we have $|x-z|\geq |z|/2$.
Consequently,
\begin{align*}
 \iint_{B_R\times B_R^c}|Dw|^2K\dd x\dd z
 \leq C\|w\|_2^2\int_R^\infty r^{-1-2s}\dd r
 =C\|w\|_2^2\frac{R^{-2s}}{2s}.
\end{align*}
By symmetry and compact support this proves the assertion.

\noindent (b) We now estimate $(-\Delta)^s w$ in $\Omega_0$. In the
integral in \eqref{eq:lap} with $|x-z|>\epsilon$, use the identity
\begin{align*}
 Dw=\zeta(x)Du+u(x)D\zeta-D\zeta\,Du .
\end{align*}
Letting $\epsilon\downarrow0$ gives
\begin{align*}
 (-\Delta)^s(\zeta u)(x)
  &=\zeta(x)(-\Delta)^s u(x)+u(x)(-\Delta)^s\zeta(x)\\
  &\quad-c\int(\zeta(x)-\zeta(z))(u(x)-u(z))K\dd z .
\end{align*}
Since $(-\Delta)^s u=0$ in $C_b$, the first term vanishes. Moreover,
$\zeta$ is smooth and $u$ is $s$-H\"older continuous. Hence the last
integral over $r=|x-z|<1$ is bounded in absolute value by
\begin{align*}
 C\int_0^1 r^{1+s}r^{-7-2s}r^6\dd r=C\int_0^1r^{-s}\dd r<\infty .
\end{align*}
For $r\geq1$ use $|D\zeta|\leq2\|\zeta\|_\infty$ and
$|Du|\leq [u]_{C^s}r^s$. The resulting bound is
$C\int_1^\infty r^{-1-s}\dd r=C/s$. Thus the product of the two
differences is absolutely integrable against $K\dd z$ uniformly in $x$.
The factor $u(x)$ in the second term is bounded on $\Omega_0$.

\noindent (c) To see that $(-\Delta)^s w$ is smooth in the interior, take
$\overline{B_{2r}(x_0)}\subset C_b$ and $\eta\in C_c^\infty(C_b)$
equal to one on $B_{2r}(x_0)$. Split $w=f+(1-\eta)w$ with
$f=\eta w$. For $f$ average the two substitutions $z=x+y$ and
$z=x-y$ in the truncated integral. Since $(1-\eta(x))w(x)=0$
on $B_r(x_0)$, we obtain there
\begin{align*}
 (-\Delta)^s w(x)
 &=\frac c2\int_{\R^7}
 \frac{2f(x)-f(x+y)-f(x-y)}{|y|^{7+2s}}\dd y\\
 &\quad-c\int_{\R^7}\frac{(1-\eta(z))w(z)}{|x-z|^{7+2s}}\dd z .
\end{align*}
For any derivative $f_k$ of order $k$ of $f\in C_c^\infty$, Taylor's
formula gives
\begin{align*}
 f_k(x+y)+f_k(x-y)-2f_k(x)
  &=\int_{-1}^1(1-|t|)\,y\cdot\nabla^2 f_k(x+ty)y\dd t .
\end{align*}
Thus the absolute value is at most
$\min\{\|\nabla^2 f_k\|_\infty|y|^2,4\|f_k\|_\infty\}$. After division
by the kernel denominator the radial integrals are bounded by
$C_k(\int_0^1 t^{1-2s}\dd t+\int_1^\infty t^{-1-2s}\dd t)$.
The same estimate applies to $\zeta$, proving also the boundedness
of $(-\Delta)^s\zeta$ used above. In the second integral $|x-z|\geq r$
on the support of the numerator, so differentiation costs at most
$C_k r^{-7-2s-k}\|w\|_1$. Thus both terms are smooth, which proves
\textbf{Claim I}.

In particular, if $2s\leq1$, then $(-\Delta)^s w$ belongs
locally to $C^\sigma$ for some $\sigma>1-2s$. Thus $w$ satisfies the
assumptions of the generalized Pohozaev identity of Djitte, Fall and
Weth~\cite[Theorem~1.2]{DFW}.

We now compute the first variation for $w$.
Denote by $E_\Psi^f$ the kinetic energy increment in~\eqref{eq:relative}
with profile $f$, where $f=u$ or $w$. For $w$ the two energies are
finite. In the term for $w\circ T_\tau$ we can therefore make the
change of variables from $(x,z)$ to $(T_\tau(x),T_\tau(z))$ over
the whole space. With $m=7+2s$ and $Y=S_\tau(x)-S_\tau(z)$ this gives
\begin{align*}
 E_\Psi^w(\tau)&=\frac c2\iint |Dw|^2(\mathcal K_\tau-K)\dd x\dd z,
 &\mathcal K_\tau&=j_\tau(x)j_\tau(z)|Y|^{-m}.
\end{align*}
By \textbf{Lemma~\ref{lem:diff-energy}}, $\dot j_0=-\operatorname{div}\Psi$
and $\dot Y_0=-D\Psi$. The three factors give
\begin{align*}
 \dot{\mathcal K}_0
 &=(\dot j_0(x)+\dot j_0(z))K
       -m|x-z|^{-m-2}(x-z)\cdot\dot Y_0\\
 &=-K\left[
 \operatorname{div}\Psi(x)+\operatorname{div}\Psi(z)
 -(7+2s)\frac{(x-z)\cdot D\Psi}{|x-z|^2}
 \right].
\end{align*}
For completeness, the bound for the derivative of the transformed
kernel also holds on the whole space, uniformly for small $|\tau|$.
Indeed, $S_\tau-I$ vanishes outside a fixed ball, and by the
estimates in \textbf{Lemma~\ref{lem:diff-energy}} we have
\begin{align*}
 |\dot Y|&\leq\|\nabla\dot S_\tau\|_\infty |x-z|\leq C|Y|,\\
 |\partial_\tau\mathcal K_\tau|
 &\leq 2\|j_\tau\|_\infty\|\dot j_\tau\|_\infty |Y|^{-m}
   +m\|j_\tau\|_\infty^2 |Y|^{-m-1}|\dot Y|
 \leq C|x-z|^{-m}.
\end{align*}
Thus $C|Dw|^2 K$ is an integrable majorant by \textbf{Claim I}.
This justifies differentiation under the integral.
The kernel in \cite[(1.6)]{DFW} is $-(c/2)\dot{\mathcal K}_0$.
Writing $\mathcal E_\Psi(w,w)$ for the corresponding form, we get
\begin{align*}
 (E_\Psi^w)'(0)&=\frac c2\iint |Dw|^2\dot{\mathcal K}_0\dd x\dd z
                 =-\mathcal E_\Psi(w,w).
\end{align*}
Let $d_0$ be the distance to $\partial\Omega_0$ and $\nu_0$ its
exterior unit normal. The identity \cite[(1.9)]{DFW} reads
\begin{align*}
 \mathcal E_\Psi(w,w)
 +\Gamma(1+s)^2\int_{\partial\Omega_0}
           \left(\frac{w}{d_0^s}\right)^2\Psi\cdot\nu_0\dd S
 =-2\int_{\Omega_0}(\nabla w\cdot\Psi)(-\Delta)^s w\dd x .
\end{align*}
At points of $\partial\Omega_0\cap\operatorname{supp}\Psi$ the two
domains agree locally. Thus in a sufficiently small neighborhood
of each such point $d_0=\delta$, $w=u$, and the boundary trace
of $w/d_0^s$ is $Q$. The normals agree there as well. Elsewhere
on $\partial\Omega_0$ the field is zero. Solving for
$-\mathcal E_\Psi(w,w)$ yields
\begin{align}\label{eq:poho}
 (E_\Psi^w)'(0)=
 \Gamma(1+s)^2\int_{\partial C_b} Q^2\Psi\cdot\nu\dd S
 +2\int_{C_b}(\nabla w\cdot\Psi)(-\Delta)^s w\dd x ,
\end{align}
where $\nu$ is the exterior unit normal to $C_b$.

In order to compute the change in the kinetic energy due to the
cutoff, let $v:=u-w$, $p_\tau:=w\circ T_\tau-w$
and $H=\operatorname{supp}\Psi$. Choose $d>0$ such that $\zeta=1$
when $\dist(x,H)<2d$. For $\dist(x,H)<d$ set
\begin{align*}
 A(x)=c\int v(z)K\dd z
\end{align*}
and note that $|x-z|\geq d$ whenever $v(z)\ne0$. Since $x$ ranges
over a bounded set, the derivatives of order $k$ of the integrand
are bounded by $C_{k,d}|v(z)|$ on bounded sets and by
$C_k|z|^{-7-s-k}$ for large $|z|$. In particular, $A$ is smooth
and bounded on this neighborhood. For such $x$ in $C_b$ we have
\begin{align*}
 (-\Delta)^s v(x)=c\int(0-v(z))K\dd z=-A(x),\qquad
 (-\Delta)^s w(x)=0-(-\Delta)^s v(x)=A(x).
\end{align*}
For $|\tau|\|\Psi\|_\infty<d$ and $x\in H$, both $v(x)$ and
$v(T_\tau(x))$ vanish. Off $H$ the map $T_\tau$ fixes $x$. Thus
$v\circ T_\tau=v$, $\operatorname{supp}p_\tau\subset H$ and
$u_\tau=w+p_\tau+v$. By expanding the squares and using
$v(x)p_\tau(x)=v(z)p_\tau(z)=0$, we obtain
\begin{align*}
 |Du_\tau|^2-|Du|^2
   &=2(Dw+Dv)Dp_\tau+|Dp_\tau|^2,\\
 |D(w+p_\tau)|^2-|Dw|^2
   &=2Dw\,Dp_\tau+|Dp_\tau|^2,\\
 Dv\,Dp_\tau&=-v(x)p_\tau(z)-v(z)p_\tau(x).
\end{align*}
Both products in the last line are integrable against $K\dd x\dd z$
by the preceding estimates on the support of $p_\tau$. Subtracting
the second equality from the first and interchanging $x$ and $z$
in one of the products, we obtain
\begin{align*}
 E_\Psi^u(\tau)-E_\Psi^w(\tau)
 &=c\iint Dv\,Dp_\tau K\dd x\dd z\\
 &=-2c\iint p_\tau(x)v(z)K\dd x\dd z
 =-2\int p_\tau A\dd x .
\end{align*}
Here and below the integral involving $A$ can be taken over $H$.

\Needspace{5\baselineskip}
\noindent\textbf{Claim II.} We have
\begin{align*}
 \frac{p_\tau}{\tau}\longrightarrow\nabla w\cdot\Psi
 \qquad\textnormal{in }L^1(\R^7)\quad\textnormal{as }\tau\longrightarrow0.
\end{align*}
Indeed, by \textbf{Lemma~\ref{lem:grad-bound}},
$\nabla w=\zeta\nabla u+u\nabla\zeta\in L^1(\R^7)$, which implies
that $w\in W^{1,1}(\R^7)$. For $\tau\ne0$ write
$L_\tau f=(f\circ T_\tau-f)/\tau$.
For any smooth function $f$ with compact support, we have
\begin{align*}
 L_\tau f(x)
   =\int_0^1\nabla f(x+\theta\tau\Psi(x))\cdot\Psi(x)\dd\theta .
\end{align*}
The integrand converges uniformly on $H\times[0,1]$ to
$\nabla f(x)\cdot\Psi(x)$ and vanishes for $x\notin H$.
Thus $L_\tau f\to\nabla f\cdot\Psi$ in $L^1$ for such $f$. Making
the change of variables $y=T_{\theta\tau}(x)$ for each $\theta$ gives
the estimate
\begin{align*}
 \|L_\tau f\|_1
 &\leq\|\Psi\|_\infty\int_0^1\int_{\R^7}
       |\nabla f(y)|j_{\theta\tau}(y)\dd y\dd\theta
 \leq C\|\Psi\|_\infty\|\nabla f\|_1
\end{align*}
with $C$ independent of small $\tau$. For each fixed $\tau\ne0$,
$\|f\circ T_\tau\|_1\leq C\|f\|_1$, so $L_\tau$ is continuous on
$L^1$ with norm at most $(C+1)/|\tau|$. Approximating in $W^{1,1}$
at this fixed $\tau$ therefore extends the uniform estimate to all
$f\in W^{1,1}$. Now choose $f_k\in C_c^\infty$ with $f_k\to w$ in
$W^{1,1}$. We have
\begin{align*}
 \|L_\tau w-\nabla w\cdot\Psi\|_1
 &\leq \|L_\tau(w-f_k)\|_1+\|L_\tau f_k-\nabla f_k\cdot\Psi\|_1\\
 &\quad +\|\Psi\|_\infty\|\nabla(w-f_k)\|_1,\\
 \limsup_{\tau\to0}\|L_\tau w-\nabla w\cdot\Psi\|_1
 &\leq (C+1)\|\Psi\|_\infty\|\nabla(w-f_k)\|_1.
\end{align*}
Letting $k\to\infty$ proves \textbf{Claim II}. In particular, for any
$\Psi\in C_c^\infty(\R^7;\R^7)$ we have
\begin{align}\label{eq:L1-flow}
 \frac{u\circ T_\tau-u}{\tau}\longrightarrow\nabla u\cdot\Psi
 \qquad\textnormal{in }L^1(\R^7).
\end{align}
Indeed, we may take $w=\zeta u$ with $\zeta$ any smooth compactly
supported cutoff equal to one near $\operatorname{supp}\Psi$. Then
$u\circ T_\tau-u=w\circ T_\tau-w$ for small $|\tau|$, even if
$0\in\operatorname{supp}\Psi$.

Returning to the annular cutoff, the error in replacing $p_\tau/\tau$
by $\nabla w\cdot\Psi$ in the integral against $A$ is bounded by
$\|A\|_{L^\infty(H)}\|L_\tau w-\nabla w\cdot\Psi\|_1$. Since
$\nabla w=0$ almost everywhere off $C_b$, we obtain
\begin{align*}
 (E_\Psi^u)'(0)-(E_\Psi^w)'(0)
 &=-2\int(\nabla w\cdot\Psi) A\dd x\\
 &=-2\int_{C_b}(\nabla w\cdot\Psi)(-\Delta)^s w\dd x .
\end{align*}
This cancels the last term of \eqref{eq:poho}. In particular,
\begin{align*}
 (E_\Psi^u)'(0)
 =\Gamma(1+s)^2\int_{\partial C_b}Q^2\Psi\cdot\nu\dd S .
\end{align*}
On the other hand, by the divergence theorem on a truncated cone
whose two radial ends are disjoint from $\operatorname{supp}\Psi$, we have
\begin{align*}
 P_\Psi'(0)=\Lambda^2\int_{C_b}\dot j_0\dd x
  =-\Lambda^2\int_{C_b}\operatorname{div}\Psi\dd x
  =-\Lambda^2\int_{\partial C_b}\Psi\cdot\nu\dd S .
\end{align*}
Adding the two derivatives and using
$Q=q=\Lambda/\Gamma(1+s)$ on the regular part of the free boundary,
we obtain
\begin{align*}
 F_\Psi'(0)=\big(\Gamma(1+s)^2 q^2-\Lambda^2\big)
              \int_{\partial C_b}\Psi\cdot\nu\dd S=0.
\end{align*}

\Needspace{5\baselineskip}
\noindent\textbf{Case II.} $0\in\operatorname{supp}\Psi$.
Let $\chi_0\in C_c^\infty(B_2)$ be such that
$\chi_0\equiv1$ on $B_1$. For any $0<h<1$, define
\begin{align*}
 \Psi_h(x):=\chi_0(x/h)\Psi(x),\qquad
 \widehat\Psi_h(X):=\chi_0(X)\Psi(hX).
\end{align*}
Here $\Psi_h$ is the part of $\Psi$ supported near the origin.
Since $\Psi_h(hX)=\widehat\Psi_h(X)$, homogeneity gives
\begin{align*}
 u(hX+\tau\Psi_h(hX))=h^s u(X+(\tau/h)\widehat\Psi_h(X)).
\end{align*}
In the kinetic term put $x=hX$, $z=hZ$. Both squares acquire the
factor $h^{2s}$, the kernel the factor $h^{-7-2s}$ and the measure
the factor $h^{14}$. In the volume term the positive factor $h^s$
does not affect the sign of $u$, so only the Jacobian $h^7$ remains.
Thus for each fixed $h$ and sufficiently small $|\tau|$,
\begin{align*}
 E_{\Psi_h}(\tau)&=h^{2s}h^{-7-2s}h^{14}
                      E_{\widehat\Psi_h}(\tau/h)
                  =h^7 E_{\widehat\Psi_h}(\tau/h),\\
 P_{\Psi_h}(\tau)&=h^7 P_{\widehat\Psi_h}(\tau/h).
\end{align*}
Adding and then using the chain rule gives
\begin{align*}
 F_{\Psi_h}(\tau)=h^7 F_{\widehat\Psi_h}(\tau/h),\qquad
 F_{\Psi_h}'(0)=h^6 F_{\widehat\Psi_h}'(0).
\end{align*}
We give a uniform estimate for the last derivative. For
$\Phi\in C_c^\infty(B_{R/2};\R^7)$, let $\dot{\mathcal K}_0[\Phi]$
denote the kernel derivative computed above with $\Psi$ replaced by
$\Phi$. Since $|D\Phi|\leq\|\nabla\Phi\|_\infty|x-z|$, we have
$|\dot{\mathcal K}_0[\Phi]|\leq C\|\nabla\Phi\|_\infty K$.
The integral over $B_R^2$ and the volume term therefore satisfy
\begin{align*}
 F_{\Phi,R}'(0)
 &=\frac c2\iint_{B_R^2}|Du|^2\dot{\mathcal K}_0[\Phi]\dd x\dd z
    -\Lambda^2\int_{C_b}\operatorname{div}\Phi\dd x,\\
 |F_{\Phi,R}'(0)|
 &\leq C\|\nabla\Phi\|_\infty
      \big([u]_{H^s(B_R)}^2+\Lambda^2|B_R|\big).
\end{align*}
For the remaining pairs, set $p_\tau=u\circ(I+\tau\Phi)-u$.
It suffices by symmetry to take $x\in B_{R/2}$ and $z\in B_R^c$.
Then $p_\tau(z)=0$ and the difference of the squares is
$2Du\,p_\tau(x)+p_\tau(x)^2$. Using both orders of the pair gives
\begin{align*}
 \frac{F_\Phi(\tau)-F_{\Phi,R}(\tau)}{\tau}
 =c\int_{B_{R/2}}\frac{p_\tau(x)}{\tau}\!
 \int_{B_R^c}\big[2u(x)-2u(z)+p_\tau(x)\big]K\dd z\dd x .
\end{align*}
Denote the inner integral by $J_\tau(x)$. Since $|x-z|\geq|z|/2$,
uniformly for $x\in B_{R/2}$ we have
\begin{align*}
 |J_0(x)|&\leq C_R\int_R^\infty(1+r^s)r^{-1-2s}\dd r<\infty,\\
 |J_\tau(x)-J_0(x)|&\leq C\|p_\tau\|_\infty\int_R^\infty r^{-1-2s}\dd r
 \leq C_R[u]_{C^s}|\tau|^s\|\Phi\|_\infty^s .
\end{align*}
By \eqref{eq:L1-flow} the $L^1$ norms of $p_\tau/\tau$ are bounded
as $\tau\to0$. Hence the integral against $J_\tau-J_0$ tends to
zero, and the one against $J_0$ converges by the same $L^1$ limit.
We conclude that
\begin{align*}
 F_\Phi'(0)-F_{\Phi,R}'(0)
 &=2c\int_{B_{R/2}}(\nabla u(x)\cdot\Phi(x))
       \int_{B_R^c}(u(x)-u(z))K\dd z\dd x,\\
 |F_\Phi'(0)-F_{\Phi,R}'(0)|
 &\leq C_R\|\Phi\|_\infty\|\nabla u\|_{L^1(B_{R/2})}.
\end{align*}
These formulas show that $F_\Phi'(0)$ is linear in $\Phi$ and
$|F_\Phi'(0)|\leq C_R\|\Phi\|_{C^1}$ for fixed $R$ and $u$.
Taking $R=5$ and $\Phi=\widehat\Psi_h$, we have
\begin{align*}
 \|\widehat\Psi_h\|_{C^1}
 \leq\|\chi_0\|_{C^1}\|\Psi\|_\infty
     +h\|\chi_0\|_\infty\|\nabla\Psi\|_\infty\leq C .
\end{align*}
Since $\Psi-\Psi_h$ vanishes on $B_h$, by \textbf{Case I} and the
linearity of the first variation, we obtain
\begin{align*}
 |F_\Psi'(0)|=|F_{\Psi_h}'(0)|\leq Ch^6\longrightarrow0
 \qquad\textnormal{as } h\longrightarrow0^+ .
\end{align*}
This completes the proof.
\end{proof}

For a smooth path with initial velocity $\Psi$ and initial
acceleration $Z$, \eqref{eq:path} and \textbf{Lemma~\ref{lem:first-var}}
give
\begin{align*}
 F_{\rm path}''(0)=F_\Psi''(0)+F_Z'(0)=F_\Psi''(0).
\end{align*}
Thus the second variation depends only on the initial velocity.

\subsection{A formula for the second variation}

In this subsection repeated indices are summed from $1$ to $7$.
For a smooth function $v$, twice differentiating
$v(x+\tau\Psi(x))$ at $\tau=0$ gives
$\Psi_i(x)\Psi_j(x)\partial_i\partial_j v(x)$. When integrating by
parts to remove one derivative of $v$, a derivative can fall on
$\Psi_i\Psi_j$. This motivates the choice
\begin{align*}
 M_{ij}=\Psi_i\Psi_j,\qquad
 W_j=\partial_i M_{ij}=(\operatorname{div}\Psi)\Psi_j+
                          (\Psi\cdot\nabla)\Psi_j .
\end{align*}
Adding the first variation in the direction $W$ will cancel these
terms. The cancellation is performed with $\epsilon>0$ fixed.
It is the first variation of the original energy, obtained after
letting $\epsilon\downarrow0$, that vanishes by stationarity.

\begin{lemma}\label{lem:smooth-hess}
For any $\epsilon>0$, we have
\begin{align}\label{eq:smooth-hess}
 \begin{aligned}
 &(E^\epsilon_\Psi)''(0)+(E^\epsilon_W)'(0)
       +P_\Psi''(0)+P_W'(0)\\
 &\qquad=c\iint(g_x\nabla u(z)-g_z\nabla u(x))\cdot D\Psi\,
                     K_\epsilon\dd x\dd z .
 \end{aligned}
\end{align}
\end{lemma}

\begin{proof}
To begin, for $v\in L^1_{\rm loc}(\R^7)$ and
$\varphi\in C^\infty(\R^7)$, let
\begin{align*}
 B_\Psi(v,\varphi;\tau)
 &:=\int\big(v(x+\tau\Psi(x))-v(x)\big)\varphi(x)\dd x\\
 &=\int v(y)\big[\varphi(S_\tau(y))j_\tau(y)-\varphi(y)\big]\dd y .
\end{align*}
For the second equality one first restricts the integral to a ball
containing $\operatorname{supp}\Psi$ and substitutes $y=T_\tau(x)$
in the first term. This ball is mapped onto itself. Thus the
equality holds even when $v\varphi$ is not integrable at infinity.
The bracket
$H_\tau(y)=\varphi(S_\tau(y))j_\tau(y)-\varphi(y)$ and all its
$\tau$-derivatives are smooth and supported in the same ball.
Consequently $B_\Psi$ can be differentiated by integrating the
derivatives of $H_\tau$ against $v$.

\Needspace{5\baselineskip}
\noindent\textbf{Claim I.} For any such $v$ and $\varphi$, we have
\begin{align}\label{eq:transport}
 B_\Psi''(v,\varphi;0)+B_W'(v,\varphi;0)
 =\int v\,\partial_j(M_{ij}\partial_i\varphi)\dd x.
\end{align}

Indeed, to identify the derivatives of $H_\tau$, first take
$v=f\in C_c^\infty$.
In the original variables $\Psi(x)$ is fixed when $\tau$ varies.
Differentiating there and integrating by parts gives
\begin{align*}
 \int f\,\dot H_0\dd x
 &=\int\varphi\Psi_i\partial_i f\dd x
   =-\int f\,\partial_i(\varphi\Psi_i)\dd x,\\
 \int f\,\ddot H_0\dd x
 &=\int\varphi M_{ij}\partial_i\partial_j f\dd x\\
 &=-\int\partial_i(\varphi M_{ij})\,\partial_j f\dd x
   =\int f\,\partial_j\partial_i(\varphi M_{ij})\dd x.
\end{align*}
As $f$ is arbitrary, these identities determine the smooth functions
$\dot H_0$ and $\ddot H_0$ pointwise. Integrating them against the
original $v$ gives
\begin{align*}
 B_\Psi'(v,\varphi;0)&=-\int v\,\partial_i(\varphi\Psi_i)\dd x,\\
 B_\Psi''(v,\varphi;0)&=\int v\,\partial_j\partial_i(\varphi M_{ij})\dd x .
\end{align*}
The product rule and the definition of $W$ now give
\begin{align*}
 \partial_j\partial_i(\varphi M_{ij})
 &=\partial_j(\varphi\,\partial_i M_{ij})
    +\partial_j(M_{ij}\partial_i\varphi)
 =\partial_j(\varphi W_j)+\partial_j(M_{ij}\partial_i\varphi).
\end{align*}
The first term integrates against $v$ to $-B_W'(v,\varphi;0)$,
which proves \textbf{Claim I}.

In particular, for $\varphi=1$ the right hand side of
\eqref{eq:transport} vanishes.
Since $\ind_{\{u_\tau>0\}}=\ind_{C_b}\circ T_\tau$, this case gives
\begin{align*}
 P_\Psi(\tau)&=\Lambda^2 B_\Psi(\ind_{C_b},1;\tau),\\
 P_\Psi''(0)&=\Lambda^2\int_{C_b}\partial_j\partial_i M_{ij}\dd x
              =\Lambda^2\int_{C_b}\partial_j W_j\dd x=-P_W'(0).
\end{align*}
This computation uses no derivative of the characteristic function.

We now consider the kinetic term. For fixed $\epsilon>0$, let
\begin{align*}
 A_\epsilon=\int k_\epsilon(y)\dd y,\qquad
 b_\epsilon(x)=\int u(z)K_\epsilon(x,z)\dd z,\qquad
 p_\tau=u\circ T_\tau-u .
\end{align*}
By the substitution $y=\epsilon Y$,
\begin{align*}
 A_\epsilon
 =\epsilon^{-2s}\int_{\R^7}(1+|Y|^2)^{-(7+2s)/2}\dd Y
 =\epsilon^{-2s}A_1 .
\end{align*}
The last integral is finite since the radial integrand is
$O(r^6)$ near zero and $O(r^{-1-2s})$ at infinity. In particular,
$A_\epsilon$ diverges as $\epsilon\downarrow0$, so its coefficient
in the variation must be treated before passage to the limit.

\Needspace{5\baselineskip}
\noindent\textbf{Claim II.} We have $b_\epsilon\in C^\infty(\R^7)$ and
\begin{align}\label{eq:reg-convolution}
 \nabla b_\epsilon(x)=-\int u(z)\nabla_z K_\epsilon(x,z)\dd z
 =\int\nabla u(z)K_\epsilon(x,z)\dd z .
\end{align}
Indeed, the kernel and its derivatives are bounded on bounded sets,
and for $x$ in a fixed ball and $|z|$ large we have
$|u(z)\nabla_x^k K_\epsilon(x,z)|\leq C_k|z|^{-7-s-k}$. Hence we
can differentiate under the integral sign. Since the kernel depends
only on $x-z$, we have $\nabla_x K_\epsilon=-\nabla_z K_\epsilon$,
which implies the first equality in \eqref{eq:reg-convolution}.

For the second equality take $\chi_R(z)=\chi_0(z/R)$ with $\chi_0$
as in the proof of \textbf{Lemma~\ref{lem:first-var}}. Testing the
weak gradient against $\chi_R K_\epsilon(x,\cdot)$ gives
\begin{align*}
 -\int u(z)\chi_R(z)\nabla_z K_\epsilon(x,z)\dd z
 &=\int\chi_R(z)\nabla u(z)K_\epsilon(x,z)\dd z\\
 &\quad+\int u(z)\nabla\chi_R(z)K_\epsilon(x,z)\dd z .
\end{align*}
For $R>2|x|+1$, we have $|x-z|>R/2$ when $|z|>R$. The last
integral is supported on $R\leq|z|\leq2R$ and is bounded in
absolute value by $CR^s R^{-1}R^{-7-2s}R^7=CR^{-1-s}$.
For the first integral on the right, \eqref{eq:ball} and
\eqref{eq:shell} give
\begin{align*}
 \int_{|z|>R}|\nabla u(z)|K_\epsilon(x,z)\dd z
 &\leq C\int_{|x-z|>R/2}|x-z|^{-7-2s}\dd\mu(z)
 \leq CR^{-1-s}.
\end{align*}
The integral on the left converges by the derivative bound above.
Letting $R\to\infty$ proves \eqref{eq:reg-convolution}. We will also
use that the integral of $|\nabla u(z)|K_\epsilon(x,z)$ is bounded
uniformly in $x$ for fixed $\epsilon$. Indeed, on $|x-z|<1$ it is
at most $\epsilon^{-7-2s}C\mu(B_1(x))$, and on the complement we
use the second bound in \eqref{eq:shell} with $h=1$.

Let $d_\tau(x)=u_\tau(x)^2-u(x)^2$. Subtracting the two
squares before integrating gives
\begin{align*}
 |Du_\tau|^2-|Du|^2
 &=d_\tau(x)+d_\tau(z)
      -2\big(u_\tau(x)u_\tau(z)-u(x)u(z)\big),\\
 u_\tau(x)u_\tau(z)-u(x)u(z)
 &=p_\tau(x)u(z)+u(x)p_\tau(z)+p_\tau(x)p_\tau(z).
\end{align*}
Both $p_\tau$ and $d_\tau$ are bounded and compactly supported.
For the first line, the two terms with $d_\tau$ give
\begin{align*}
 \frac12\iint\big(d_\tau(x)+d_\tau(z)\big)K_\epsilon\dd x\dd z
 &=\int d_\tau(x)\left(\int k_\epsilon(x-z)\dd z\right)\dd x\\
 &=A_\epsilon B_\Psi(u^2,1;\tau).
\end{align*}
For the second line, symmetry in $x,z$ gives
\begin{align*}
 \iint\big(p_\tau(x)u(z)+u(x)p_\tau(z)\big)K_\epsilon\dd x\dd z
 &=2\int p_\tau(x)b_\epsilon(x)\dd x\\
 &=2B_\Psi(u,b_\epsilon;\tau).
\end{align*}
The integrals are absolutely convergent by the bounds on $A_\epsilon$
and $b_\epsilon$ and the nonnegativity of $u$. Inserting the factors
$1/2$ and $-2$ from the energy and the mixed product, we obtain
\begin{align}\label{eq:reg-relative}
 \begin{aligned}
 E^\epsilon_\Psi(\tau)/c
 &=A_\epsilon B_\Psi(u^2,1;\tau)-2B_\Psi(u,b_\epsilon;\tau)
       -I_\Psi(\tau),\\
 I_\Psi(\tau)&=\iint p_\tau(x)p_\tau(z)K_\epsilon(x,z)\dd x\dd z .
 \end{aligned}
\end{align}
Here $|I_\Psi(\tau)|\leq\|k_\epsilon\|_\infty\|p_\tau\|_1^2$.

\Needspace{5\baselineskip}
\noindent\textbf{Claim III.} We have
\begin{align*}
 I_\Psi'(0)=0,\qquad
 I_\Psi''(0)=2\iint g_xg_z K_\epsilon\dd x\dd z .
\end{align*}
Since the two terms involving $B_\Psi$ are smooth in
$\tau$, \eqref{eq:reg-relative} and \textbf{Lemma~\ref{lem:diff-energy}}
give $I_\Psi\in C^2$. For $\tau\ne0$ set $q_\tau=p_\tau/\tau$.
By \eqref{eq:L1-flow}, $q_\tau\to g$ in $L^1$. The identity
\begin{align*}
 q_\tau(x)q_\tau(z)-g_xg_z
   =\big(q_\tau(x)-g_x\big)q_\tau(z)+g_x\big(q_\tau(z)-g_z\big)
\end{align*}
allows us to estimate the two factors in separate variables. Indeed,
\begin{align*}
 \left|\frac{I_\Psi(\tau)}{\tau^2}
       -\iint g_xg_z K_\epsilon\dd x\dd z\right|
 &\leq\|k_\epsilon\|_\infty
       \|q_\tau-g\|_1(\|q_\tau\|_1+\|g\|_1)\longrightarrow0
\end{align*}
since $\|q_\tau\|_1$ stays bounded. Thus $I_\Psi(\tau)=O(\tau^2)$,
which together with $I_\Psi(0)=0$ gives $I_\Psi'(0)=0$. The same
argument gives $I_W'(0)=0$. Taylor's formula now gives
\begin{align*}
 \tfrac12 I_\Psi''(0)=
 \lim_{\tau\to0}\frac{I_\Psi(\tau)-I_\Psi(0)-\tau I_\Psi'(0)}{\tau^2}
 =\iint g_xg_z K_\epsilon\dd x\dd z .
\end{align*}

We now combine the derivatives. By
\eqref{eq:transport} with $\varphi=1$, the coefficient of
$A_\epsilon$ in $\big((E^\epsilon_\Psi)''(0)+(E^\epsilon_W)'(0)\big)/c$
is
\begin{align*}
 B_\Psi''(u^2,1;0)+B_W'(u^2,1;0)
 =\int u^2\,\partial_j(M_{ij}\partial_i1)\dd x=0.
\end{align*}
For the term with $b_\epsilon$, the function $M_{ij}\partial_i b_\epsilon$
is smooth and compactly supported. Applying \eqref{eq:transport}
and integrating once by parts using the weak gradient of $u$, we get
\begin{align*}
 B_\Psi''(u,b_\epsilon;0)+B_W'(u,b_\epsilon;0)
 &=\int u\,\partial_j(M_{ij}\partial_i b_\epsilon)\dd x\\
 &=-\int(\partial_j u)\Psi_j\Psi_i\partial_i b_\epsilon\dd x\\
 &=-\int g_x\Psi(x)\cdot\nabla b_\epsilon(x)\dd x .
\end{align*}
Since $g\in L^1$, the uniform bound in the proof of \textbf{Claim II}
justifies the use of Fubini's theorem in \eqref{eq:reg-convolution}.
By \eqref{eq:reg-relative}, \textbf{Claim III} and the identity
$g_z=\nabla u(z)\cdot\Psi(z)$, we obtain
\begin{align*}
 \frac{(E^\epsilon_\Psi)''(0)+(E^\epsilon_W)'(0)}c
 &=2\int g_x\Psi(x)\cdot\nabla b_\epsilon(x)\dd x
      -2\iint g_xg_z K_\epsilon\dd x\dd z\\
 &=2\iint g_x\big(\Psi(x)\cdot\nabla u(z)
            -\Psi(z)\cdot\nabla u(z)\big)K_\epsilon\dd x\dd z\\
 &=2\iint g_x\nabla u(z)\cdot D\Psi\,K_\epsilon\dd x\dd z .
\end{align*}
Interchanging $x$ and $z$ in one copy of this last integral changes
$D\Psi$ to $-D\Psi$ and leaves the kernel fixed. Thus
\begin{align*}
 \iint g_x\nabla u(z)\cdot D\Psi\,K_\epsilon\dd x\dd z
 =-\iint g_z\nabla u(x)\cdot D\Psi\,K_\epsilon\dd x\dd z .
\end{align*}
Adding the two copies in these respective forms and recalling
$P_\Psi''(0)+P_W'(0)=0$ proves \eqref{eq:smooth-hess}.
\end{proof}

\subsection{Proof of the second variation formula}

\begin{proof}[Proof of \textbf{Proposition~\ref{prop:variation}}]
By \eqref{eq:reg-derivatives} applied to $\Psi$ and $W$, respectively,
and \textbf{Lemma~\ref{lem:first-var}}, we have
\begin{align*}
 &\lim_{\epsilon\downarrow0}
 \big((E^\epsilon_\Psi)''(0)+P_\Psi''(0)+(E^\epsilon_W)'(0)+P_W'(0)\big)\\
 &\qquad=E_\Psi''(0)+P_\Psi''(0)+E_W'(0)+P_W'(0)
         =F_\Psi''(0)+F_W'(0)=F_\Psi''(0).
\end{align*}
In order to take the limit on the right hand side of
\eqref{eq:smooth-hess}, let
\begin{align*}
 H_\Psi(x,z)=
 \big(g_x\nabla u(z)-g_z\nabla u(x)\big)\cdot D\Psi .
\end{align*}

\Needspace{5\baselineskip}
\noindent\textbf{Claim I.} The function $H_\Psi K$ is absolutely
integrable on $\R^7\times\R^7$.

By the homogeneity of $u$ and the proof of \textbf{Lemma~\ref{lem:grad-bound}},
for each $x\in C_b$, we can write
\begin{align*}
 \nabla u(x)=\delta(x)^{s-1}a_0(x/|x|).
\end{align*}
Here $a_0(\omega)=\delta(\omega)^{1-s}\nabla u(\omega)$ is Lipschitz
continuous on $\overline D_b$. Indeed, in a
neighborhood of the boundary this follows from
$a_0=sQ\nabla\delta+\delta\nabla Q$ on the sphere. In the remaining
part of $D_b$, $u$ is smooth and $\delta$ is bounded away from zero.
If $\delta(\omega),\delta(\sigma)\geq d>0$, then
\begin{align*}
 |\delta(\omega)^{1-s}-\delta(\sigma)^{1-s}|
 &\leq (1-s)d^{-s}|\delta(\omega)-\delta(\sigma)|
 \leq (1-s)d^{-s}|\omega-\sigma|.
\end{align*}
Thus we need only the Lipschitz continuity of the distance function
where the two sheets are equally close. By compactness these local
bounds give a uniform Lipschitz bound on $\overline D_b$.

Denote $a_x=a_0(x/|x|)$, $\Psi_x=\Psi(x)$ and
$\delta_x=\delta(x)$, and define $a_z,\Psi_z,\delta_z$ similarly.
Then for any $x,z\in C_b$ we have
\begin{align*}
 &\frac{g_x\nabla u(z)-g_z\nabla u(x)}{\delta_x^{s-1}\delta_z^{s-1}}\\
 &\quad=(a_x\cdot\Psi_x)a_z-(a_z\cdot\Psi_z)a_x\\
 &\quad=(a_x\cdot\Psi_x)(a_z-a_x)
 +\big[(a_x-a_z)\cdot\Psi_x+a_z\cdot(\Psi_x-\Psi_z)\big]a_x.
\end{align*}
On the other hand, by the triangle inequality, we have
\begin{align*}
 \left|\frac{x}{|x|}-\frac{z}{|z|}\right|
 \leq \frac{|x-z|}{|x|}+\frac{\big||z|-|x|\big|}{|x|}
 \leq\frac{2|x-z|}{|x|}.
\end{align*}
Let $M=\|\Psi\|_\infty$ and $L=\|\nabla\Psi\|_\infty$. Then the first
term in the last line of the expansion is bounded by $CM|x-z|/|x|$
and the second one by $C(M/|x|+L)|x-z|$. Estimating the two original
products separately by $CM$, we obtain
\begin{align*}
|g_x\nabla u(z)-g_z\nabla u(x)|
\leq C\delta_x^{s-1}\delta_z^{s-1}
\min\big\{M,(L+M/|x|)|x-z|\big\}.
\end{align*}
We have $|D\Psi|\leq\min\{2M,L|x-z|\}$. Furthermore, $H_\Psi$
vanishes almost everywhere if either point is outside $C_b$, by
\textbf{Lemma~\ref{lem:grad-bound}}. We estimate the integral for
$x\in B_T$ and $z\in\R^7$, splitting at an arbitrary distance $h>0$.

\noindent (a) For $|x-z|<h$, we use both factors of $|x-z|$.
Since $|x-z|^2 K=|x-z|^{-5-2s}$ and
$\delta_x^{s-1}\delta_z^{s-1}\dd x\dd z=\dd\mu(x)\dd\mu(z)$
on $C_b\times C_b$, by the first inequality in \eqref{eq:shell}
we obtain
\begin{align*}
 &\int_{B_T}\int_{|x-z|<h}|H_\Psi(x,z)|K\dd z\dd x\\
 &\quad\leq C\int_{B_T}L\left(L+\frac M{|x|}\right)
        \int_{|x-z|<h}|x-z|^{-5-2s}\dd\mu(z)\dd\mu(x)\\
 &\quad\leq Ch^{1-s}
       \left(L^2\mu(B_T)+LM\int_{B_T}|x|^{-1}\dd\mu(x)\right)
 \leq Ch^{1-s}\big(L^2T^{6+s}+LMT^{5+s}\big).
\end{align*}
Here we used the two integrals in polar coordinates in the proof of
\textbf{Lemma~\ref{lem:grad-bound}}. In particular, the factor
$1/|x|$ arising from the difference of the two directions is
integrable even at the vertex.

\noindent (b) On the other hand, for $|x-z|\geq h$ we use the
bound $CM^2\delta_x^{s-1}\delta_z^{s-1}$ for $|H_\Psi(x,z)|$
in $C_b\times C_b$. By the second inequality in \eqref{eq:shell}
we obtain
\begin{align*}
 \int_{B_T}\int_{|x-z|\geq h}|H_\Psi(x,z)|K\dd z\dd x
 &\leq CM^2\int_{B_T}
       \int_{|x-z|\geq h}|x-z|^{-7-2s}\dd\mu(z)\dd\mu(x)\\
 &\leq CM^2h^{-1-s}T^{6+s}.
\end{align*}
Take $T$ such that $\operatorname{supp}\Psi\subset B_T$. Since
$H_\Psi(x,z)=H_\Psi(z,x)$ and $H_\Psi=0$ on $B_T^c\times B_T^c$,
by (a) and (b) with $h=1$ we obtain
\begin{align*}
 \iint |H_\Psi|K\dd x\dd z
 \leq 2\int_{B_T}\int_{\R^7}|H_\Psi|K\dd z\dd x<\infty ,
\end{align*}
which proves \textbf{Claim I}. Now $K_\epsilon\to K$ for $x\ne z$
and $|H_\Psi K_\epsilon|\leq |H_\Psi|K$. Hence by the dominated
convergence theorem applied to \eqref{eq:smooth-hess} we obtain
\eqref{eq:hessian}.

\Needspace{5\baselineskip}
\noindent\textbf{Claim II.} Let
$\Psi^{(h)}:=(1-\chi_0(\cdot/h))\Psi$ for $0<h<1$. Then
$F_{\Psi^{(h)}}''(0)\to F_\Psi''(0)$ as $h\downarrow0$.

Indeed, if $x,z\notin B_{2h}$, then the two fields agree at both
points, which implies that $H_{\Psi^{(h)}}(x,z)=H_\Psi(x,z)$.
By symmetry and the triangle inequality, we have
\begin{align*}
 |F_{\Psi^{(h)}}''(0)-F_\Psi''(0)|
 &\leq 2c\int_{B_{2h}}\int_{\R^7}
        \big(|H_{\Psi^{(h)}}|+|H_\Psi|\big)K\dd z\dd x .
\end{align*}
Since
\begin{align*}
 \partial_i\Psi_j^{(h)}(x)
 &=\big(1-\chi_0(x/h)\big)\partial_i\Psi_j(x)
     -h^{-1}(\partial_i\chi_0)(x/h)\Psi_j(x),
\end{align*}
the bounds $M\leq C$, $L\leq C/h$ hold for both vector fields.
Taking $T=2h$ in (a) and (b) of the proof of \textbf{Claim I},
we obtain
\begin{align}\label{eq:vertex-est}
 \begin{aligned}
 |F_{\Psi^{(h)}}''(0)-F_\Psi''(0)|
 &\leq C h^{1-s}(h^{-2}h^{6+s}+h^{-1}h^{5+s})+C h^{-1-s}h^{6+s}\\
 &\leq C h^5 .
 \end{aligned}
\end{align}
This proves \textbf{Claim II}. Since $\Psi^{(h)}=0$ in $B_h$,
stability for fields supported away from the vertex gives
$F_{\Psi^{(h)}}''(0)\geq0$ for every $h\in(0,1)$. Letting
$h\longrightarrow0^+$, we obtain $F_\Psi''(0)\geq0$.
This completes the proof.
\end{proof}

\section{Some properties of the angular operators}\label{sec:angular}

In this section, we study the fractional Laplacian of homogeneous
functions in $\R^7$. We first derive an integral representation of
the corresponding operators on $\Sph^6$. By considering their action
on the spherical harmonics, we shall obtain the eigenvalues which
will be used in \textbf{Section~\ref{sec:spectral}}.

For $x=r\omega$, $r>0$, $\omega\in\Sph^6$, and a function $f$ on
$\Sph^6$, let
\begin{align*}
 v_\lambda(x):=r^\lambda f(\omega),\qquad
 P_\lambda f(\omega):=(-\Delta)^s v_\lambda(\omega).
\end{align*}
Here $s$ is fixed, $-7<\lambda<2s$, and in pointwise formulas we take
$f\in L^1(\Sph^6)$ smooth in a neighborhood of the point in question.
Before computing $P_\lambda f$, we explain the restriction on $\lambda$.
For $|\omega|=1$ we have $|\omega-z|\geq1/2$ if $|z|\leq1/2$,
and $|\omega-z|\geq |z|/2$ if $|z|\geq2$. By polar coordinates,
\begin{align*}
 \int_{|z|<1/2}|v_\lambda(z)|\dd z
 &=\|f\|_1\int_0^{1/2}r^{6+\lambda}\dd r
 =\frac{2^{-7-\lambda}}{7+\lambda}\|f\|_1,\\
 \int_{|z|>2}\frac{|v_\lambda(z)|}{|z|^{7+2s}}\dd z
 &=\|f\|_1\int_2^\infty r^{\lambda-1-2s}\dd r
 =\frac{2^{\lambda-2s}}{2s-\lambda}\|f\|_1.
\end{align*}
On the remaining annulus, only a neighborhood of $\omega$ requires
a principal value. Since $v_\lambda$ is smooth there,
\begin{align*}
 v_\lambda(\omega)-v_\lambda(\omega+z)
 =-\nabla v_\lambda(\omega)\cdot z+O(|z|^2).
\end{align*}
The integral of the linear term against $|z|^{-7-2s}$ on
$\epsilon<|z|<\eta$ is zero by oddness. The absolute value of the
integral of the remainder is bounded by
$C\int_0^\eta r^{6+2-7-2s}\dd r=C\eta^{2-2s}/(2-2s)$.
This proves the existence of the principal value.

By making the change of variables $z=rZ$ in~\eqref{eq:lap} and observing
that $|r\omega-z|>\epsilon$ if and only if $|\omega-Z|>\epsilon/r$,
we obtain
\begin{align*}
 (-\Delta)^s v_\lambda(r\omega)
 &=c\lim_{\epsilon\downarrow0}
     \int_{|\omega-Z|>\epsilon/r}
      \frac{r^\lambda(f(\omega)-v_\lambda(Z))}
           {r^{7+2s}|\omega-Z|^{7+2s}}r^7\dd Z\\
 &=r^{\lambda-2s}P_\lambda f(\omega).
\end{align*}
In the sequel, we shall consider the following three values of $\lambda$
\begin{align*}
 s,\qquad \gamma=s-1,\qquad \gamma_*=s-\tfrac72 .
\end{align*}
In fact, applying \eqref{eq:polar-gradient} with $U=u|_{\Sph^6}$
in the interior of the belt gives
\begin{align*}
 u(r\omega)&=r^s U(\omega),\\
 \partial_i u(r\omega)&=r^{s-1}
   \big(s\omega_i U(\omega)+(\nabla_S U(\omega))_i\big)
 =r^\gamma\partial_i u(\omega).
\end{align*}
By \textbf{Lemma~\ref{lem:grad-bound}}, the last equality holds
almost everywhere upon extending both sides by zero.
In order to see how
$\gamma_*$ arises, for smooth $f$ we consider the integral of
$v_\lambda(-\Delta)^s v_\lambda$ on an annulus $a<|x|<b$.
By the above identity, its radial integral is given by
\begin{align*}
 \int_a^b r^\lambda r^{\lambda-2s}r^6\dd r
 =\int_a^b r^{7-2s+2\lambda}\frac{\dd r}{r}.
\end{align*}
Since $7-2s+2\gamma_*=0$, the above integral is equal to $\log(b/a)$
when $\lambda=\gamma_*$. In particular, under the change of variables
$t=\log r$ the radial measure becomes $\dd t$. We point out that
all three exponents satisfy $-7<\lambda<2s$. In the rest of this
section we always take $\lambda\in\{s,\gamma,\gamma_*\}$ unless
otherwise specified.

\subsection{An integral representation of the angular operators}

In this subsection we use the usual surface measure on $\Sph^6$.
For simplicity, we denote $f_\omega=f(\omega)$ and define
\begin{align*}
 d_\lambda&=\tfrac72-s+\lambda,\\
 K(l,\omega,\sigma)&=[2(\cosh l-\omega\cdot\sigma)]^{-(7+2s)/2},\\
 J_\lambda(\omega,\sigma)
 &=c\int_{\mathbb R}\cosh(d_\lambda l)K(l,\omega,\sigma)\,dl.
\end{align*}
By the definition of $d_\lambda$, we have
$d_s=7/2$, $d_\gamma=5/2$ and $d_{\gamma_*}=0$.

\begin{lemma}\label{lem:kernel}
For any $\lambda\in\{s,\gamma,\gamma_*\}$, the kernel $J_\lambda$
is symmetric and satisfies
\begin{align*}
 0<J_\lambda(\omega,\sigma)\leq C_s|\omega-\sigma|^{-6-2s}
 \qquad\textnormal{for all }\omega,\sigma\in\Sph^6,\quad\omega\ne\sigma.
\end{align*}
Furthermore, for any $f\in L^1(\Sph^6)$ which is smooth in a
neighborhood of $\omega$, we have
\begin{align}\label{eq:angular}
 P_\lambda f(\omega)=p_0(\lambda)f_\omega+
 \operatorname{PV}\int_{\mathbb S^6}
 (f_\omega-f_\sigma)J_\lambda(\omega,\sigma)\,d\sigma ,
\end{align}
where $p_0(\lambda)$ is a constant given by
\begin{align}\label{eq:mass}
 p_0(\lambda)=c\int_{\mathbb S^6}\int_{\mathbb R}
 \big[\cosh((\tfrac72-s)l)-\cosh(d_\lambda l)\big]
 K(l,\omega,\sigma)\,dl\,d\sigma .
\end{align}
\end{lemma}

\begin{proof}
We use \cite[Lemma~2.1 and (2.7)--(2.10)]{BSS} with $d=7$ and
$\alpha=2s$. We point out that in our notation the operator
considered there is $-(-\Delta)^s$.

\noindent\textbf{(a)} We first give the estimates of the kernels.
For $\omega\ne\sigma$ let $r=e^l$. Since
\begin{align*}
 r^{6+\lambda}\dd r&=e^{(7+\lambda)l}\dd l,\\
 1+r^2-2r\omega\cdot\sigma&=2e^l(\cosh l-\omega\cdot\sigma),\\
 (7+\lambda)-(7/2+s)&=7/2-s+\lambda=d_\lambda ,
\end{align*}
we obtain
\begin{align*}
 U_\lambda(\omega,\sigma)
 &=c\int_0^\infty\frac{r^{6+\lambda}}
 {(1+r^2-2r\omega\cdot\sigma)^{7/2+s}}\dd r\\
 &=c\int_\R e^{(7/2-s+\lambda)l}K(l,\omega,\sigma)\dd l
 =J_\lambda(\omega,\sigma).
\end{align*}
Here we have used the fact that $K$ is even with respect to $l$,
so that the last integral is unchanged if we replace $e^{d_\lambda l}$
by $(e^{d_\lambda l}+e^{-d_\lambda l})/2$. This also gives the
symmetry with respect to $\omega$ and $\sigma$ since $K$ depends
on these two points only through $\omega\cdot\sigma$.
We use the same notation for $\lambda=0$.

Let $\rho=|\omega-\sigma|$. For $|l|\leq1$ we have
$2(\cosh l-\omega\cdot\sigma)\geq l^2+\rho^2$. Thus the integral
over this interval is bounded by
\begin{align*}
 C\int_{-1}^1(l^2+\rho^2)^{-7/2-s}\dd l
 \leq C\rho^{-6-2s}\int_\R(1+v^2)^{-7/2-s}\dd v .
\end{align*}
On the other hand, for $|l|\geq1$ we have
\begin{align*}
 2(\cosh l-\omega\cdot\sigma)&\geq 2(\cosh l-1)
 =e^{|l|}(1-e^{-|l|})^2\geq (1-e^{-1})^2 e^{|l|}.
\end{align*}
Since $|d_\lambda|\leq 7/2$, the integral over $|l|\geq1$ is at
most $C_s\int_1^\infty e^{-sl}\dd l=C_s e^{-s}/s$.
Combining the above estimates and using $0<\rho\leq2$, we obtain
the desired upper bound for $J_\lambda$.

We next show that $J_0-J_\lambda$ is integrable in $\sigma$.
The constant terms cancel in the difference of the two hyperbolic
cosines in \eqref{eq:mass}, and their first derivatives at zero
vanish. Thus for $|l|\leq1$ this difference is bounded in absolute
value by $Cl^2$. Letting $l=\rho v$, we have
\begin{align*}
 |J_0-J_\lambda|
 &\leq C_s+C\int_{-1}^1\frac{l^2}{(l^2+\rho^2)^{7/2+s}}\dd l\\
 &\leq C_s+C\rho^{2+1-7-2s}
              \int_\R\frac{v^2}{(1+v^2)^{7/2+s}}\dd v
 \leq C_s(1+\rho^{-4-2s}).
\end{align*}
In order to integrate the last expression, write
$\sigma=\cos r\,\omega+\sin r\,\xi$ with $0<r<\pi$ and
$\xi\in\Sph^6\cap\omega^\perp$. Since
$\rho=2\sin(r/2)$ and $\dd\sigma=(\sin r)^5\dd r\dd\xi$, we obtain
\begin{align*}
 \int_{r<1}\rho^{-4-2s}\dd\sigma
 \leq C\int_0^1 r^{5-4-2s}\dd r=\frac C{2-2s}<\infty .
\end{align*}

\noindent\textbf{(b)} We now prove \eqref{eq:angular}.
If $f$ is bounded and smooth near $\omega$, the cited lemma applies
because $-7<\lambda<2s$. After changing the sign, its two terms are
\begin{align*}
 &\PV\int_{\Sph^6}(f_\omega-f_\sigma)J_0\dd\sigma
   +\int_{\Sph^6} f_\sigma(J_0-J_\lambda)\dd\sigma\\
 &\qquad=\PV\int_{\Sph^6}(f_\omega-f_\sigma)J_\lambda\dd\sigma
       +f_\omega\int_{\Sph^6}(J_0-J_\lambda)\dd\sigma .
\end{align*}
The last integral is independent of $\omega$ by rotational invariance.
To see explicitly why the angular principal value exists, in the
above coordinates we have
\begin{align*}
 f_\omega-f_\sigma&=-r\nabla_S f(\omega)\cdot\xi+O(r^2),\\
 \int_{\Sph^6\cap\omega^\perp}
      \nabla_S f(\omega)\cdot\xi\dd\xi&=0.
\end{align*}
Since $J_\lambda$ is independent of $\xi$ at a fixed $r$, the
linear term makes no contribution on any annulus centered at
$\omega$. On $0<r<\eta$ the remainder contributes at most
$C\int_0^\eta r^2r^{-6-2s}r^5\dd r=C\eta^{2-2s}/(2-2s)$.

Finally, for $f\in L^1$ we apply the above formula to $\eta f$, where $\eta$ is
smooth, supported in the smoothness neighborhood and equal to one
near $\omega$. The contribution of $(1-\eta)f$ to either side is
\begin{align*}
 -\int_{\Sph^6}(1-\eta(\sigma))f_\sigma J_\lambda(\omega,\sigma)\dd\sigma ,
\end{align*}
by polar coordinates and absolute convergence away from the cap.
This proves the lemma.
\end{proof}

For any two real-valued Lipschitz continuous functions $f$ and $g$ on
$\Sph^6$, we consider the bilinear form
\begin{align}\label{eq:angularform}
\begin{aligned}
 \langle f,P_\lambda g\rangle
 &=p_0(\lambda)\int_{\mathbb S^6}fg\,d\omega\\
 &\quad+\frac12\iint_{(\mathbb S^6)^2}
 (f_\omega-f_\sigma)(g_\omega-g_\sigma)
 J_\lambda(\omega,\sigma)\,d\omega\,d\sigma .
\end{aligned}
\end{align}
In fact, if $f$ and $g$ are smooth, then by interchanging $\omega$
and $\sigma$ in~\eqref{eq:angular} on the set $|\omega-\sigma|>\epsilon$,
the integrals of $f_\omega(g_\omega-g_\sigma)J_\lambda$ and
$f_\sigma(g_\sigma-g_\omega)J_\lambda$ are equal. Taking the average,
we obtain the product of the two differences in~\eqref{eq:angularform}.
For Lipschitz continuous functions, this product is bounded by
$C|\omega-\sigma|^2$. By \textbf{Lemma~\ref{lem:kernel}}, the integral near
the diagonal is bounded by a constant multiple of
$\int_0^1r^{5}r^{-6-2s}r^2\dd r<\infty$. Consequently, the form is
well defined even when $P_\lambda g$ is not defined pointwise.

\subsection{Eigenvalues of the angular operators}

For a function $f\in L^2(\Sph^6)$, we denote by $f_\ell$ its orthogonal
projection onto the space of spherical harmonics of degree $\ell$.
We recall that any such spherical harmonic $Y_\ell$ is the restriction
to $\Sph^6$ of a homogeneous harmonic polynomial $H_\ell$ of degree
$\ell$. For instance, $1$, $x_1$ and $x_1^2-x_2^2$ give harmonics of
degrees zero, one and two, respectively. Since $H_\ell(x)=r^\ell
Y_\ell(\omega)$, writing the Laplacian in polar coordinates yields
\begin{align*}
 0&=\left(\partial_{rr}+\frac6r\partial_r
                +\frac1{r^2}\Delta_S\right)(r^\ell Y_\ell)\\
  &=r^{\ell-2}\big((\ell(\ell-1)+6\ell)Y_\ell+\Delta_S Y_\ell\big).
\end{align*}
Thus $-\Delta_S Y_\ell=\ell(\ell+5)Y_\ell$. For any two spherical
harmonics $Y_\ell$ and $Y_k$, by integration by parts, we obtain
\begin{align*}
 \ell(\ell+5)\langle Y_\ell,Y_k\rangle
 &=\langle-\Delta_S Y_\ell,Y_k\rangle
 =\langle Y_\ell,-\Delta_S Y_k\rangle
 =k(k+5)\langle Y_\ell,Y_k\rangle .
\end{align*}
Consequently, $\langle Y_\ell,Y_k\rangle=0$ for all $\ell\ne k$.
In particular, since the space of harmonics of degree zero consists
of all the constant functions,
\begin{align*}
 f_0=\frac{\langle f,1\rangle}{\langle1,1\rangle}
 =\frac1{|\Sph^6|}\int_{\Sph^6} f\dd\omega .
\end{align*}
Moreover, if $f$ is even, by changing $\omega$ to $-\omega$ we have
\begin{align*}
 \langle f,Y_\ell\rangle
 =\int_{\Sph^6}f(-\omega)Y_\ell(-\omega)\dd\omega
 =(-1)^\ell\langle f,Y_\ell\rangle ,
\end{align*}
which implies that $f_\ell=0$ for every odd $\ell$. The scalar by which an operator
acts on the space of spherical harmonics of degree $\ell$ will be
called its multiplier of degree $\ell$.

\begin{lemma}\label{lem:positive}
For any spherical harmonic $Y_\ell$ of degree $\ell$, we have
$P_\lambda Y_\ell=p_\ell(\lambda)Y_\ell$, where
\begin{align}\label{eq:mult}
 p_\ell(\lambda)=4^s
 \frac{\Gamma((\ell+7+\lambda)/2)\Gamma((\ell+2s-\lambda)/2)}
 {\Gamma((\ell+7+\lambda-2s)/2)\Gamma((\ell-\lambda)/2)} .
\end{align}
Moreover, for any real-valued Lipschitz continuous function $f$ on
$\Sph^6$, there holds
\begin{align*}
 \langle f,P_\lambda f\rangle
 =\sum_{\ell=0}^\infty p_\ell(\lambda)\|f_\ell\|_2^2 .
\end{align*}
In particular, if $f\not\equiv0$, then
\begin{align*}
 \langle f,P_\gamma f\rangle>0\qquad\textnormal{and}\qquad
 \langle f,P_{\gamma_*} f\rangle>0.
\end{align*}
\end{lemma}

\begin{proof}
\noindent\textbf{(a)} We first compute $P_\lambda Y_\ell$. Let
$H_\ell$ be the homogeneous harmonic polynomial with restriction
$Y_\ell$ and set $N=7+2\ell$, $\tau=\lambda-\ell$. Since
$H_\ell(r\omega)=r^\ell Y_\ell(\omega)$, we have
\begin{align*}
 r^\lambda Y_\ell(\omega)=r^{\lambda-\ell}H_\ell(r\omega)
 =H_\ell(x)|x|^\tau.
\end{align*}
In order to apply the dimension shift formula of Dyda, Kuznetsov and Kwa\'snicki~\cite[Proposition~3(ii),
(44)]{DKK}, we take the order $\alpha=2s$. Indeed, the radial factor
is smooth near $r=1$ and
\begin{align*}
 \int_{\R^7}\frac{|H_\ell(x)|\,|x|^\tau}{(1+|x|)^{7+2s}}\dd x
 =\|Y_\ell\|_1\int_0^\infty\frac{r^{6+\lambda}}{(1+r)^{7+2s}}\dd r<\infty .
\end{align*}
Consequently, for any unit vector $e\in\R^N$,
\begin{align*}
 P_\lambda Y_\ell(\omega)
 &=Y_\ell(\omega)\left[(-\Delta_{\R^N})^s|\cdot|^\tau\right](e).
\end{align*}
Since $\tau+N-2s=7+\ell+\lambda-2s\geq7/2-s>0$,
$\tau<2s$ and $\tau\ne0$, the formula of Chen and
Weth~\cite[Lemma~2.1 and Remark~2.2]{CW} gives, at $|e|=1$,
\begin{align*}
 \left[(-\Delta_{\R^N})^s|\cdot|^\tau\right](e)
 &=4^s\frac{\Gamma((N+\tau)/2)\Gamma((2s-\tau)/2)}
             {\Gamma((N+\tau-2s)/2)\Gamma(-\tau/2)}.
\end{align*}
Since
\begin{align*}
 N+\tau&=7+\ell+\lambda,&2s-\tau&=\ell+2s-\lambda,\\
 N+\tau-2s&=7+\ell+\lambda-2s,&-\tau&=\ell-\lambda ,
\end{align*}
we obtain \eqref{eq:mult}. Taking $Y_0=1$ in \eqref{eq:angular},
the difference integral vanishes, which shows that the coefficient
for $\ell=0$ coincides with \eqref{eq:mass}.

\noindent\textbf{(b)} We next prove the expansion for a Lipschitz
continuous function $f$. Since $P_\lambda f$ may fail to exist
pointwise, we apply Parseval's identity to the following operators
with the singularity removed. For any given $\epsilon>0$, let
\begin{align*}
 B_\epsilon f(\omega)
 :=\int_{|\omega-\sigma|>\epsilon}(f_\omega-f_\sigma)
 J_\lambda(\omega,\sigma)\dd\sigma .
\end{align*}
The number
\begin{align*}
 c_\epsilon=\int_{|\omega-\sigma|>\epsilon}
                     J_\lambda(\omega,\sigma)\dd\sigma
\end{align*}
is finite and independent of $\omega$. By the Cauchy--Schwarz
inequality and symmetry of $J_\lambda$, we have
\begin{align*}
 \|B_\epsilon f\|_2^2
 &\leq c_\epsilon\iint_{|\omega-\sigma|>\epsilon}
           |f_\omega-f_\sigma|^2J_\lambda\dd\omega\dd\sigma\\
 &\leq 2c_\epsilon\iint_{|\omega-\sigma|>\epsilon}
 (|f_\omega|^2+|f_\sigma|^2)J_\lambda\dd\omega\dd\sigma
 =4c_\epsilon^2\|f\|_2^2 .
\end{align*}
Thus $B_\epsilon$ is a bounded operator on $L^2$. Moreover, since
$|\omega-\sigma|^2=2-2\omega\cdot\sigma$, the truncated kernel
depends only on $\omega\cdot\sigma$. Applying the Funk--Hecke
formula to the integral of $f_\sigma$ against this kernel, we
obtain $B_\epsilon Y_\ell=b_{\ell,\epsilon}Y_\ell$ for some
constant $b_{\ell,\epsilon}$ depending only on the degree for
fixed $\epsilon$ and $\lambda$. If $\|Y_\ell\|_2=1$, then by
interchanging $\omega$ and $\sigma$, we have
\begin{align*}
 b_{\ell,\epsilon}&=\langle Y_\ell,B_\epsilon Y_\ell\rangle\\
 &=\frac12\iint_{|\omega-\sigma|>\epsilon}
 |Y_\ell(\omega)-Y_\ell(\sigma)|^2J_\lambda\dd\omega\dd\sigma
 \ \uparrow\ p_\ell(\lambda)-p_0(\lambda)
\end{align*}
as $\epsilon\downarrow0$, by \eqref{eq:angularform}. In particular,
$b_{\ell,\epsilon}\geq0$, even in the case $p_0(\lambda)<0$.
Let $f^{(m)}=\sum_{\ell=0}^m f_\ell$. By orthogonality we have
\begin{align*}
 \langle f^{(m)},B_\epsilon f^{(m)}\rangle
 &=\sum_{k,\ell=0}^m b_{\ell,\epsilon}\langle f_k,f_\ell\rangle
 =\sum_{\ell=0}^m b_{\ell,\epsilon}\|f_\ell\|_2^2 .
\end{align*}
Letting $m\longrightarrow\infty$ for fixed $\epsilon$, by the
boundedness of $B_\epsilon$ and $f^{(m)}\longrightarrow f$ in
$L^2$, we obtain
\begin{align*}
 \frac12\iint_{|\omega-\sigma|>\epsilon}
     |f_\omega-f_\sigma|^2 J_\lambda\dd\omega\dd\sigma
 =\langle f,B_\epsilon f\rangle
 =\sum_{\ell\geq0}b_{\ell,\epsilon}\|f_\ell\|_2^2 .
\end{align*}
Now letting $\epsilon\downarrow0$, by the monotone convergence
theorem applied to both sides of the above equality, we have
\begin{align*}
 \langle f,P_\lambda f\rangle-p_0(\lambda)\|f\|_2^2
 &=\lim_{\epsilon\downarrow0}\sum_{\ell\geq0}b_{\ell,\epsilon}\|f_\ell\|_2^2\\
 &=\sum_{\ell\geq0}(p_\ell(\lambda)-p_0(\lambda))\|f_\ell\|_2^2 .
\end{align*}
Since $\|f\|_2^2=\sum_{\ell\geq0}\|f_\ell\|_2^2$, by adding
$p_0(\lambda)\|f\|_2^2$ to both sides we obtain the desired expansion.

\noindent\textbf{(c)} Finally, we determine the signs. The first
three arguments of the gamma functions in \eqref{eq:mult} are
positive for all three values of $\lambda$. If $\lambda=\gamma$
or $\gamma_*$, then $\lambda<0$ and $(\ell-\lambda)/2>0$ for all
$\ell\geq0$. Thus $p_\ell(\lambda)>0$. Since $f\not\equiv0$,
there exists some $\ell$ such that $\|f_\ell\|_2>0$, which proves
the last assertion. For later use we point out that if $\lambda=s$,
then $(\ell-s)/2>0$ for all $\ell\geq1$, whereas
\begin{align*}
 \Gamma(-s/2)=\frac{\Gamma(1-s/2)}{-s/2}<0 .
\end{align*}
Hence $p_0(s)<0$ and $p_\ell(s)>0$ for all $\ell\geq1$.
\end{proof}

\subsection{Multiplication by the coordinate functions}

In order to compare the angular form with the ones corresponding to
the seven partial derivatives of $u$, we let
$m_i(\omega):=\omega_i$, $1\leq i\leq7$, and introduce the operator
\begin{align*}
 \mathcal D=P_{\gamma_*}-\sum_{i=1}^7 m_i P_\gamma m_i ,
 \qquad (m_i P_\gamma m_i)f=m_iP_\gamma(m_i f).
\end{align*}
Since multiplication by each $m_i$ is symmetric, for any real-valued
Lipschitz continuous function $f$ we have, in the sense of bilinear forms,
\begin{align*}
 \langle f,\mathcal D f\rangle
  =\langle f,P_{\gamma_*}f\rangle
   -\sum_{i=1}^7\langle m_i f,P_\gamma(m_i f)\rangle.
\end{align*}
In particular, if $f$ is even, then $m_i f$ is odd for each $i$.
The following lemma gives the precise relation between the multipliers
of the above operators.

\begin{lemma}\label{lem:coordinate}
If $Y_\ell$ is a spherical harmonic of degree $\ell$, then $m_iY_\ell$
is a sum of harmonics of degrees $\ell+1$ and $\ell-1$ for $\ell\geq1$,
and has degree one for $\ell=0$. Moreover,
$\mathcal D Y_\ell=(p_\ell(\gamma_*)-S_\ell)Y_\ell$, where
\begin{align}\label{eq:S}
 S_\ell=\frac{\ell+5}{2\ell+5}p_{\ell+1}(\gamma)
       +\frac{\ell}{2\ell+5}p_{\ell-1}(\gamma)\qquad\textnormal{for all }\ell\geq1,
\end{align}
and $S_0=p_1(\gamma)$. For every real-valued Lipschitz function
$f$ on $\Sph^6$ we have
\begin{align*}
 \langle f,\mathcal D f\rangle
 =\sum_{\ell\geq0}\big(p_\ell(\gamma_*)-S_\ell\big)\|f_\ell\|_2^2 .
\end{align*}
\end{lemma}

\begin{proof}
We first assume that $\ell\geq1$. Since $\partial_i H_\ell$ is a
harmonic polynomial homogeneous of degree $\ell-1$, it follows from
Euler's identity that
$x\cdot\nabla(\partial_i H_\ell)=(\ell-1)\partial_i H_\ell$.
By using $\nabla r^2=2x$, $\Delta r^2=14$ and
$\Delta\partial_iH_\ell=\partial_i\Delta H_\ell=0$, we obtain
\begin{align*}
 \Delta(x_iH_\ell)&=x_i\Delta H_\ell+2\partial_iH_\ell
                   +H_\ell\Delta x_i=2\partial_iH_\ell,\\
 \Delta(r^2\partial_iH_\ell)
 &=r^2\Delta\partial_iH_\ell+4x\cdot\nabla(\partial_iH_\ell)
    +14\partial_iH_\ell\\
 &=\big(4(\ell-1)+14\big)\partial_iH_\ell
 =2(2\ell+5)\partial_iH_\ell .
\end{align*}
Consequently, $x_iH_\ell-r^2\partial_iH_\ell/(2\ell+5)$ is a harmonic
polynomial of degree $\ell+1$. Restricting both polynomials to $\Sph^6$,
we obtain the decomposition
\begin{align*}
 m_iY_\ell
  =\left(m_iY_\ell-\frac{\partial_iH_\ell}{2\ell+5}\right)
    +\frac{\partial_iH_\ell}{2\ell+5},
\end{align*}
where the two terms on the right hand side are spherical harmonics of
degrees $\ell+1$ and $\ell-1$, respectively. Multiplying the second
term by $m_i$ and summing over $1\leq i\leq7$, we have
\begin{align*}
 \frac{\sum_i\omega_i\partial_i H_\ell(\omega)}{2\ell+5}
 =\frac{\ell}{2\ell+5}Y_\ell(\omega).
\end{align*}
Since $\sum_i m_i^2=1$, the corresponding sum for the first term is
$(\ell+5)Y_\ell/(2\ell+5)$. Thus by \textbf{Lemma~\ref{lem:positive}},
\begin{align*}
 \sum_{i=1}^7 m_iP_\gamma(m_iY_\ell)
 &=p_{\ell+1}(\gamma)\left(1-\frac{\ell}{2\ell+5}\right)Y_\ell
      +p_{\ell-1}(\gamma)\frac{\ell}{2\ell+5}Y_\ell\\
 &=S_\ell Y_\ell .
\end{align*}
Here it is important to sum over $i$ before taking the inner
product with another harmonic. The functions $m_iY_\ell$ and
$m_iY_{\ell+2}$ may both have a component of degree $\ell+1$.
The above identity gives, for $k\ne\ell$,
\begin{align*}
 \sum_{i=1}^7\langle m_iY_k,P_\gamma(m_iY_\ell)\rangle
 = S_\ell\langle Y_k,Y_\ell\rangle=0.
\end{align*}
If $\ell=0$, then
$\partial_iH_0=0$ and $m_iY_0$ is of degree one. Hence $S_0=p_1(\gamma)$.

We next consider a Lipschitz continuous function $f$. For
$f^{(n)}=\sum_{\ell=0}^n f_\ell$, by the above computations we obtain
\begin{align*}
 \langle f^{(n)},\mathcal D f^{(n)}\rangle
 =\sum_{\ell=0}^n \big(p_\ell(\gamma_*)-S_\ell\big)\|f_\ell\|_2^2 .
\end{align*}
Let $g=f-f^{(n)}$ and denote the double integral including the
factor $1/2$ in \eqref{eq:angularform} with both entries equal to
$g$ by $I_\lambda(g)$. By \textbf{Lemma~\ref{lem:positive}},
\begin{align*}
 \|g\|_2^2&=\sum_{\ell>n}\|f_\ell\|_2^2\longrightarrow0,\\
 I_\lambda(g)
 &=\sum_{\ell>n}(p_\ell(\lambda)-p_0(\lambda))\|f_\ell\|_2^2
 \longrightarrow0 .
\end{align*}
Indeed, the last sum is the remainder of a convergent series of
nonnegative terms. On the other hand, since $|m_i|\leq1$ and
$|m_i(\omega)-m_i(\sigma)|\leq|\omega-\sigma|$, we have
\begin{align*}
 |m_i(\omega)g_\omega-m_i(\sigma)g_\sigma|^2
 \leq 2|g_\omega-g_\sigma|^2+2|\omega-\sigma|^2 |g_\sigma|^2
\end{align*}
and hence
\begin{align*}
 I_\lambda(m_i g)
 &\leq 2I_\lambda(g)+\|g\|_2^2
 \sup_\sigma\int_{\Sph^6}|\omega-\sigma|^2J_\lambda\dd\omega
 \longrightarrow0 .
\end{align*}
Here the supremum is finite by \textbf{Lemma~\ref{lem:kernel}}.
Finally, expanding the square and using the Cauchy--Schwarz
inequality, for any two Lipschitz continuous functions $v,w$ we have
\begin{align*}
 |I_\lambda(v-w)-I_\lambda(v)|
 \leq 2 I_\lambda(v)^{1/2}I_\lambda(w)^{1/2}+I_\lambda(w).
\end{align*}
Applying this inequality to $(v,w)=(f,g)$ and $(m_i f,m_i g)$
and using $\|m_i g\|_2\leq\|g\|_2$, we can pass to the limit
in each term of $\langle f^{(n)},\mathcal D f^{(n)}\rangle$.
This completes the proof.
\end{proof}

\begin{example}
Let $\ell=1$ and $Y_1=\omega_1$. Since
$\sum_i\omega_i^2=1$, by symmetry the mean value of $\omega_i^2$ is
$1/7$. Moreover, the mean value of $\omega_i\omega_1$ vanishes for
$i\ne1$ by reflection. Thus the projection of $\omega_i\omega_1$
onto the constants is $\delta_{i1}/7$. Multiplying by $\omega_i$
and summing over $i$, we obtain $\omega_1/7$ and $6\omega_1/7$ from
the components of degrees zero and two, respectively. Hence
\begin{align*}
 S_1=\frac67p_2(\gamma)+\frac17p_0(\gamma),
\end{align*}
which agrees with~\eqref{eq:S}.
\end{example}

\section{Reduction of the stability inequality to the unit sphere}\label{sec:reduction}

In this section we shall prove that, in order to establish the stability of a normalized
profile, it suffices to verify an inequality for even functions on a spherical belt.
Throughout this section we let $D=D_b=C_b\cap\Sph^6$ and use the usual surface
measure on $\Sph^6$. As in \textbf{Section~\ref{sec:variation}}, we write
$D\Psi=\Psi(x)-\Psi(z)$ in a double integral.

\begin{proposition}\label{prop:reduction}
Let $u$ be a normalized profile on $C_b$. Assume that
\begin{align}\label{eq:target}
 \langle f,\mathcal D f\rangle\geq 0
\end{align}
for all real-valued Lipschitz functions $f$ on $\Sph^6$ with compact support in $D$
such that $f(-\omega)=f(\omega)$ for all $\omega\in\Sph^6$. Then $u$ is stable.
\end{proposition}

By \textbf{Proposition~\ref{prop:variation}}, it suffices to consider an arbitrary
$\Psi\in C_c^\infty(\R^7\setminus\{0\},\R^7)$. We fix such a vector field in what
follows. Since the first derivative of $u(x+\tau\Psi(x))$ at $\tau=0$ is
$\nabla u(x)\cdot\Psi(x)$ for all $x\in C_b$, we shall first show that we can
replace $\Psi$ by a suitable projection of $\Psi$ without changing the second
variation. On the other hand, the two points $x$ and $z$ in \eqref{eq:hessian}
may have different lengths and directions. By integrating with respect to the
logarithm of the radius and the group $\mathcal G$, we shall obtain a lower
bound for the second variation in terms of an even function on $\Sph^6$.
In particular, we do not impose any symmetry assumption on $\Psi$.

\subsection{A projection of the vector field}

In this subsection we are going to construct a vector field $Z$
such that
\begin{align*}
 \nabla u\cdot Z=\nabla u\cdot\Psi
 \quad\textnormal{in }C_b,\qquad
 F_Z''(0)=F_\Psi''(0).
\end{align*}
We will choose the direction of $Z$ near the two sheets in such
a way that the singular terms in the comparison below cancel.

Let $A(\omega)=\nabla u(\omega)$ for all $\omega\in D$ and $A(\omega)=0$ for
all $\omega\in\Sph^6\setminus D$. By \textbf{Proposition~\ref{prop:variation}}, $u$ is smooth in $C_b$.
Here we take the gradient in $\R^7$. By
differentiating the equality $u(r\omega)=r^s u(\omega)$ with respect to $r$
at $r=1$, we obtain
\begin{align*}
 \omega\cdot A(\omega)=su(\omega)>0\qquad\textnormal{for all }\omega\in D.
\end{align*}
To study the behavior of $A$ near $\partial D$, we choose a positive smooth
$\mathcal G$-invariant function $d$ in $D$ such that $d(\omega)=\delta(\omega)$
in a neighborhood of $\partial D$ in $D$. We can take $d$ to be a positive
constant away from this neighborhood by using a smooth cutoff function.
Let
\begin{align*}
 w=d^{s-1},\qquad a=w^{-1}A\qquad\textnormal{in }D.
\end{align*}
Since $u/\delta^s$ is smooth up to both sheets away from the origin, by
differentiating $u=\delta^s(u/\delta^s)$ we have
\begin{align*}
 a=s\frac{u}{\delta^s}\nabla\delta+\delta\nabla\left(\frac{u}{\delta^s}\right)
 \qquad\textnormal{near }\partial D,
\end{align*}
where we evaluate both gradients at $\omega$. Hence $a\in C^\infty(\overline D,\R^7)$.
Moreover, since the boundary value of $u/\delta^s$ is $q$, we have
\begin{align*}
 \omega\cdot a(\omega)=\frac{su(\omega)}{w(\omega)}>0\quad\textnormal{in }D,
 \qquad\textnormal{and}\qquad a=sq\nu_{\rm in}\quad\textnormal{on }\partial D,
\end{align*}
where $\nu_{\rm in}$ is the inward unit normal to $C_b$. It follows that
$\min_{\overline D}|a|>0$.

Let $\alpha=\sqrt{1-b^2}$. Since $|x_7|<b|x|$ is equivalent to
$(1-b^2)x_7^2<b^2|x'|^2$, we can write
$C_b=\{x\in\R^7\mid b|x'|-\alpha|x_7|>0\}$. At each point
$\omega=(\alpha\xi,\pm b)$, $\xi\in\Sph^5$, we have
\begin{align*}
 \left.\nabla\big(b|x'|-\alpha|x_7|\big)\right|_{x=\omega}
 =\left.\left(b\frac{x'}{|x'|},-\alpha\frac{x_7}{|x_7|}\right)\right|_{x=\omega}
 =(b\xi,\mp\alpha).
\end{align*}
Since this vector points into $C_b$, has length $\sqrt{b^2+\alpha^2}=1$
and has scalar product $b\alpha-\alpha b=0$ with $\omega$, we obtain
$\nu_{\rm in}=(b\xi,\mp\alpha)$. In particular, it is also the inward unit
normal to $D$ in $\Sph^6$, as shown in \textbf{Figure~\ref{fig:meridian}}.

We record the surface element near these two components of $\partial D$.
Let $\theta_b=\arcsin b$. Since $\cos\theta_b=\alpha$, for any
$\xi\in\Sph^5$ the point on the meridian at angular distance $\varphi$
from $(\alpha\xi,\pm b)$ towards the equator is given by
\begin{align*}
 \omega_\pm(\varphi,\xi)
 =\big(\cos(\theta_b-\varphi)\xi,\ \pm\sin(\theta_b-\varphi)\big),
 \qquad \xi\in\Sph^5 .
\end{align*}
For $\varphi>0$ sufficiently small, by \eqref{eq:cone-distance},
\begin{align*}
 d(\omega_\pm(\varphi,\xi))
 &=b\cos(\theta_b-\varphi)-\alpha\sin(\theta_b-\varphi)=\sin\varphi .
\end{align*}
Since $|\partial_\varphi\omega_\pm|=1$, $\partial_\varphi\omega_\pm$
is perpendicular to the five directions tangent to $\Sph^5$, and the
length in each of these directions is multiplied by $\cos(\theta_b-\varphi)$,
by letting $v=\sin\varphi$ we obtain on either side
\begin{align}\label{eq:reduction-collar}
 \dd\omega
 =\cos^5(\theta_b-\varphi)\dd\varphi\dd\xi
 =\frac{\cos^5(\theta_b-\arcsin v)}{\sqrt{1-v^2}}\dd v\dd\xi .
\end{align}
Since the coefficient of $\dd v\dd\xi$ approaches $\alpha^5>0$ as
$v\longrightarrow0^+$, it is bounded above and below by positive
constants in a sufficiently narrow strip.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=0.86cm,y=0.86cm,>=stealth,font=\small]
  \fill[black!8] (0,0)--(5.1,2.94449)--(5.1,-2.94449)--cycle;
  \draw[thin,->] (0,-3.18)--(0,3.36) node[above] {$x_7$};
  \draw[thin,->] (0,0)--(5.72,0) node[right] {$\rho=|x'|$};
  \draw[black!60] (0,3) arc (90:-90:3);
  \draw[line width=1.05pt] (30:3) arc (30:-30:3);
  \draw[semithick] (5.1,2.94449)--(0,0)--(5.1,-2.94449);
  \draw[thin,dashed] (0,1.5)--(30:3)--(-30:3)--(0,-1.5);
  \node[left] at (0,1.5) {$b$};
  \node[left] at (0,-1.5) {$-b$};
  \node[below left] at (0,0) {$0$};
  \node[below left] at (2.59808,0) {$\alpha$};
  \fill (30:3) circle (1.45pt) node[above=6pt,xshift=7pt] {$P_+$};
  \fill (-30:3) circle (1.45pt) node[below=6pt,xshift=7pt] {$P_-$};
  \draw[thick,->] (30:3)--++(-60:1.12) node[right] {$\nu_{\rm in}^+$};
  \draw[thick,->] (-30:3)--++(60:1.12) node[right] {$\nu_{\rm in}^-$};
  \node at (1.08,2.04) {$u=0$};
  \node at (1.08,-2.04) {$u=0$};
  \node at (1.78,0.44) {$u>0$};
\end{tikzpicture}
\caption{A meridian of the cone. The thick arc on the unit
semicircle represents the belt. The two inward normals at
$P_\pm=(\alpha,\pm b)$ have opposite vertical components.}
\label{fig:meridian}
\end{figure}

We now choose a vector field $B$ in $D$ such that $A\cdot B=1$ in $D$.
In order to compare the seven components of $A$ with the coordinate
functions in the sequel, we shall also prescribe the boundary values of $wB$.
Indeed, by the expression for $\nu_{\rm in}$, we have on $\partial D$
\begin{align*}
 a_i=sq\frac{b}{\alpha}\omega_i\quad(1\leq i\leq6),
 \qquad\textnormal{and}\qquad a_7=-sq\frac{\alpha}{b}\omega_7.
\end{align*}
Multiplying each $\omega_i$ by the reciprocal of the corresponding coefficient,
we obtain a vector $b^0$ such that $a_i b_i^0=\omega_i^2$ on $\partial D$
for each $i$, including the points where $\omega_i=0$. In the interior we
add a multiple of $a$ to $b^0$. More precisely, we let
\begin{align}\label{eq:B}
 \begin{split}
 b^0(\omega)&=\frac1{sq}\left(\frac{\alpha}{b}\omega',
                          -\frac{b}{\alpha}\omega_7\right),\\
 \widetilde B&=b^0+(1-a\cdot b^0)\frac{a}{|a|^2},
 \qquad B=w^{-1}\widetilde B.
 \end{split}
\end{align}

\begin{lemma}\label{lem:reduction-projection}
We have $\widetilde B=b^0$ on $\partial D$ and $A\cdot B=1$ in $D$.
Moreover, the vector field
\begin{align*}
 Z(x)=B(\omega)\big(A(\omega)\cdot\Psi(x)\big),
 \qquad x=r\omega\in C_b,
\end{align*}
has a smooth extension to $\R^7$ supported in the same annulus as $\Psi$,
and for any such extension we have
\begin{align}\label{eq:project}
 F_\Psi''(0)=F_Z''(0).
\end{align}
\end{lemma}

\begin{proof}
For all $\omega=(\alpha\xi,\pm b)\in\partial D$, by \eqref{eq:B} we have
\begin{align*}
 a\cdot b^0=(b\xi,\mp\alpha)\cdot
       \left(\frac{\alpha^2}{b}\xi,\mp\frac{b^2}{\alpha}\right)
       =\alpha^2+b^2=1,
\end{align*}
which implies that $\widetilde B=b^0$ on both sheets. On the other hand,
\begin{align*}
 a\cdot\widetilde B=a\cdot b^0+(1-a\cdot b^0)\frac{|a|^2}{|a|^2}=1
 \qquad\textnormal{on }\overline D.
\end{align*}
Hence $A\cdot B=1$ in $D$. We also observe that, by differentiating
$u(gx)=u(x)$ for $g\in\mathcal G$, we obtain
$g^{\mathsf T}\nabla u(gx)=\nabla u(x)$. Since $g$ is orthogonal and $w$ is
$\mathcal G$-invariant, we have $A(g\omega)=gA(\omega)$ and
$a(g\omega)=ga(\omega)$. Since $b^0(g\omega)=gb^0(\omega)$ by the first
equality in \eqref{eq:B}, it follows that
\begin{align*}
 B(g\omega)=gB(\omega)\qquad\textnormal{for all }g\in\mathcal G,\ \omega\in D.
\end{align*}

Let $\Pi=BA^{\mathsf T}=\widetilde B a^{\mathsf T}$ in $D$. Since
$a\cdot\widetilde B=1$, we obtain $\Pi^2=\widetilde B(a\cdot\widetilde B)a^{\mathsf T}=\Pi$.
Furthermore, for all $v\in\R^7$, we have
\begin{align*}
 \Pi v=(a\cdot v)\widetilde B,\qquad
 a\cdot(v-\Pi v)=(a\cdot v)(1-a\cdot\widetilde B)=0.
\end{align*}
Thus $\Pi$ is a projection onto the line spanned by $\widetilde B$ along the
hyperplane perpendicular to $a$. In general this projection is oblique.
Since the factors $w$ and $w^{-1}$ cancel in the product $BA^{\mathsf T}$,
the matrix $\Pi$ is smooth up to $\partial D$. By using local coordinates
near $\partial D$ and a partition of unity, we extend $\Pi$ smoothly to
$\Sph^6$. Since $\Psi$ vanishes in a neighborhood of the origin,
$Z(x)=\Pi(x/|x|)\Psi(x)$, with $Z(0)=0$, gives the desired extension.

It remains to prove \eqref{eq:project}. Since $\nabla u(r\omega)=r^{s-1}A(\omega)$
in $C_b$ and $a=sq\nu_{\rm in}$ on $\partial D$, by the preceding calculation
we have
\begin{align*}
 \nabla u\cdot(\Psi-Z)=0\quad\textnormal{in }C_b,
 \qquad\textnormal{and}\qquad
 \nu_{\rm in}\cdot(\Psi-Z)=0\quad\textnormal{on }\partial C_b\setminus\{0\}.
\end{align*}
Let $W=\Psi-Z$ and denote by $\Phi_\tau$ the flow generated by $W$, that is,
\begin{align*}
 \partial_\tau\Phi_\tau(x)=W(\Phi_\tau(x)),\qquad \Phi_0(x)=x.
\end{align*}
Since $W$ is tangent to each sheet, we can solve the flow equation
on the sheet for any initial
point on it. By uniqueness of solutions of the ordinary differential equation
in $\R^7$, the trajectory through this point stays on the sheet. Applying the
same argument to the inverse flow, we know that no trajectory starting off
the sheets can meet either of them. Moreover, the flow fixes a neighborhood
of the origin.

For $x\in C_b$, by the chain rule we have
\begin{align*}
 \frac{d}{d\tau}u(\Phi_\tau(x))
  =\nabla u(\Phi_\tau(x))\cdot(\Psi-Z)(\Phi_\tau(x))=0.
\end{align*}
For $x\in\R^7\setminus C_b$, we have $u(\Phi_\tau(x))=0$. Hence
$u\circ\Phi_\tau=u$ in $\R^7$, which implies that
\begin{align*}
 u\circ\Phi_\tau\circ(I+\tau Z)=u\circ(I+\tau Z).
\end{align*}
Consequently, the path $T_\tau=\Phi_\tau\circ(I+\tau Z)$ has energy
increment $F_Z(\tau)$. To compare this with $F_\Psi$, we compute
the first two derivatives of $T_\tau$. The flow equation gives
$\partial_\tau^2\Phi_\tau|_{\tau=0}=(\nabla W)W$ and
$\partial_\tau\nabla\Phi_\tau|_{\tau=0}=\nabla W$. Since
$\nabla\Phi_0=I$ and $\nabla^2\Phi_0=0$, the chain rule gives
\begin{align*}
 \dot T_0&=W+Z=\Psi,\\
 \ddot T_0&=(\nabla W)W+2(\nabla W)Z=(\nabla W)(\Psi+Z).
\end{align*}
For $|\tau|\|\nabla Z\|_\infty<1$, the map $x\mapsto y-\tau Z(x)$
is a contraction for every $y$ and $I+\tau\nabla Z$ is invertible.
Thus $I+\tau Z$ is a diffeomorphism. The flow has inverse $\Phi_{-\tau}$,
and both maps fix the complement of the fixed compact union of the
supports of $\Psi$ and $Z$. Thus we may apply \eqref{eq:path}. Since
$\ddot T_0$ is a smooth compactly supported vector field, its first
variation vanishes by \textbf{Proposition~\ref{prop:variation}}, and
\begin{align*}
 F_Z''(0)=F_{\rm path}''(0)=F_\Psi''(0)+F_{\ddot T_0}'(0)=F_\Psi''(0).
\end{align*}
\end{proof}

\subsection{An even function associated with the vector field}

In this subsection we shall associate with $\Psi$ an even function $G$ on
$\Sph^6$ and determine its behavior near the boundary of $D$. Let $t$ denote
the logarithm of the radius and let $\beta=5/2$. We denote by $dg$ the Haar
probability measure on $\mathcal G$, that is, the measure of total mass one
which is invariant under both left and right multiplication by any element
of $\mathcal G$. We define
\begin{align}\label{eq:norm}
 \begin{split}
 H(t,\omega)&=e^{\beta t}A(\omega)\cdot\Psi(e^t\omega),\\
 G(\omega)&=\left(\int_{\mathcal G}\int_{\R}
                |H(t,g\omega)|^2\dd t\dd g\right)^{1/2}.
 \end{split}
\end{align}
We shall see in the next subsection that the choice of $\beta$ cancels the
radial factor in the mixed term of the second variation.

\begin{lemma}\label{lem:reduction-even}
The function $G$ depends only on $|\omega_7|$ and vanishes on $\Sph^6\setminus D$.
Moreover, there exist a Lipschitz function $U_0$ on $\overline D$ and a
constant $L\geq0$ such that
\begin{align*}
 G=wU_0\quad\textnormal{in }D,\qquad\textnormal{and}\qquad
 U_0=L\quad\textnormal{on }\partial D.
\end{align*}
\end{lemma}

\begin{proof}
For any $g_0\in\mathcal G$, by making the change of variables $h=gg_0$
in \eqref{eq:norm}, we obtain
\begin{align*}
 G(g_0\omega)^2
  =\int_{\mathcal G}\int_{\R}|H(t,h\omega)|^2\dd t\dd h
  =G(\omega)^2.
\end{align*}
Since $G\geq0$, we have $G(g_0\omega)=G(\omega)$. If $|\omega_7|=|\sigma_7|$,
then $|\omega'|=|\sigma'|$, and hence there exists some $g_0\in\mathcal G$
such that $\sigma=g_0\omega$. Thus $G$ depends only on $|\omega_7|$.
In particular, $G(-\omega)=G(\omega)$ for all $\omega\in\Sph^6$.
Since $\Sph^6\setminus D$ is invariant under $\mathcal G$ and $A$ vanishes
there, we have $G=0$ on $\Sph^6\setminus D$.

For all $\omega\in\overline D$, we let
\begin{align*}
 Y_\omega(t,g)&=e^{\beta t}a(g\omega)\cdot\Psi(e^t g\omega),\\
 U_0(\omega)&=\|Y_\omega\|_{L^2(\R\times\mathcal G,\,dt\,dg)}.
\end{align*}
Since $A=wa$ and $w(g\omega)=w(\omega)$ in $D$, we obtain $G=wU_0$ in $D$.
Let $0<r_0<r_1$ be such that $\operatorname{supp}\Psi\subseteq
\{x\in\R^7\mid r_0\leq |x|\leq r_1\}$ and let $T=[\log r_0,\log r_1]$.
Then $Y_\omega(t,g)=0$ for all $t\notin T$. Since $a$ and $\Psi$ are smooth,
$e^t$ and $e^{\beta t}$ are bounded on $T$, and $|g\omega-g\sigma|=|\omega-\sigma|$,
we have for $t\in T$
\begin{align*}
 e^{-\beta t}|Y_\omega(t,g)-Y_\sigma(t,g)|
 &\leq |a(g\omega)-a(g\sigma)|\,\|\Psi\|_\infty\\
 &\quad+\|a\|_\infty\|\nabla\Psi\|_\infty e^t|\omega-\sigma|\\
 &\leq C|\omega-\sigma|.
\end{align*}
By the reverse triangle inequality, we obtain
\begin{align*}
 |U_0(\omega)-U_0(\sigma)|
 \leq\|Y_\omega-Y_\sigma\|_{L^2(dt\,dg)}
 \leq C |T|^{1/2}|\omega-\sigma|.
\end{align*}
This also proves the Lipschitz estimate at the zeros of $U_0$. Finally, by
the invariance of $G$ and $w$ and the continuity of $U_0$, we know that
$U_0$ is invariant under $\mathcal G$ on $\overline D$. Since the reflection
in the last coordinate interchanges the two components of $\partial D$,
the group acts transitively on $\partial D$. Hence $U_0$ takes the same
value $L\geq0$ on both components of $\partial D$.
\end{proof}

We now compute $L$ in terms of the normal component of $\Psi$ on the two
sheets. Since $\mathcal G$ acts transitively on $\partial D$, for any
continuous function $F$ on $\partial D$ the integral
$\int_{\mathcal G}F(g\omega)\dd g$ is independent of $\omega\in\partial D$.
Hence, by the invariance of surface measure under $g$, we obtain
\begin{align*}
 |\partial D|\int_{\mathcal G}F(g\omega)\dd g
 &=\int_{\mathcal G}\int_{\partial D}F(g\sigma)\dd S_\sigma\dd g
 =\int_{\partial D}F(\sigma)\dd S_\sigma .
\end{align*}
Since $a=sq\nu_{\rm in}$ on $\partial D$, by substituting the above
equality into the formula for $U_0^2$ and letting $r=e^t$, we obtain
\begin{align*}
 L^2=\frac{s^2q^2}{|\partial D|}
 \int_{\partial D}\int_0^\infty
 |\nu_{\rm in}(\sigma)\cdot\Psi(r\sigma)|^2 r^4\dd r\dd S_\sigma .
\end{align*}
Here $e^{2\beta t}\dd t=r^{2\beta-1}\dd r=r^4\dd r$ and
$|\partial D|=2\alpha^5|\Sph^5|$. By the continuity of $\Psi$, this
implies that $L=0$ if and only if $\Psi$ is tangent to both sheets
at all points of $\partial C_b\setminus\{0\}$.

We give two examples to illustrate the dependence of $L$ on $\Psi$. Let
$\eta\in C_c^\infty((0,\infty))$ be a nonzero function. For any $\kappa\in\R$
we define $N_\kappa>0$ by
\begin{align*}
 N_\kappa^2=\int_{\R}e^{2\kappa t}|\eta(e^t)|^2\dd t
           =\int_0^\infty r^{2\kappa-1}|\eta(r)|^2\dd r.
\end{align*}

\begin{example}\label{ex:reduction-radial}
Let $\Psi(x)=\eta(|x|)x$. By the homogeneity and the invariance of $u$, we have
$A(g\omega)\cdot g\omega=su(\omega)$. Substituting this equality into
\eqref{eq:norm}, we obtain
\begin{align*}
 H(t,g\omega)=s e^{(\beta+1)t}\eta(e^t)u(\omega),
 \qquad\textnormal{and}\qquad G(\omega)=sN_{\beta+1}u(\omega).
\end{align*}
Since $u=O(d^s)$ and $w=d^{s-1}$ near either sheet, it follows that
$G/w=O(d)$ and hence $L=0$.
\end{example}

\begin{example}\label{ex:reduction-vertical}
Let $\Psi(x)=\eta(|x|)e_7$. Since $A(g\omega)=gA(\omega)$, the last
component of $A(g\omega)$ is either $A_7(\omega)$ or $-A_7(\omega)$.
The reflection in the last coordinate interchanges these two values.
Consequently,
\begin{align*}
 \int_{\mathcal G} A_7(g\omega)\dd g=0,
 \qquad\textnormal{whereas}\qquad
 \int_{\mathcal G}|A_7(g\omega)|^2\dd g=|A_7(\omega)|^2.
\end{align*}
By \eqref{eq:norm} and the boundary values of $a_7$, we obtain
\begin{align*}
 G=N_\beta|A_7|,\qquad
 \frac{G}{w}=N_\beta|a_7|\longrightarrow N_\beta sq\alpha>0
 \qquad\textnormal{as }\omega\longrightarrow\partial D\textnormal{ in }D.
\end{align*}
In this case $L=N_\beta sq\alpha$ and $G$ has a singularity of order $d^{s-1}$
on both components of $\partial D$.
\end{example}

By \textbf{Example~\ref{ex:reduction-vertical}}, we see why we take the
$L^2$ norm in \eqref{eq:norm}. We also see that $G$ and $A$ may fail to
belong to $L^2(\Sph^6)$ when $0<s\leq1/2$. Indeed, if $L>0$,
then $U_0\geq L/2$ in a sufficiently narrow strip, and there $G$ and
$|A|$ are both comparable to $w$. By \eqref{eq:reduction-collar}, for
$0<\epsilon<h$ in that strip the integral of $w^2$ over
$\{\epsilon<d<h\}$ is comparable to
\begin{align*}
 \int_\epsilon^h v^{2s-2}\dd v
 =\begin{cases}
 (h^{2s-1}-\epsilon^{2s-1})/(2s-1)&\textnormal{if }s\ne1/2,\\
 \log(h/\epsilon)&\textnormal{if }s=1/2 .
 \end{cases}
\end{align*}
As $\epsilon\downarrow0$ this diverges for $0<s\leq1/2$, whereas
$\int_0^h v^{s-1}\dd v=h^s/s$ is finite for every $s>0$.
For this reason we shall first introduce a cutoff function and then let
the width of the strip tend to zero after combining the singular terms.

\subsection{A lower bound for the second variation}

We next estimate the second variation in terms of $G$. Since
$G$ may be unbounded near $\partial D$, we first cut it off in
a neighborhood of the two boundary components. We shall use the
same cutoff on both components.

Let $\zeta\in C^\infty(\R)$ take values in $[0,1]$, with $\zeta=0$
on $(-\infty,1]$ and $\zeta=1$ on $[2,\infty)$. For sufficiently
small $\epsilon>0$ set $\chi=\chi_\epsilon=\zeta(d/\epsilon)$ in $D$
and extend by zero. The extension is smooth since it vanishes in a
neighborhood of $\partial D$. It is $\mathcal G$-invariant and
$\nabla_S\chi=\epsilon^{-1}\zeta'(d/\epsilon)\nabla_S d$ in $D$. Hence
$0\leq\chi\leq1$, $\chi=0$ on $\Sph^6\setminus D$ and
\begin{align*}
 \chi=0\quad\textnormal{if }d\leq\epsilon,\qquad
 \chi=1\quad\textnormal{if }d\geq2\epsilon,\qquad
 |\nabla_S\chi|\leq C/\epsilon.
\end{align*}
Let $Z$ be given by \textbf{Lemma~\ref{lem:reduction-projection}}.
For $x=r\omega$, $z=R\sigma$, we write $\chi_\omega=\chi(\omega)$,
$\chi_\sigma=\chi(\sigma)$ and use the same convention for other functions
on $\Sph^6$. Let $g_x=\nabla u(x)\cdot Z(x)$, $g_z=\nabla u(z)\cdot Z(z)$
and define
\begin{align*}
 I_\epsilon=c\iint_{\R^7\times\R^7}
 \chi_\omega\chi_\sigma
 \frac{(g_x\nabla u(z)-g_z\nabla u(x))\cdot(Z(x)-Z(z))}
 {|x-z|^{7+2s}}\dd x\dd z.
\end{align*}
We emphasize that we multiply the integrand in \eqref{eq:hessian} by
$\chi_\omega\chi_\sigma$ and keep the vector field $Z$ fixed.
Indeed, replacing $Z$ by $\chi Z$ would multiply
$g_x\nabla u(z)\cdot Z(x)$ by $\chi_\omega^2$ and
$g_x\nabla u(z)\cdot Z(z)$ by $\chi_\omega\chi_\sigma$. We need the
same factor on both terms in order to retain their difference.
Since the integrand vanishes almost everywhere when either gradient vanishes
and $\chi_\omega\chi_\sigma\longrightarrow1$ on $D\times D$, by the
absolute convergence in \textbf{Proposition~\ref{prop:variation}},
\eqref{eq:project} and the dominated convergence theorem, we obtain
\begin{align}\label{eq:cutlimit}
 \lim_{\epsilon\longrightarrow0^+}I_\epsilon=F_Z''(0)=F_\Psi''(0).
\end{align}

\begin{lemma}\label{lem:reduction-angular}
For all sufficiently small $\epsilon>0$, we have
\begin{align}\label{eq:Ecut}
 \frac{I_\epsilon}{2}\geq E_\epsilon
 :=\langle\chi G,P_{\gamma_*}(\chi G)\rangle
 -\sum_{i=1}^7\langle\chi G^2 B_i,P_\gamma(\chi A_i)\rangle.
\end{align}
Here we extend the functions containing the factor $\chi$ by zero outside $D$.
\end{lemma}

\begin{proof}
We first make a change of variables in $I_\epsilon$ and then prove
two claims.

Let $t=\log r$ and $l=\log(R/r)$. Under a common dilation of $x$ and $z$,
$t$ changes by a constant and $l$ remains unchanged. Since $r=e^t$ and
$R=e^{t+l}$, we obtain
\begin{align*}
 \left|\frac{\partial(r,R)}{\partial(t,l)}\right|
  =\left|\begin{matrix}r&0\\ R&R\end{matrix}\right|=rR,\qquad
 r^6R^6\dd r\dd R=r^7R^7\dd t\dd l.
\end{align*}
Using $r^2+R^2=rR(e^{-l}+e^l)=2rR\cosh l$, we have
\begin{align*}
 \dd x\dd z&=e^{7(2t+l)}\dd t\dd l\dd\omega\dd\sigma,\\
 |x-z|^2&=2e^{2t+l}(\cosh l-\omega\cdot\sigma).
\end{align*}
By the homogeneity of $\nabla u$, the two gradients contribute a factor
$(rR)^{s-1}$. The factor from the measure and the kernel alone is
$(rR)^{7-(7+2s)/2}=(rR)^{-\gamma_*}$. Thus the combined exponent is
$\gamma-\gamma_*=(s-1)-(s-7/2)=5/2=\beta$, and
\begin{align*}
 \frac{(rR)^{s-1}}{|x-z|^{7+2s}}\dd x\dd z
 =e^{\beta(2t+l)}K(l,\omega,\sigma)\dd t\dd l\dd\omega\dd\sigma,
\end{align*}
where $K$ is the kernel defined in \textbf{Section~\ref{sec:angular}}.

Let $H_x=H(t,\omega)$ and $H_z=H(t+l,\sigma)$. By the definition of $Z$
and \eqref{eq:norm}, we have in $C_b$
\begin{align*}
 Z(x)=e^{-\beta t}B_\omega H_x,\qquad
 \nabla u(x)\cdot Z(x)=e^{(s-1-\beta)t}H_x=r^{\gamma_*}H_x.
\end{align*}
For simplicity, let $v_x=e^{-\beta t}H_x$ and $v_z=e^{-\beta(t+l)}H_z$.
Then $Z(x)=v_x B_\omega$ and $Z(z)=v_z B_\sigma$. Taking out the factor
$(rR)^{s-1}$, we obtain
\begin{align*}
 &\frac{(g_x\nabla u(z)-g_z\nabla u(x))\cdot(Z(x)-Z(z))}{(rR)^{s-1}}\\
 &\qquad=(v_x A_\sigma-v_z A_\omega)\cdot(v_x B_\omega-v_z B_\sigma)\\
 &\qquad=v_x^2 B_\omega\cdot A_\sigma+v_z^2 B_\sigma\cdot A_\omega
          -v_xv_z(A_\sigma\cdot B_\sigma+A_\omega\cdot B_\omega).
\end{align*}
By \textbf{Lemma~\ref{lem:reduction-projection}}, the last parenthesis
equals two. Multiplying by the radial factor just computed, we have
\begin{align*}
 e^{\beta(2t+l)}v_xv_z
  &=e^{\beta(2t+l)-\beta t-\beta(t+l)}H_xH_z=H_xH_z,\\
 e^{\beta(2t+l)}v_x^2&=e^{\beta(2t+l)-2\beta t}H_x^2=e^{\beta l}H_x^2,\\
 e^{\beta(2t+l)}v_z^2&=e^{\beta(2t+l)-2\beta(t+l)}H_z^2=e^{-\beta l}H_z^2.
\end{align*}
Consequently $I_\epsilon$ is the integral of
\begin{align}\label{eq:logbracket}
 e^{\beta l}H_x^2 B_\omega\cdot A_\sigma
 +e^{-\beta l}H_z^2 B_\sigma\cdot A_\omega-2H_x H_z
\end{align}
with respect to $c\chi_\omega\chi_\sigma K\dd t\dd l\dd\omega\dd\sigma$.

When $l=0$ and $\sigma=\omega$, the sum in \eqref{eq:logbracket}
is $H_x^2+H_x^2-2H_x^2=0$, whereas each of the three terms may be
nonzero. In order to integrate these terms separately, for any
$0<\eta<1$, let $I_{\epsilon,\eta}$ denote the above integral
restricted to $|l|>\eta$.

\Needspace{5\baselineskip}
\noindent\textbf{Claim I.} For all $0<\eta<1$ we have
\begin{align}\label{eq:lower}
 \frac{I_{\epsilon,\eta}}{2}\geq
 c\iint\int_{|l|>\eta}\chi_\omega\chi_\sigma
 \left[G_\omega^2 B_\omega\cdot A_\sigma\cosh(\beta l)
       -G_\omega G_\sigma\right]K\dd l\dd\omega\dd\sigma.
\end{align}

Since $\chi$ has compact support in $D$, both $A$ and $B$ are bounded
on $\operatorname{supp}\chi$. Furthermore, $H_x$ vanishes unless
$t\in T=[\log r_0,\log r_1]$, and $H_z$ vanishes unless $t\in T-l$.
These two intervals have the same length for every $l$. Consequently,
for all $\omega,\sigma\in\operatorname{supp}\chi$ we have
\begin{align*}
 \int_\R \big(|H_x|^2+|H_z|^2+2|H_x H_z|\big)\dd t
 &\leq 2\int_\R (|H_x|^2+|H_z|^2)\dd t\leq C_\epsilon .
\end{align*}
For $\eta<|l|<1$ we have $2(\cosh l-\omega\cdot\sigma)\geq\eta^2$.
For $|l|\geq1$ the same quantity is bounded below by
$e^{|l|}(1-e^{-|l|})^2$. Thus an upper bound for the integral of the
absolute values of the three terms, including the kernel, is
\begin{align*}
 C_\epsilon\left(\eta^{-7-2s}
    +\int_1^\infty e^{-(7/2+s-\beta)l}\dd l\right)
 =C_\epsilon\left(\eta^{-7-2s}+\frac{e^{-(1+s)}}{1+s}\right).
\end{align*}
This justifies applying Fubini's theorem separately to the three terms
for fixed $\epsilon$ and $\eta$.

For any $g\in\mathcal G$, we replace $(\omega,\sigma)$ by $(g\omega,g\sigma)$
in $I_{\epsilon,\eta}$ and then integrate over $\mathcal G$. Since
\begin{align*}
 B(g\omega)\cdot A(g\sigma)=gB(\omega)\cdot gA(\sigma)=B_\omega\cdot A_\sigma
\end{align*}
and both $K$ and the cutoff functions are invariant under this change of
variables, it suffices to integrate the factors containing $H$. By
\eqref{eq:norm} and the change of variables $v=t+l$, we obtain
\begin{align*}
 \int_{\mathcal G}\int_\R |H(t,g\omega)|^2\dd t\dd g&=G_\omega^2,\\
 \int_{\mathcal G}\int_\R |H(t+l,g\sigma)|^2\dd t\dd g
 &=\int_{\mathcal G}\int_\R |H(v,g\sigma)|^2\dd v\dd g=G_\sigma^2.
\end{align*}
On the other hand, let
\begin{align*}
 Q_l(\omega,\sigma)
 =\int_{\mathcal G}\int_\R H(t,g\omega)H(t+l,g\sigma)\dd t\dd g .
\end{align*}
By the Cauchy--Schwarz inequality in $L^2(\R\times\mathcal G)$
and the above two equalities, we obtain
$|Q_l(\omega,\sigma)|\leq G_\omega G_\sigma$, which implies that
\begin{align*}
 &e^{\beta l}G_\omega^2 B_\omega\cdot A_\sigma
 +e^{-\beta l}G_\sigma^2 B_\sigma\cdot A_\omega-2Q_l(\omega,\sigma)\\
 &\qquad\geq e^{\beta l}G_\omega^2 B_\omega\cdot A_\sigma
 +e^{-\beta l}G_\sigma^2 B_\sigma\cdot A_\omega-2G_\omega G_\sigma .
\end{align*}
Since $\chi_\omega\chi_\sigma K\geq0$, we can multiply both sides
by $c\chi_\omega\chi_\sigma K$ and integrate. Interchanging $\omega$
and $\sigma$ in the integral containing $G_\sigma^2$, we see that the two
terms containing squares have the common factor $G_\omega^2 B_\omega\cdot A_\sigma$.
Since $e^{\beta l}+e^{-\beta l}=2\cosh(\beta l)$, by dividing both
sides by two we obtain \eqref{eq:lower}. This proves \textbf{Claim I}.
Since $B_\omega\cdot A_\sigma$ may change sign, we have used the
Cauchy--Schwarz inequality only for the mixed term.

In order to express the right hand side of \eqref{eq:lower} in terms
of the two angular operators, as in \textbf{Section~\ref{sec:angular}}
we let $d_\lambda=7/2-s+\lambda$.
For $\lambda\in\{\gamma,\gamma_*\}$ and any two Lipschitz functions
$f$ and $j$ on $\Sph^6$, we define
\begin{align*}
 \mathcal B_\lambda^\eta(f,j)
 =c\iint\int_{|l|>\eta}K
 \left[\cosh((7/2-s)l) f_\omega j_\omega
       -\cosh(d_\lambda l) f_\omega j_\sigma\right]\dd l\dd\omega\dd\sigma.
\end{align*}

\Needspace{5\baselineskip}
\noindent\textbf{Claim II.} For any such $f$ and $j$, we have
\begin{align*}
 \lim_{\eta\longrightarrow0^+}\mathcal B_\lambda^\eta(f,j)
 =\langle f,P_\lambda j\rangle.
\end{align*}
Indeed, letting $M=\cosh((7/2-s)l)$ and $N=\cosh(d_\lambda l)$, we have
\begin{align*}
 M f_\omega j_\omega-N f_\omega j_\sigma
 =(M-N)f_\omega j_\omega+Nf_\omega(j_\omega-j_\sigma).
\end{align*}
Since $K$ is symmetric in $\omega$ and $\sigma$, by interchanging $\omega$
and $\sigma$ and taking the average in the integral of the last term, we obtain
\begin{align*}
 \frac N2\big[f_\omega(j_\omega-j_\sigma)+f_\sigma(j_\sigma-j_\omega)\big]
 =\frac N2(f_\omega-f_\sigma)(j_\omega-j_\sigma).
\end{align*}
For $|l|\leq1$, we have $|M-N|\leq Cl^2$ by Taylor's formula. Since
$f$ and $j$ are Lipschitz continuous, the product of the two differences
is bounded by $C|\omega-\sigma|^2$. Put $\rho=|\omega-\sigma|$. Since
\begin{align*}
 2(\cosh l-\omega\cdot\sigma)
 =2(\cosh l-1)+\rho^2\geq l^2+\rho^2,
\end{align*}
the sum of the absolute values after symmetrization, including $K$,
is bounded by $C(l^2+\rho^2)^{-5/2-s}$. To integrate this bound, let
$\theta$ be the angle between $\omega$ and $\sigma$. Then
$\rho=2\sin(\theta/2)$ and
\begin{align*}
 (\sin\theta)^5\dd\theta
 =\rho^5\cos^4(\theta/2)\dd\rho
 =\rho^5(1-\rho^2/4)^2\dd\rho .
\end{align*}
Thus the contribution from $|l|\leq\eta$ is bounded in absolute
value, uniformly in $\omega$, by
\begin{align*}
 C\int_{-\eta}^\eta\int_0^2
       \frac{\rho^5\dd\rho\dd l}{(l^2+\rho^2)^{5/2+s}} .
\end{align*}
We divide this integral into two parts.

\noindent\textbf{(a)} If $0\leq\rho\leq\eta$, then
$R=(l^2+\rho^2)^{1/2}\leq\sqrt{2}\eta$. Since $\rho^5\leq R^5$,
by using polar coordinates in the $(l,\rho)$ plane, we obtain
\begin{align*}
 \int_{-\eta}^\eta\int_0^\eta
       \frac{\rho^5\dd\rho\dd l}{(l^2+\rho^2)^{5/2+s}}
 &\leq C\int_0^{\sqrt{2}\eta} R^{5}R^{-5-2s}R\dd R
 =\frac{C(\sqrt{2}\eta)^{2-2s}}{2-2s}.
\end{align*}

\noindent\textbf{(b)} If $\eta<\rho\leq2$, then
$(l^2+\rho^2)^{5/2+s}\geq\rho^{5+2s}$. Hence
\begin{align*}
 \int_{-\eta}^\eta\int_\eta^2
       \frac{\rho^5\dd\rho\dd l}{(l^2+\rho^2)^{5/2+s}}
 &\leq 2\eta\int_\eta^2 \rho^{-2s}\dd\rho\\
 &\leq\begin{cases}
 C_s\eta &\textnormal{if }0<s<1/2,\\
 2\eta\log(2/\eta)&\textnormal{if }s=1/2,\\
 C_s\eta^{2-2s} &\textnormal{if }1/2<s<1.
 \end{cases}
\end{align*}
By \textbf{(a)} and \textbf{(b)}, the sum of these two integrals
approaches zero as $\eta\longrightarrow0^+$. On the other hand,
for all $|l|\geq1$ we have
$2(\cosh l-\omega\cdot\sigma)\geq e^{|l|}(1-e^{-|l|})^2$.
Since $\max\{7/2-s,|d_\lambda|\}\leq7/2$, it follows that
$(M+N)K\leq C_s e^{-s|l|}$. Thus we may remove the restriction on $l$
and integrate the two symmetrized terms in either order. In the first
we integrate in $l$ and $\sigma$, and in the second only in $l$.
By \eqref{eq:mass} and the definition of $J_\lambda$ this gives
\begin{align*}
 \lim_{\eta\downarrow0}\mathcal B_\lambda^\eta(f,j)
 &=p_0(\lambda)\int_{\Sph^6} f_\omega j_\omega\dd\omega\\
 &\quad+\frac12\iint_{(\Sph^6)^2}
 (f_\omega-f_\sigma)(j_\omega-j_\sigma)J_\lambda\dd\omega\dd\sigma\\
 &=\langle f,P_\lambda j\rangle
\end{align*}
by \eqref{eq:angularform}. This proves \textbf{Claim II}.

Since $d_{\gamma_*}=0$ and $d_\gamma=\beta$, we can write the right hand
side of \eqref{eq:lower} as
\begin{align*}
 \mathcal B_{\gamma_*}^\eta(\chi G,\chi G)
 -\sum_{i=1}^7\mathcal B_\gamma^\eta(\chi G^2 B_i,\chi A_i).
\end{align*}
Indeed, by using the same restriction $|l|>\eta$ in all the integrals,
the sum of the terms involving only $\omega$ in the brackets is
\begin{align*}
 M\chi_\omega^2G_\omega^2(1-B_\omega\cdot A_\omega)=0
 \qquad\textnormal{for all }\omega\in D.
\end{align*}
Taking out the factor $\chi_\omega\chi_\sigma$ in the remaining terms,
we obtain
\begin{align*}
 -\cosh(0)G_\omega G_\sigma
 +\cosh(\beta l)G_\omega^2\sum_{i=1}^7 B_i(\omega)A_i(\sigma),
\end{align*}
which is precisely the expression in the bracket in \eqref{eq:lower}.
For each fixed $\epsilon>0$, by \textbf{Lemma~\ref{lem:reduction-even}}
we have
\begin{align*}
 \chi G=(\chi w)U_0,\qquad
 \chi G^2 B_i=(\chi w)U_0^2\widetilde B_i,\qquad
 \chi A_i=(\chi w)a_i .
\end{align*}
Since $\chi w$ is smooth and supported a positive distance from
$\partial D$, these functions are Lipschitz after extension by zero.
Hence \textbf{Claim II} applies to each form separately. On the left hand
side of \eqref{eq:lower} we retain the sum in \eqref{eq:logbracket}.
Its absolute integrability follows from \eqref{eq:hessian}, and the
omitted set $|\log(R/r)|\leq\eta$ shrinks to the null set $R=r$.
Hence, by the dominated convergence theorem, we obtain
$\lim_{\eta\longrightarrow0^+}I_{\epsilon,\eta}=I_\epsilon$.
By \textbf{Claim I} and \textbf{Claim II}, letting
$\eta\longrightarrow0^+$ in \eqref{eq:lower} gives \eqref{eq:Ecut}.
Here $\epsilon$ is fixed throughout the passage to the limit.
\end{proof}

\subsection{Comparison with the derivatives of the solution}

In this subsection we shall compare $m_iG$ with a suitable multiple of
$A_i$ for each $1\leq i\leq7$, where $m_i(\omega)=\omega_i$.
By the definition of $\mathcal D$ we have
\begin{align*}
 \langle\chi G,P_{\gamma_*}(\chi G)\rangle
 =\langle\chi G,\mathcal D(\chi G)\rangle
  +\sum_{i=1}^7\langle\chi m_iG,P_\gamma(\chi m_iG)\rangle.
\end{align*}
Under the assumption \eqref{eq:target}, the first term on the right hand
side is nonnegative. To estimate the remaining terms, we recall that,
for $\omega\in D$, $A_i(\omega)$ is the derivative of $u(\omega+\tau e_i)$
at $\tau=0$, where $e_i$ is the $i$th coordinate unit vector. We first
establish the equation satisfied by $A_i$.

\begin{lemma}\label{lem:reduction-translation}
For each $1\leq i\leq7$, we have
\begin{align}\label{eq:translation}
 P_\gamma A_i=0\qquad\textnormal{in }D.
\end{align}
\end{lemma}

\begin{proof}
Fix $x_0\in C_b$ and choose $r>0$ with $\overline{B_{3r}(x_0)}\subset C_b$.
Write $u=f+v$, where $f=\eta u$, $\eta\in C_c^\infty(C_b)$ and
$\eta=1$ on $B_{2r}(x_0)$. By \textbf{Proposition~\ref{prop:variation}},
$f$ is smooth with compact support. For the local part we average
\eqref{eq:lap} at the two displacements $y$ and $-y$ and differentiate,
obtaining
\begin{align*}
 \partial_i(-\Delta)^s f(x)
 &=\frac c2\int_{\R^7}
 \frac{2\partial_i f(x)-\partial_i f(x+y)-\partial_i f(x-y)}
 {|y|^{7+2s}}\dd y
 =(-\Delta)^s\partial_i f(x).
\end{align*}
Indeed, for $F=f$ or $\partial_i f$, the terms linear in $y$ cancel,
so that $|2F(x)-F(x+y)-F(x-y)|\leq C\min\{|y|^2,1\}$. This bounds
both the original integrand and its derivative by a function whose
integral in $y$ is at most
\begin{align*}
 C\int_0^1 t^{1-2s}\dd t+C\int_1^\infty t^{-1-2s}\dd t
 =\frac C{2-2s}+\frac C{2s}.
\end{align*}

On the other hand, for all $x\in B_r(x_0)$ and $z\in\operatorname{supp}v$, we have
$|x-z|\geq r$. Write $K_x(z)=|x-z|^{-7-2s}$. Since $v(x)=0$,
$(-\Delta)^sv(x)=-c\int v(z)K_x(z)\dd z$. The identity
\begin{align*}
 \partial_{x_i}K_x(z)
 =-(7+2s)(x_i-z_i)|x-z|^{-9-2s}=-\partial_{z_i}K_x(z)
\end{align*}
gives $|v(z)\partial_{x_i}K_x(z)|\leq C|z|^{-8-s}$ for large $|z|$,
uniformly for $x\in B_r(x_0)$, since $|v(z)|\leq C(1+|z|^s)$.
The bound is integrable at infinity, so that
\begin{align*}
 \partial_i(-\Delta)^s v(x)
 &=-c\int_{\R^7}v(z)\partial_{x_i}K_x(z)\dd z
 =c\int_{\R^7}v(z)\partial_{z_i}K_x(z)\dd z .
\end{align*}
To integrate by parts take a smooth cutoff $\zeta_R$ equal to one on
$B_R$, zero outside $B_{2R}$, with $|\nabla\zeta_R|\leq C/R$. In the
weak derivative formula we may also cut off $K_x$ in $B_{r/2}(x)$,
where both $v$ and its weak gradient vanish. Therefore
\begin{align*}
 \int v\zeta_R\,\partial_{z_i}K_x\dd z
 &=-\int(\partial_i v)\zeta_R K_x\dd z
   -\int v(\partial_i\zeta_R)K_x\dd z,\\
 \left|\int v(\partial_i\zeta_R)K_x\dd z\right|
 &\leq C R^s R^{-1}R^{-7-2s}R^7=CR^{-1-s}
\end{align*}
for all large $R$. By \eqref{eq:reduction-collar},
$A_i\in L^1(\Sph^6)$ since $A_i=O(d^{s-1})$ near the sheets,
and outside a large ball $\partial_i v(z)=|z|^{s-1}A_i(z/|z|)$ almost
everywhere. Thus
\begin{align*}
 \int_{|z|>R}|\partial_i v(z)|K_x(z)\dd z
 &\leq C\|A_i\|_1\int_R^\infty t^{s-1}t^{-7-2s}t^6\dd t
 =C\|A_i\|_1\frac{R^{-1-s}}{1+s}.
\end{align*}
Since $\partial_i v(x)=0$, by letting $R\longrightarrow\infty$, we obtain
\begin{align*}
 \partial_i(-\Delta)^s v(x)
 =-c\int_{\R^7}(\partial_i v)(z)K_x(z)\dd z
 =(-\Delta)^s\partial_i v(x).
\end{align*}
By \textbf{Proposition~\ref{prop:variation}}, the weak derivative of
$u$ used here agrees almost everywhere with the extension by zero
of its classical derivative in $C_b$. Adding the two parts gives
$(-\Delta)^s\partial_i u=\partial_i(-\Delta)^s u=0$ in $C_b$.
Evaluating at $|x|=1$ and recalling
$\partial_i u(r\omega)=r^{s-1}A_i(\omega)$ gives \eqref{eq:translation}.
\end{proof}

By \textbf{Lemma~\ref{lem:reduction-translation}}, we can compare the
functions $m_iG$ and $C_i A_i$ in $D$. In order to estimate the error due
to the cutoff, we choose the constants $C_i$ so that the leading terms of
these two functions agree on both sheets. Indeed, since $m_iG=w m_iU_0$
and $A_i=w a_i$, by \textbf{Lemma~\ref{lem:reduction-even}} it suffices to
have $C_i a_i=Lm_i$ on $\partial D$. Let
\begin{align*}
 C_i=\frac{L\alpha}{sq b}\quad(1\leq i\leq6),
 \qquad\textnormal{and}\qquad C_7=-\frac{Lb}{sq\alpha}.
\end{align*}
For all $\omega=(\alpha\xi,\pm b)\in\partial D$, we have
\begin{align*}
 C_i a_i&=\frac{L\alpha}{sq b}\,sq b\xi_i=L\alpha\xi_i=Lm_i
      \qquad(1\leq i\leq6),\\
 C_7a_7&=-\frac{Lb}{sq\alpha}(\mp sq\alpha)=\pm Lb=Lm_7.
\end{align*}
To see which terms have to be estimated after this matching, consider
the identity
\begin{align*}
 X^2-YU=(X-CU)^2+(2CX-C^2U-Y)U .
\end{align*}
In the angular form we take $X=m_iG$, $Y=G^2B_i$, $U=A_i$ and $C=C_i$.
The square will be nonnegative by \textbf{Lemma~\ref{lem:positive}},
and in the last product the operator acts on the derivative $A_i$
multiplied by the cutoff. Accordingly, for $1\leq i\leq7$, we let
\begin{align*}
 h_i=m_iG-C_i A_i,\qquad V_i=2C_i m_iG-C_i^2 A_i-G^2 B_i
 \qquad\textnormal{in }D
\end{align*}
and extend $h_i$ and $V_i$ by zero outside $D$. We write $h=(h_i)_{i=1}^7$
and $V=(V_i)_{i=1}^7$.

\begin{lemma}\label{lem:reduction-matching}
For $E_\epsilon$ given by \eqref{eq:Ecut}, we have
\begin{align}\label{eq:decomp}
 \begin{split}
 E_\epsilon&=\langle\chi G,\mathcal D(\chi G)\rangle
 +\sum_{i=1}^7\langle\chi h_i,P_\gamma(\chi h_i)\rangle+\mathcal R_\epsilon,\\
 \mathcal R_\epsilon&=\sum_{i=1}^7\langle\chi V_i,P_\gamma(\chi A_i)\rangle.
 \end{split}
\end{align}
Moreover, if we write $h=w k$ and $V=w p$ in $D$, then $k$ and $p$ extend
to Lipschitz continuous functions on $\overline D$ satisfying
\begin{align}\label{eq:cancel}
 |p|+|k|\leq C d,\qquad\textnormal{and}\qquad
 p\cdot a=-|k|^2\qquad\textnormal{on }\overline D.
\end{align}
\end{lemma}

\begin{proof}
For simplicity, we write $[f,j]=\langle\chi f,P_\gamma(\chi j)\rangle$.
By the bilinearity and symmetry of the form, we have
\begin{align*}
 {[h_i,h_i]}&=[m_iG,m_iG]-2C_i[m_iG,A_i]+C_i^2[A_i,A_i],\\
 {[V_i,A_i]}&=2C_i[m_iG,A_i]-C_i^2[A_i,A_i]-[G^2B_i,A_i].
\end{align*}
Adding these two equalities, we obtain
\begin{align*}
 {[h_i,h_i]}+[V_i,A_i]=[m_iG,m_iG]-[G^2B_i,A_i].
\end{align*}
Summing over $i$ and using the definitions of $\mathcal D$ and $E_\epsilon$,
we obtain \eqref{eq:decomp}.

It remains to prove \eqref{eq:cancel}. Since
$G^2B_i=(wU_0)^2 w^{-1}\widetilde B_i=w U_0^2\widetilde B_i$, we have
\begin{align*}
 k_i=m_iU_0-C_i a_i,\qquad
 p_i=2C_i m_iU_0-C_i^2 a_i-U_0^2\widetilde B_i.
\end{align*}
By \textbf{Lemma~\ref{lem:reduction-even}}, $k$ and $p$ are Lipschitz
continuous on $\overline D$. Since $U_0=L$ and $C_i a_i=Lm_i$ on $\partial D$,
we have $k=0$ on $\partial D$. Furthermore, by \eqref{eq:B} and
\textbf{Lemma~\ref{lem:reduction-projection}}, for each fixed $i$ we obtain
\begin{align*}
 C_i^2a_i=C_im_iL=L^2 b_i^0=L^2\widetilde B_i
 \qquad\textnormal{on }\partial D.
\end{align*}
It follows that $p_i=2C_i m_iL-C_i m_iL-C_i m_iL=0$ on $\partial D$
for all $1\leq i\leq7$. This also holds when $L=0$.

For $\omega=\omega_\pm(\varphi,\xi)$ near a sheet, put
$\omega_0=\omega_\pm(0,\xi)$. By the Lipschitz estimates and the
boundary values just proved,
\begin{align*}
 |k_\omega|+|p_\omega|
 &\leq C|\omega-\omega_0|=2C\sin(\varphi/2)
 =\frac{C d_\omega}{\cos(\varphi/2)}\leq C' d_\omega .
\end{align*}
Away from the two sheets $d$ is bounded below by a positive constant,
giving the first inequality in \eqref{eq:cancel} throughout $D$.
On the other hand, since
$\sum_{i=1}^7 m_i^2=1$ and $\widetilde B\cdot a=1$, we have
\begin{align*}
 p\cdot a
 &=2U_0\sum_{i=1}^7 C_i m_i a_i-\sum_{i=1}^7 C_i^2 a_i^2-U_0^2\widetilde B\cdot a\\
 &=-\sum_{i=1}^7(m_iU_0-C_i a_i)^2=-|k|^2.
\end{align*}
This proves \eqref{eq:cancel}.
\end{proof}

The two cancellations in \eqref{eq:cancel} have different consequences.
The componentwise matching, which uses the boundary values of
$\widetilde B$ in \eqref{eq:B}, gives
\begin{align*}
 |h|+|V|\leq Cw d=Cd^s\qquad\textnormal{in }D .
\end{align*}
Thus $|V_i A_i|$ is bounded by $Cd^{2s-1}$ for each $i$. After
summation the identity for $p\cdot a$ gives one more power of $d$,
\begin{align*}
 \sum_{i=1}^7 V_i A_i=w^2p\cdot a=-w^2|k|^2=-|h|^2=O(d^{2s}).
\end{align*}
We next use this improvement when the two factors $V$ and $A$ are
evaluated at different points.

\subsection{An estimate of the error term}

By \textbf{Lemma~\ref{lem:reduction-angular}} and
\textbf{Lemma~\ref{lem:reduction-matching}}, it remains to estimate
$\mathcal R_\epsilon$. The two forms on the right hand side of
\eqref{eq:Ecut} may diverge separately as $\epsilon\longrightarrow0^+$.
We shall estimate $\mathcal R_\epsilon$ after summing over all seven
components in \eqref{eq:decomp}.

\begin{lemma}\label{lem:reduction-error}
For the fixed profile $u$ and vector field $\Psi$, there exists a
positive constant $C_s$ independent of $\epsilon$ such that
\begin{align}\label{eq:rem}
 |\mathcal R_\epsilon|\leq C_s\epsilon^s
 \qquad\textnormal{for all sufficiently small }\epsilon>0.
\end{align}
In particular, $\displaystyle\lim_{\epsilon\longrightarrow0^+}\mathcal R_\epsilon=0$
for all $0<s<1$.
\end{lemma}

\begin{proof}
We first express $\mathcal R_\epsilon$ as an integral containing
a difference of cutoff functions. We shall then prove two claims to
estimate this integral.

For fixed $\epsilon>0$, $A_i$ and $\chi A_i$ are both integrable on
$\Sph^6$ and smooth in a neighborhood of $\operatorname{supp}\chi$.
For either function $F$ define
\begin{align*}
 P_{\gamma,\rho}F(\omega)
 =p_0(\gamma)F_\omega
 +\int_{|\omega-\sigma|>\rho}(F_\omega-F_\sigma)
       J_\gamma(\omega,\sigma)\dd\sigma .
\end{align*}
Write $\sigma=\cos r\,\omega+\sin r\,\xi$ with $\xi$ a unit tangent vector.
For $\omega\in\operatorname{supp}\chi$ we have uniformly
\begin{align*}
 F(\sigma)-F(\omega)=r\nabla_S F(\omega)\cdot\xi+O_\epsilon(r^2).
\end{align*}
The linear term integrates to zero in $\xi$, since $J_\gamma$ depends
only on $\omega\cdot\sigma=\cos r$ and the integral of $\xi$ over
the unit tangent sphere is zero. On the omitted cap we have
$|\omega-\sigma|=2\sin(r/2)\leq\rho$, so $r\leq2\rho$ for small $\rho$.
Using $\dd\sigma=(\sin r)^5\dd r\dd\xi$ and
\textbf{Lemma~\ref{lem:kernel}}, we obtain
\begin{align*}
 \sup_{\operatorname{supp}\chi}
 |P_{\gamma,\rho}F-P_\gamma F|
 &\leq C_\epsilon \int_0^{2\rho} r^2 r^{-6-2s}r^5\dd r
 = C_\epsilon\frac{(2\rho)^{2-2s}}{2-2s}.
\end{align*}
In particular, for fixed $\epsilon$ we can pass to the limit after
multiplication by $\chi V_i$ and integration in $\omega$.

To relate this limit to the bilinear form, take $f=\chi V_i$ and
$j=\chi A_i$. Interchanging the two variables in the truncated integral
and averaging gives
\begin{align*}
 \int_{\Sph^6}fP_{\gamma,\rho}j\dd\omega
 &=p_0(\gamma)\int_{\Sph^6}fj\dd\omega\\
 &\quad+\frac12\iint_{|\omega-\sigma|>\rho}
 (f_\omega-f_\sigma)(j_\omega-j_\sigma)J_\gamma\dd\omega\dd\sigma .
\end{align*}
Both $f$ and $j$ are Lipschitz for fixed $\epsilon$, so the right hand
side converges to \eqref{eq:angularform}. For the term without the cutoff
on $A_i$, the uniform estimate above and \eqref{eq:translation} yield
\begin{align*}
 \lim_{\rho\downarrow0}\int_D \chi^2V_iP_{\gamma,\rho} A_i\dd\omega
 =\int_D\chi^2 V_i P_\gamma A_i\dd\omega=0 .
\end{align*}
Here the equation is used only on the compact support of $\chi$ in $D$.
Hence, by subtracting the last integral for each $i$, we obtain
\begin{align*}
 \mathcal R_\epsilon
 =\lim_{\rho\downarrow0}\sum_{i=1}^7\int_D \chi V_i
 \big[P_{\gamma,\rho}(\chi A_i)-\chi P_{\gamma,\rho}A_i\big]\dd\omega .
\end{align*}
The difference in the bracket is the commutator of $P_{\gamma,\rho}$
with multiplication by $\chi$, applied to $A_i$. Since the mass
terms cancel and
\begin{align*}
 &\chi_\omega A_i(\omega)-\chi_\sigma A_i(\sigma)
 -\chi_\omega\big(A_i(\omega)-A_i(\sigma)\big)\\
 &\qquad=(\chi_\omega-\chi_\sigma)A_i(\sigma),
\end{align*}
we obtain
\begin{align*}
 &P_{\gamma,\rho}(\chi A_i)(\omega)-\chi_\omega P_{\gamma,\rho} A_i(\omega)\\
 &\qquad=\int_{|\omega-\sigma|>\rho}
 (\chi_\omega-\chi_\sigma) A_i(\sigma)J_\gamma(\omega,\sigma)\dd\sigma .
\end{align*}

We multiply the last equality by $\chi_\omega V_i(\omega)$ and sum over $i$.
Since $A=V=0$ outside $D$, we only need to consider
$(\omega,\sigma)\in D\times D$. By $V=w p$ and $A=w a$, the factor
multiplying $J=J_\gamma$ is
\begin{align*}
 w_\omega w_\sigma(\chi_\omega-\chi_\sigma)
   \chi_\omega p_\omega\cdot a_\sigma.
\end{align*}
Interchanging $\omega$ and $\sigma$ changes the sign of the cutoff
difference and replaces $\chi_\omega p_\omega\cdot a_\sigma$ by
$\chi_\sigma p_\sigma\cdot a_\omega$. This interchange is permissible
for each $\rho>0$, since $w\in L^1(D)$ and $J$ is bounded off the
cap of radius $\rho$. Taking the average, we obtain
\begin{align}\label{eq:comm}
 \begin{split}
 \mathcal R_\epsilon&=\frac12\lim_{\rho\downarrow0}
 \iint_{\substack{\omega,\sigma\in D\\|\omega-\sigma|>\rho}}
 w_\omega w_\sigma(\chi_\omega-\chi_\sigma)J(\omega,\sigma)\\
 &\quad{}\times\left[\chi_\omega p_\omega\cdot a_\sigma-
       \chi_\sigma p_\sigma\cdot a_\omega\right]\dd\omega\dd\sigma.
 \end{split}
\end{align}
Let $r=|\omega-\sigma|$ and $\Delta_\chi=|\chi_\omega-\chi_\sigma|$.

\Needspace{5\baselineskip}
\noindent\textbf{Claim I.} There exists a positive constant $C$
independent of $\epsilon$ such that for all $\omega,\sigma\in D$,
\begin{align*}
 \Delta_\chi\big|\chi_\omega p_\omega\cdot a_\sigma-
       \chi_\sigma p_\sigma\cdot a_\omega\big|\leq Cr^2 .
\end{align*}

If $\Delta_\chi=0$, the assertion holds. Hence we may assume that
$\Delta_\chi>0$. In order to apply \eqref{eq:cancel}, we write
\begin{align*}
 p_\omega\cdot a_\sigma&=p_\omega\cdot a_\omega+
                            p_\omega\cdot(a_\sigma-a_\omega),\\
 p_\sigma\cdot a_\omega&=p_\sigma\cdot a_\sigma+
                            p_\sigma\cdot(a_\omega-a_\sigma).
\end{align*}
It follows from \textbf{Lemma~\ref{lem:reduction-matching}} that the
bracket in \eqref{eq:comm} is equal to
\begin{align*}
 -\chi_\omega|k_\omega|^2+\chi_\sigma|k_\sigma|^2+
 (\chi_\omega p_\omega+\chi_\sigma p_\sigma)\cdot(a_\sigma-a_\omega).
\end{align*}
The factor $a_\sigma-a_\omega$ already supplies one power of $r$.
To estimate the other two terms we use the identity
\begin{align*}
 \chi_\omega|k_\omega|^2-\chi_\sigma|k_\sigma|^2
 &=(\chi_\omega-\chi_\sigma)|k_\omega|^2\\
 &\quad+\chi_\sigma(k_\omega+k_\sigma)\cdot(k_\omega-k_\sigma).
\end{align*}
Since $\Delta_\chi>0$, at least one of $d_\omega,d_\sigma$ is at most
$2\epsilon$. Hence, by the Lipschitz continuity of $d$ and \eqref{eq:cancel},
\begin{align*}
 \max\{d_\omega,d_\sigma\}&\leq2\epsilon+Cr,\\
 |k_\omega|+|k_\sigma|+|p_\omega|+|p_\sigma|&\leq C(\epsilon+r).
\end{align*}
Since $k$ and $a$ are Lipschitz continuous, by the above inequalities
we obtain
\begin{align*}
 \big|\chi_\omega|k_\omega|^2-\chi_\sigma|k_\sigma|^2\big|
 &\leq\Delta_\chi|k_\omega|^2+(|k_\omega|+|k_\sigma|)
                          |k_\omega-k_\sigma|\\
 &\leq C\big[\Delta_\chi(\epsilon+r)^2+(\epsilon+r)r\big],\\
 |(\chi_\omega p_\omega+\chi_\sigma p_\sigma)\cdot(a_\sigma-a_\omega)|
 &\leq C(\epsilon+r)r .
\end{align*}
Multiplying both estimates by $\Delta_\chi$ and adding, we obtain
\begin{align*}
 \Delta_\chi\big|\chi_\omega p_\omega\cdot a_\sigma-
       \chi_\sigma p_\sigma\cdot a_\omega\big|
 \leq C\big[\Delta_\chi^2(\epsilon+r)^2+\Delta_\chi(\epsilon+r)r\big].
\end{align*}

\Needspace{5\baselineskip}
\noindent\textbf{Case I.} $0<r\leq\epsilon$. Since the geodesic
distance between $\omega$ and $\sigma$ is
$2\arcsin(r/2)\leq\pi r/2$, by the gradient estimate for $\chi$ we have
$\Delta_\chi\leq Cr/\epsilon$. Since $\epsilon+r\leq2\epsilon$,
the right hand side of the above inequality is bounded by
\begin{align*}
 C\left[\frac{r^2}{\epsilon^2}(2\epsilon)^2+
         \frac{r}{\epsilon}(2\epsilon)r\right]\leq C'r^2 .
\end{align*}
Here the factor $\epsilon^2$ in the first term comes from
$|k_\omega|^2=-p_\omega\cdot a_\omega$.

\Needspace{5\baselineskip}
\noindent\textbf{Case II.} $r>\epsilon$. Since $\Delta_\chi\leq1$
and $\epsilon+r\leq2r$, the same right hand side is bounded by
$C[(2r)^2+2r^2]\leq C'r^2$. This proves \textbf{Claim I}.

For any measurable set $E\subseteq\Sph^6$, let
$\mu_w(E)=\int_{E\cap D}w\dd\omega$ and let
$S_\epsilon=\{\omega\in D\mid d_\omega\leq2\epsilon\}$.

\Needspace{5\baselineskip}
\noindent\textbf{Claim II.} There exists a positive constant $C_s$
independent of $\epsilon$ and $\omega$ such that
\begin{align*}
 \mu_w(S_\epsilon)&\leq C_s\epsilon^s,\\
 \int_D|\omega-\sigma|^{-4-2s}\dd\mu_w(\sigma)
 &\leq C_s\qquad\textnormal{for all }\omega\in D .
\end{align*}

Indeed, since $d=\delta$ in a neighborhood of $\partial D$, by
\eqref{eq:reduction-collar} we obtain
\begin{align*}
 \mu_w(S_\epsilon)
 &=2|\Sph^5|\int_0^{2\epsilon}
   v^{s-1}\frac{\cos^5(\theta_b-\arcsin v)}{\sqrt{1-v^2}}\dd v\\
 &\leq C\int_0^{2\epsilon}v^{s-1}\dd v
 =\frac Cs(2\epsilon)^s.
\end{align*}
In order to prove the second inequality, we first estimate the measure
of a cap. Since $d=\delta$ near $\partial D$ and both functions are
positive and continuous in $D$, we have $w(\sigma)\leq C\delta(\sigma)^{s-1}$
in $D$. For any $0<R\leq1$, if $|\sigma-\omega|\leq2R$ and
$1<t<1+R$, then
\begin{align*}
 |t\sigma-\omega|\leq |t\sigma-\sigma|+|\sigma-\omega|
 \leq t-1+2R<3R .
\end{align*}
On the other hand, in polar coordinates
$\delta(t\sigma)^{s-1}t^6=t^{5+s}\delta(\sigma)^{s-1}$, and
$\int_1^{1+R}t^{5+s}\dd t\geq R$. Consequently
\begin{align*}
 R\mu_w(B_{2R}(\omega))
 &\leq C\int_{D\cap B_{2R}(\omega)}
 \int_1^{1+R}\delta(\sigma)^{s-1}t^{5+s}\dd t\dd\sigma\\
 &\leq C\mu(B_{3R}(\omega))\leq C_s R^{6+s}.
\end{align*}
Dividing by $R$ gives the bound $C_s R^{5+s}$.

Let $R_j=2^{-j}$ for $j\geq0$. The sets $R_j<r\leq2R_j$ cover
$0<r\leq2$. For every $\omega\in D$ we have
\begin{align*}
 \int_D |\omega-\sigma|^{-4-2s}\dd\mu_w(\sigma)
 &\leq\sum_{j=0}^\infty R_j^{-4-2s}\mu_w(B_{2R_j}(\omega))\\
 &\leq C_s\sum_{j=0}^\infty R_j^{-4-2s+5+s}
 =\frac{C_s}{1-2^{s-1}}.
\end{align*}
Since $1-s>0$, the last series converges, which proves \textbf{Claim II}.

Since $\chi_\omega-\chi_\sigma=0$ if both points are outside
$S_\epsilon$, by \textbf{Claim I} and \textbf{Lemma~\ref{lem:kernel}}
the absolute value of the integrand in \eqref{eq:comm}, including the
measures, is bounded by
\begin{align*}
 C_s\big(\ind_{S_\epsilon}(\omega)+\ind_{S_\epsilon}(\sigma)\big)
 r^2r^{-6-2s}\dd\mu_w(\omega)\dd\mu_w(\sigma).
\end{align*}
By symmetry the two terms have the same integral. Since
$r^2r^{-6-2s}=r^{-4-2s}$, by \textbf{Claim II} both terms are integrable
on $D\times D$. Hence, by the dominated convergence theorem, we can
let $\rho\longrightarrow0^+$ in \eqref{eq:comm} and obtain
\begin{align*}
 |\mathcal R_\epsilon|
 &\leq C_s\int_{S_\epsilon}\int_D
       |\omega-\sigma|^{-4-2s}\dd\mu_w(\sigma)\dd\mu_w(\omega)\\
 &\leq C_s\mu_w(S_\epsilon)
 \leq C_s'\epsilon^s.
\end{align*}
This proves \eqref{eq:rem}.
\end{proof}

\begin{proof}[Proof of \textbf{Proposition~\ref{prop:reduction}}]
By \textbf{Lemma~\ref{lem:reduction-even}}, $G=wU_0$ on $D$. Since
$\chi w$ is smooth with compact support in $D$, $\chi G$ is an even Lipschitz
function on $\Sph^6$ with compact support in $D$. Hence by the assumption
\eqref{eq:target}, we have $\langle\chi G,\mathcal D(\chi G)\rangle\geq0$.
On the other hand, since $\chi h_i=(\chi w)k_i$ is Lipschitz continuous
on $\Sph^6$, by \textbf{Lemma~\ref{lem:positive}} we obtain
\begin{align*}
 \langle\chi h_i,P_\gamma(\chi h_i)\rangle\geq0
 \qquad\textnormal{for all }1\leq i\leq7.
\end{align*}
Combining \textbf{Lemma~\ref{lem:reduction-angular}},
\textbf{Lemma~\ref{lem:reduction-matching}} and
\textbf{Lemma~\ref{lem:reduction-error}}, we obtain
\begin{align*}
 \frac{I_\epsilon}{2}\geq E_\epsilon\geq\mathcal R_\epsilon
 \geq-C_s\epsilon^s.
\end{align*}
We have used the signs of the two quadratic forms for each fixed
$\epsilon>0$, so we need only take the limit in the first and last
expressions. Since $s>0$, by \eqref{eq:cutlimit} we have
\begin{align*}
 \frac12F_\Psi''(0)=\lim_{\epsilon\longrightarrow0^+}\frac{I_\epsilon}{2}
 \geq\lim_{\epsilon\longrightarrow0^+}(-C_s\epsilon^s)=0 .
\end{align*}
Finally, by \textbf{Proposition~\ref{prop:variation}}, the same conclusion holds for
all $\Psi\in C_c^\infty(\R^7,\R^7)$, including those whose support contains
the origin. This completes the proof.
\end{proof}

\section{The spectral comparison on the belt}\label{sec:spectral}

In this section we are going to establish the following inequality
for even functions on $\Sph^6$. By \textbf{Proposition~\ref{prop:reduction}},
this is sufficient to prove the stability of $u$.

\begin{proposition}\label{prop:spectral}
Let $u$ be a normalized profile on $C_b$ and let $D=C_b\cap\mathbb S^6$.
Assume that $G$ is a real-valued Lipschitz function on $\mathbb S^6$
with compact support in $D$ and that $G(-\omega)=G(\omega)$ for all
$\omega\in\mathbb S^6$. Then we have
\begin{align*}
 \langle G,\mathcal D G\rangle\geq0.
\end{align*}
\end{proposition}

Throughout this section we use the normalized surface measure
$\dd\mu=\dd\omega/|\mathbb S^6|$ and write
\begin{align*}
 \mathbb E f=\int_{\Sph^6}f\dd\mu,\qquad
 \langle f,g\rangle=\mathbb E(fg),\qquad \|f\|_2^2=\mathbb E(f^2).
\end{align*}
Thus the whole form in~\eqref{eq:angularform}, including the double
integral, is divided by $|\Sph^6|$ once. The multipliers are unchanged.
We denote by $f_n$ the orthogonal projection of $f$
onto the space of spherical harmonics of degree $n$. By parity,
$G_{2j+1}=0$ for all $j\geq0$. Furthermore, since $\|1\|_2=1$,
we have $G_0=\mathbb E G$. By \textbf{Lemma~\ref{lem:coordinate}},
it follows that
\begin{align*}
 \langle G,\mathcal D G\rangle
 &=\big[p_0(\gamma_*)-S_0\big]|\mathbb E G|^2
  +\sum_{j\geq1}\big[p_{2j}(\gamma_*)-S_{2j}\big]\|G_{2j}\|_2^2.
\end{align*}
We write $L_j:=2j(2j+5)$ for the eigenvalue of $-\Delta_S$
corresponding to degree $2j$. For any finite sum of even harmonics
the energy of the gradient can be computed term by term, since
\begin{align*}
 \int_{\Sph^6}\nabla_S f_{2j}\cdot\nabla_S f_{2k}\dd\mu
 &=\langle f_{2j},-\Delta_S f_{2k}\rangle
 =L_k\langle f_{2j},f_{2k}\rangle
 =\begin{cases}
 L_j\|f_{2j}\|_2^2 & j=k,\\
 0 & j\ne k.
 \end{cases}
\end{align*}
The form domain of $-\Delta_S$, that is, the domain of
$(-\Delta_S)^{1/2}$, is $H^1(\Sph^6)$. Thus for every even Lipschitz
function $f$ the spectral theorem gives the two identities
\begin{align*}
 \|f\|_2^2=(\mathbb E f)^2+\sum_{j\geq1}\|f_{2j}\|_2^2,\qquad
 \|\nabla_S f\|_2^2=\|(-\Delta_S)^{1/2}f\|_2^2
 =\sum_{j\geq1}L_j\|f_{2j}\|_2^2.
\end{align*}

We will show that $p_{2j}(\gamma_*)>S_{2j}$ for all $j\geq1$.
On the other hand, the coefficient of $|\mathbb E G|^2$ may be
negative. In this case the inequality in \textbf{Proposition~\ref{prop:spectral}}
would fail for a nonzero constant function on the whole sphere.
Since $G$ vanishes on the two caps outside $D$, the sum of its
nonconstant harmonics equals $-\mathbb E G$ in $L^2$ on these caps.
To see how to use this information, take any even Lipschitz function
$\phi$ vanishing on $D$ with $\mathbb E\phi>0$. Then
\begin{align*}
 \mathbb E G=-\frac{1}{\mathbb E\phi}
             \sum_{j\geq1}\langle G_{2j},\phi_{2j}\rangle,
\end{align*}
since $G\phi=0$. A weighted Cauchy--Schwarz estimate will compare
this sum with the positive terms of the quadratic form. We first
bound $b$ from above to find caps on which to place $\phi$. We then
bound the reciprocals of the positive coefficients by an affine
function of $L_j$, so that the estimate involves only
$\mathbb E\phi$, $\|\phi\|_2$ and $\|\nabla_S\phi\|_2$.
We take the auxiliary functions used to estimate $b$ and the mean
to depend on a single coordinate. The function $G$ may contain all
harmonics of each even degree.

Let $h=s/2$. We divide the interval $[0,1/2]$ into $1000$ closed
intervals, which we call cells. On the $i$-th cell we write
\begin{align}\label{spec:cells}
 l=\frac{i-1}{2000}\leq h\leq \frac{i}{2000}=H,
 \qquad 1\leq i\leq 1000 .
\end{align}
Although $0<h<1/2$, we include both endpoints when bounding rational
functions that extend continuously to them. For instance, if $a>H$,
then
\begin{align*}
 \frac{a+H}{a-H}-\frac{a+h}{a-h}
 =\frac{2a(H-h)}{(a-H)(a-h)}\geq0
 \qquad\textnormal{for all }l\leq h\leq H.
\end{align*}
We will apply this observation to the factors obtained by using the
recurrence formula for the gamma function.

\subsection{An upper bound for the width of the belt}\label{spec:test}

In this subsection we use the equation satisfied by $u$ to obtain
a necessary condition on the width of the belt. Let $U$ be the
restriction of $u$ to $\mathbb S^6$. Since $u$ is homogeneous of
degree $s$ and $(-\Delta)^s u=0$ in $C_b$, we have $P_s U=0$ in $D$.

\begin{lemma}\label{lem:spec-ground}
For any real-valued Lipschitz function $f$ on $\mathbb S^6$ with
compact support in $D$, we have
\begin{align}\label{spec:ground}
 \langle f,P_s f\rangle\geq 0.
\end{align}
\end{lemma}

\begin{proof}
Let $k=f/U$ in $D$ and $k=0$ on $\mathbb S^6\setminus D$. By
\textbf{Proposition~\ref{prop:variation}} and \textbf{Definition~\ref{def:profile}},
$U$ is smooth and positive in $D$.
Since $\operatorname{supp}f$ is a compact subset of $D$, there exists
a neighborhood of $\operatorname{supp}f$ on which $U$ has bounded
second derivatives and a positive lower bound. Thus $k$ and $Uk^2$
are Lipschitz functions vanishing in a neighborhood of $\partial D$.
Multiplying the equation for $U$ by $Uk^2$ and integrating over $D$
gives
\begin{align*}
 \langle Uk^2,P_s U\rangle=\int_D Uk^2 P_s U\dd\mu=0.
\end{align*}

We subtract this identity from $\langle f,P_s f\rangle$. To compute
the difference, we first
restrict both integrals in \eqref{eq:angularform} and \eqref{eq:angular}
to $|\omega-\sigma|>\rho$. Since $f=Uk$, we have
$p_0(s)\mathbb E(f^2)=p_0(s)\mathbb E(U^2k^2)$, so the two terms
involving $p_0(s)$ cancel. Let $U_\omega=U(\omega)$ and
$k_\omega=k(\omega)$. Interchanging $\omega$ and $\sigma$ and taking
the average, we see that the factors multiplying
$J_s(\omega,\sigma)\,d\omega\,d\sigma/|\mathbb S^6|$ in the respective
integrals are
\begin{align*}
 \frac12(U_\omega k_\omega-U_\sigma k_\sigma)^2
 \qquad\textnormal{and}\qquad
 \frac12(U_\omega-U_\sigma)(U_\omega k_\omega^2-U_\sigma k_\sigma^2).
\end{align*}
In the difference of these expressions, the two terms involving
only $\omega$ and the two involving only $\sigma$ cancel. In fact,
\begin{align*}
 &(U_\omega k_\omega-U_\sigma k_\sigma)^2
 -(U_\omega-U_\sigma)(U_\omega k_\omega^2-U_\sigma k_\sigma^2)\\
 &\qquad=U_\omega U_\sigma(k_\omega^2-2k_\omega k_\sigma+k_\sigma^2).
\end{align*}
In particular, the difference vanishes if either point lies outside
$D$, even though the individual terms need not vanish. Letting
$\rho\downarrow0$, we obtain
\begin{align*}
 \langle f,P_s f\rangle
 =\frac{1}{2|\mathbb S^6|}\iint_{(\mathbb S^6)^2}
 U(\omega)U(\sigma)(k(\omega)-k(\sigma))^2
 J_s(\omega,\sigma)\,d\omega\,d\sigma .
\end{align*}

To justify this limit, choose $\rho_0>0$ such that the
$2\rho_0$-neighborhood of $\operatorname{supp}f$ is contained in
the neighborhood where $U$ has bounded second derivatives. If
$|\omega-\sigma|<\rho_0$ and either difference of $f$ or $Uk^2$
is nonzero, both points lie in this neighborhood. The products of
differences above are then $O(|\omega-\sigma|^2)$. For the original
pointwise integral for $U$ at $\omega\in\operatorname{supp} f$,
subtract the odd linear term as in
\textbf{Lemma~\ref{lem:kernel}}. In either calculation the size of
the omitted integral for $0<\rho<\rho_0$ is bounded by
\begin{align*}
 C\int_0^{2\rho}r^2 r^{-6-2s}r^5\dd r
 =\frac{C(2\rho)^{2-2s}}{2-2s}\longrightarrow0 .
\end{align*}
Here $r$ is geodesic distance and
$|\omega-\sigma|=2\sin(r/2)\geq2r/\pi$ for $0\leq r\leq\pi$.
The bound is uniform on $\operatorname{supp} f$. Away from the
diagonal the kernel is bounded and $U$ is integrable.
Since $U\geq0$ and $J_s>0$, we obtain \eqref{spec:ground}.
\end{proof}

In the following we assume that $1\leq i\leq750$, that is, $H\leq3/8$.
We will show that $b<A_*(2H)$, where
\begin{align}\label{spec:opening}
 A_*(z)=\frac{31}{100}+\frac{37}{200}z+\frac{13}{200}z^2,
 \qquad A=A_*(2H).
\end{align}
Since the coefficients of $A_*$ are positive, on these cells we have
\begin{align*}
 0<\frac{31}{100}\leq A\leq A_*(3/4)
 =\frac{992+444+117}{3200}=\frac{1553}{3200}<1.
\end{align*}
For the moment we allow $A$ to be any number in $(0,1)$ and consider
the function
\begin{align*}
 f(t)=\big(1-(t/A)^6\big)_+,\qquad t=\omega_7,
\end{align*}
where $x_+=\max\{x,0\}$. If $b>A$, then $\operatorname{supp}f$ is a
compact subset of $D$. By \textbf{Lemma~\ref{lem:spec-ground}}, we
would then have $\langle f,P_s f\rangle\geq0$. Thus, to exclude the
case $b>A$, it suffices to prove that $\langle f,P_s f\rangle<0$
for $A=A_*(2H)$. We shall treat the case $b=A$ by continuity. The choice of the sixth power allows $f$ to remain
close to one near the equator, so that its mean is large, while
the contribution of the higher harmonics can be estimated by
the integral of $|\nabla_S f|^2$.

Let $a_j:=\|f_{2j}\|_2^2$. We first calculate the sum
$\sum_{j\geq1}L_ja_j$. In the coordinates
$\omega=(\sqrt{1-t^2}\,\xi,t)$ with $\xi\in\mathbb S^5$, the length
of each of the five unit tangent vectors to $\mathbb S^5$ is
multiplied by $\sqrt{1-t^2}$. The derivative with respect to $t$
is perpendicular to these five vectors and has length
$(1-t^2)^{-1/2}$. Consequently $d\omega=(1-t^2)^2\,dt\,d\xi$.
Since $\int_0^1(1-t^2)^2\,dt=1-2/3+1/5=8/15$, by combining the
two integrals for $t>0$ and $t<0$ we obtain
\begin{align*}
 \mathbb E w(|t|)=\frac{15}{8}\int_0^1 w(t)(1-t^2)^2\,dt
 \qquad\textnormal{for all continuous }w\textnormal{ on }[0,1].
\end{align*}

By projecting $e_7$ onto the tangent space at $\omega$, we have
$\nabla_S t=e_7-t\omega$ and $|\nabla_S t|^2=1-t^2$. Since $f$ is
continuous at $t=\pm A$, its weak derivative is $-6t^5/A^6$
for $|t|<A$ and is zero for $|t|>A$. By the chain rule and the
orthogonality of the spherical harmonics, we obtain
\begin{align*}
 E:=\sum_{j\geq1}L_j a_j
 &=\|\nabla_S f\|_2^2
   =\frac{36\cdot15}{8A^{12}}\int_0^A t^{10}(1-t^2)^3\,dt\\
 &=\frac{36\cdot15}{8A}
   \left(\frac1{11}-\frac{3A^2}{13}
                 +\frac{3A^4}{15}-\frac{A^6}{17}\right).
\end{align*}
In the last equality we have used
\begin{align*}
 t^{10}(1-t^2)^3=t^{10}-3t^{12}+3t^{14}-t^{16}.
\end{align*}
For instance, the integral of the second term is $-3A^{13}/13$
before multiplication by $36\cdot15/(8A^{12})$.

By \eqref{eq:mult}, we have
\begin{align*}
 p_{2j}(s)=4^s
 \frac{\Gamma(j+7/2+h)\Gamma(j+h)}
      {\Gamma(j+7/2-h)\Gamma(j-h)} .
\end{align*}
The factor $\Gamma(j-h)$ needs special care when $j=0$. Using
$\Gamma(1+h)=h\Gamma(h)$ and $\Gamma(1-h)=-h\Gamma(-h)$ gives
\begin{align*}
 p_0(s)&=-4^s\frac{\Gamma(7/2+h)}{\Gamma(7/2-h)}
              \frac{\Gamma(1+h)}{\Gamma(1-h)}<0 .
\end{align*}
All four arguments on the right are positive. This expression also
shows that $p_0(s)\to-1$ as $s\downarrow0$, despite the poles of
$\Gamma(h)$ and $\Gamma(-h)$ at $h=0$.
For $j\geq1$, by the recurrence formula for the gamma function we obtain
\begin{align}\label{spec:B}
 B_j(h):=\frac{p_{2j}(s)}{|p_0(s)|}
  =\prod_{k=1}^j\frac{k+5/2+h}{k+5/2-h}
   \prod_{k=2}^j\frac{k-1+h}{k-1-h}.
\end{align}
Indeed, by using $\Gamma(1+h)=h\Gamma(h)$ and
$\Gamma(1-h)=(-h)\Gamma(-h)$, we have
\begin{align*}
 \frac{\Gamma(j+h)\Gamma(-h)}{\Gamma(h)\Gamma(j-h)}
  =\prod_{m=0}^{j-1}\frac{m+h}{m-h}
  =-\prod_{m=1}^{j-1}\frac{m+h}{m-h}.
\end{align*}
The other quotient in $p_{2j}(s)/p_0(s)$ gives the product of the
factors $(m+7/2+h)/(m+7/2-h)$ for $0\leq m\leq j-1$. This proves
\eqref{spec:B}. The second product is empty when $j=1$, so
$B_1(h)=(7/2+h)/(7/2-h)$. Both products extend to $h=0$ with
value one.

\begin{lemma}\label{lem:spec-trial}
Let $0<A<1$ and $0<h\leq H\leq3/8$. For the above function $f$,
we have
\begin{align}\label{spec:trial}
 \begin{aligned}
 \frac{\langle f,P_s f\rangle}{|p_0(s)|a_0}
 &\leq \mathcal T(A,H),\\
 \mathcal T(A,H)
 &:=-1+\frac1{a_0}\left[
   \sum_{j=1}^{12}B_j(H)a_j
   +\frac{B_{12}(H)}{L_{12}}\left(E-\sum_{j=1}^{12} L_j a_j\right)
 \right].
 \end{aligned}
\end{align}
\end{lemma}

\begin{proof}
Since $f$ is even and $a_0=(\mathbb E f)^2>0$, by
\textbf{Lemma~\ref{lem:positive}} we obtain
\begin{align*}
 \frac{\langle f,P_s f\rangle}{|p_0(s)|}
 =-a_0+\sum_{j\geq1}B_j(h)a_j .
\end{align*}
By \eqref{spec:B}, $B_j(h)\leq B_j(H)$ for all $j\geq1$.
On the other hand, by the fourth inequality of
\textbf{Lemma~\ref{lem:spec-poly}} below, we have
\begin{align*}
 \frac{B_{j+1}(h)}{B_j(h)}
 =\frac{(j+7/2+h)(j+h)}{(j+7/2-h)(j-h)}
 \leq\frac{L_{j+1}}{L_j}
 \qquad\textnormal{for all }j\geq12.
\end{align*}
Multiplying both sides by $B_j(h)/L_{j+1}$, we know that
$B_j(h)/L_j$ is nonincreasing for $j\geq12$. Hence, for all $j>12$,
\begin{align*}
 B_j(h)a_j=\frac{B_j(h)}{L_j}\,L_j a_j
 \leq \frac{B_{12}(h)}{L_{12}}L_j a_j
 \leq \frac{B_{12}(H)}{L_{12}}L_j a_j .
\end{align*}
By summing these inequalities and using the formula for $E$, we obtain
\begin{align*}
 \sum_{j>12} B_j(h)a_j
 \leq\frac{B_{12}(H)}{L_{12}}\sum_{j>12} L_j a_j
 =\frac{B_{12}(H)}{L_{12}}
 \left(E-\sum_{j=1}^{12} L_j a_j\right).
\end{align*}
Combining this estimate with $B_j(h)\leq B_j(H)$ for
$1\leq j\leq12$ and dividing by $a_0$, we obtain \eqref{spec:trial}.
\end{proof}

We point out that $A$ and all the $a_j$ are fixed on each cell.
Thus the above estimate does not require any monotonicity of $b$
with respect to $s$.

\subsection{The projections of the test function}\label{spec:projections}

In this subsection we calculate $a_j$ in \eqref{spec:trial}. We use the
Gegenbauer polynomials $C_n=C_n^{5/2}$. By the recurrence relation
in~\cite[Table~18.9.1]{DLMF}, taking $\lambda=5/2$ and replacing $n$
by $n-1$ gives
\begin{align*}
 C_{-1}=0,\quad C_0=1,\qquad
 nC_n=(2n+3)tC_{n-1}-(n+3)C_{n-2}\quad(n\geq1).
\end{align*}
For example, $C_1=5t$ and $2C_2=7t(5t)-5=35t^2-5$.
In particular, the recurrence alternates between odd and even
polynomials. To compute the coefficients explicitly, write
$C_n(t)=\sum_{k=0}^n c_{n,k}t^k$, with $c_{0,0}=1$ and $c_{n,k}=0$
if $k<0$ or $k>n$. Equating the coefficients of $t^k$ gives
\begin{align*}
 c_{n,k}=\frac{2n+3}{n}\,c_{n-1,k-1}
         -\frac{n+3}{n}\,c_{n-2,k}.
\end{align*}
Both odd and even degrees are needed in this recursion, although
only the rows with $n$ even enter the final sum.

\begin{lemma}\label{lem:spec-zonal}
For all $n\geq0$ we have
\begin{align*}
 f_n=\frac{\langle f,C_n\rangle}{\|C_n\|_2^2}C_n,\qquad
 \|C_n\|_2^2=\frac5{2n+5}\binom{n+4}{4}.
\end{align*}
\end{lemma}

\begin{proof}
The projection onto degree $n$ commutes with rotations fixing $e_7$,
since both the harmonic subspace and its orthogonal complement are
invariant. Thus $f_n$ depends only on $t$. Evaluate its homogeneous
polynomial at $(\pm\sqrt{1-t^2},0,\ldots,0,t)$ and average the two
equal values. The odd powers of the first coordinate cancel, so
for suitable constants $\alpha_a$,
\begin{align*}
 f_n(t)=\sum_{a=0}^{\lfloor n/2\rfloor}
       \alpha_a (1-t^2)^a t^{n-2a}.
\end{align*}
Every term is a polynomial of degree at most $n$.
For $k<n$, repeated multiplication
of $1$ by $t$ in the decomposition in \textbf{Lemma~\ref{lem:coordinate}}
shows that $t^k$ has no harmonics of degree greater than $k$.
Thus $\langle f_n,t^k\rangle=0$.

For the weight $(1-t^2)^2$ on $(-1,1)$, \cite[Table~18.3.1]{DLMF}
identifies the polynomial of degree $n$ orthogonal to all lower
degrees, up to a constant, as $C_n^{5/2}$. In particular, the same
argument applied to the projections of $C_n$ itself shows that
$C_n$ belongs to degree $n$. Indeed, it has no higher degrees and
each lower projection is a polynomial of degree less than $n$,
orthogonal to $C_n$. Therefore if $f_n=\alpha C_n$, then
$\alpha\|C_n\|_2^2=\langle f_n,C_n\rangle=\langle f,C_n\rangle$.
Multiplying the squared norm in the cited table by the probability
density factor $15/16$ on the full interval $(-1,1)$ and using
$\Gamma(5/2)=(3/2)(1/2)\Gamma(1/2)=3\sqrt\pi/4$, we find
\begin{align*}
 \|C_n\|_2^2
 &=\frac{15}{16}\frac{2^{-4}\pi\Gamma(n+5)}
 {n!(n+5/2)\Gamma(5/2)^2}
 =\frac{15}{16}\frac{(n+4)!}{9\,n!(n+5/2)}\\
 &=\frac5{2n+5}\frac{(n+4)!}{4!\,n!}.
\end{align*}
This completes the proof.
\end{proof}

By \textbf{Lemma~\ref{lem:spec-zonal}}, in order to calculate $a_j$
it suffices to calculate $\langle f,t^k\rangle$ for the even integers
$0\leq k\leq2j$. By making the change of variables $t=Ax$, we obtain
\begin{align*}
 I_k&:=\frac{15}8\int_0^A(t/A)^k(1-t^2)^2\,dt
 =\frac{15 A}{8}\int_0^1 x^k(1-2A^2x^2+A^4x^4)\,dx\\
 &=\frac{15 A}8\left(\frac1{k+1}-\frac{2A^2}{k+3}
                          +\frac{A^4}{k+5}\right).
\end{align*}
Since $f(t)=1-(t/A)^6$ for $0\leq t\leq A$ and $f(t)=0$ for
$A<t\leq1$, it follows that
\begin{align*}
 \langle f,t^k\rangle&=A^k(I_k-I_{k+6})\\
 &=\frac{45A^{k+1}}4
 \left(\frac1{(k+1)(k+7)}
 -\frac{2A^2}{(k+3)(k+9)}
 +\frac{A^4}{(k+5)(k+11)}\right).
\end{align*}
Here each pair of fractions has been combined using
$1/m-1/(m+6)=6/[m(m+6)]$. Taking the squared norm of the
projection cancels one of the two factors of $\|C_{2j}\|_2^2$ in
the denominator. Thus
\begin{align*}
 a_j&=\frac{\langle f,C_{2j}\rangle^2}{\|C_{2j}\|_2^2}
 =\frac{4j+5}{5\binom{2j+4}{4}}
 \left(\sum_{a=0}^j c_{2j,2a}A^{2a}
 (I_{2a}-I_{2a+6})\right)^2 .
\end{align*}
For instance, by using $C_0=1$, $C_2=(35t^2-5)/2$ and
$\|C_2\|_2^2=(5/9)\binom64=25/3$, we have
\begin{align*}
 a_0=(I_0-I_6)^2,\qquad
 a_1=\frac{3}{100}\big[35A^2(I_2-I_8)-5(I_0-I_6)\big]^2.
\end{align*}
The factor $3/100$ in the last equality is the product of $1/4$
and $1/\|C_2\|_2^2$. The last projection needed is $a_{12}$,
which uses the moments up to $I_{30}$. Hence, when $A$ and $H$
are rational, we can calculate $\mathcal T(A,H)$ by rational arithmetic.

\begin{lemma}\label{lem:spec-width}
Assume that $1\leq i\leq750$ in \eqref{spec:cells}. Then we have
\begin{align*}
 b<A_*(2H).
\end{align*}
\end{lemma}

\begin{proof}
By the calculation in \textbf{Subsection~\ref{spec:finite}} below, we have
$\mathcal T(A_*(2H),H)<-1/100$. Let $A=A_*(2H)$.
If $b>A$, by \textbf{Lemma~\ref{lem:spec-trial}} we obtain
$\langle f,P_s f\rangle<0$, which contradicts \eqref{spec:ground}.
If $b=A$, the support $\{|t|\leq A\}$ meets the boundary of $D$.
The formula for $E$ is continuous for $A>0$, all the $a_j$ are
polynomials in $A$ and $a_0>0$. Thus for $A'=A(1-1/m)$ with
$m$ sufficiently large, $\mathcal T(A',H)<0$ by continuity.
Now $\{|t|\leq A'\}$ is compactly contained in $D$, which gives
the same contradiction. Hence $b<A_*(2H)$.

\end{proof}

\subsection{Recurrence relations for the even degrees}\label{spec:recurrence}

Up to now we have estimated the width of the belt by using
$P_s$. We now turn to the difference of the two terms in
$\mathcal D$. In this subsection we consider all the cells in
\eqref{spec:cells}. For $j\geq0$, let
\begin{align*}
 S(j)=S_{2j},\qquad R_j=\frac{p_{2j}(\gamma_*)}{S(j)},\qquad
 D_j=p_{2j}(\gamma_*)-S(j)=S(j)(R_j-1).
\end{align*}
By \textbf{Lemma~\ref{lem:coordinate}}, $D_j$ is the eigenvalue
of $\mathcal D$ corresponding to the spherical harmonics of degree
$2j$. Since $S(j)$ is a positive weighted sum of multipliers of
$P_\gamma$, the sign of $D_j$ is the sign of $R_j-1$. Our aim is
to estimate $R_j$ by comparing consecutive degrees. The recurrence
for the gamma function then replaces all the gamma quotients by
rational functions, and the limit at infinity supplies the value
from which to start the comparison.

For convenience,
we write $P_j(x)=j(j+5/2)+x(x+5/2)$ and $P_j=P_j(h)$.
Here $P_j$ denotes a polynomial, while $P_s$, $P_\gamma$ and
$P_{\gamma_*}$ denote the angular operators of
\textbf{Section~\ref{sec:angular}}.

\begin{lemma}\label{lem:spec-ratio}
For all $j\geq0$, we have
\begin{align}
 S(j)&=4^s\frac{\Gamma(j+5/2+h)\Gamma(j+h)}
                    {\Gamma(j+7/2-h)\Gamma(j+1-h)}P_j,
                    \label{spec:Sj}\\
 p_{2j}(\gamma_*)&=4^s
   \left(\frac{\Gamma(j+7/4+h)}{\Gamma(j+7/4-h)}\right)^2.
   \label{spec:star}
\end{align}
Furthermore, $\displaystyle\lim_{j\longrightarrow\infty}R_j=1$ and
\begin{align}
 \frac{S(j+1)}{S(j)}
   &=\frac{(j+5/2+h)(j+h)P_{j+1}}
           {(j+7/2-h)(j+1-h)P_j},\label{spec:ratio}\\
 \frac{R_j}{R_{j+1}}
   &=\left(\frac{j+7/4-h}{j+7/4+h}\right)^2
     \frac{S(j+1)}{S(j)}=1+h F_j.\label{spec:R}
\end{align}
Here $F_j=N_j/B_j^*$, where
\begin{align*}
 N_j={}&(9/4-4h)j^3+(189/16-21h)j^2\\
       &+(441/32-231h/8+33h^2/4+4h^3)j\\
       &-245h/32+231h^2/16+7h^3,\\
 B_j^*={}&(j+7/4+h)^2(j+7/2-h)(j+1-h)P_j .
\end{align*}
\end{lemma}

\begin{proof}
We divide the proof into the following three claims.

\Needspace{5\baselineskip}
\noindent\textbf{Claim I.} The formulas \eqref{spec:Sj} and
\eqref{spec:star} hold for all $j\geq0$.

For $\ell=2j$, the four arguments in~\eqref{eq:mult} simplify in
pairs because
\begin{align*}
 7+\gamma_*&=2s-\gamma_*=\tfrac72+s,\\
 7+\gamma_*-2s&=-\gamma_*=\tfrac72-s.
\end{align*}
Adding $2j$ and dividing by two gives $j+7/4+h$ twice in the
numerator and $j+7/4-h$ twice in the denominator. This proves
\eqref{spec:star}. On the other hand,
by taking $\gamma=s-1$ in \eqref{eq:mult}, we obtain
\begin{align*}
 \frac{p_{2j+1}(\gamma)}{4^s}
 &=\frac{\Gamma(j+7/2+h)\Gamma(j+1+h)}
         {\Gamma(j+7/2-h)\Gamma(j+1-h)},\\
 \frac{p_{2j-1}(\gamma)}{4^s}
 &=\frac{\Gamma(j+5/2+h)\Gamma(j+h)}
         {\Gamma(j+5/2-h)\Gamma(j-h)}\qquad(j\geq1).
\end{align*}
To put these over the same denominator, write
\begin{align*}
 Z_j=\frac{\Gamma(j+5/2+h)\Gamma(j+h)}
           {\Gamma(j+7/2-h)\Gamma(j+1-h)} .
\end{align*}
In the first quotient we lower both numerator arguments by one.
In the second we raise both denominator arguments by one, using
$1/\Gamma(z)=z/\Gamma(z+1)$. Thus
\begin{align*}
 \frac{p_{2j+1}(\gamma)}{4^s Z_j}
 &=\frac{\Gamma(j+7/2+h)}{\Gamma(j+5/2+h)}
   \frac{\Gamma(j+1+h)}{\Gamma(j+h)}
 =(j+5/2+h)(j+h),\\
 \frac{p_{2j-1}(\gamma)}{4^s Z_j}
 &=\frac{\Gamma(j+7/2-h)}{\Gamma(j+5/2-h)}
   \frac{\Gamma(j+1-h)}{\Gamma(j-h)}
 =(j+5/2-h)(j-h),
\end{align*}
where the second line is used only for $j\geq1$. By \eqref{eq:S},
it suffices to verify that
\begin{align*}
 \frac{(2j+5)(j+5/2+h)(j+h)+2j(j+5/2-h)(j-h)}{4j+5}
 =P_j .
\end{align*}
Indeed, the two products in the numerator, before multiplication
by $2j+5$ and $2j$, are $j(j+5/2)+h^2\pm h(2j+5/2)$.
Since the two weights have sum one and difference $5/(4j+5)$,
the term linear in $h$ is $5h(2j+5/2)/(4j+5)=5h/2$. This proves
\eqref{spec:Sj}. In the case $j=0$ we omit the second term and have
$S(0)=4^s Z_0(5/2+h)h=4^s Z_0P_0=p_1(\gamma)>0$.

\Needspace{5\baselineskip}
\noindent\textbf{Claim II.} We have
$\displaystyle\lim_{j\longrightarrow\infty}R_j=1$.

By Stirling's formula, for any fixed $a$ we have
\begin{align*}
 \Gamma(j+a)&\sim\sqrt{2\pi}\,e^{-j}j^{j+a-1/2}
 \left(1+\frac{a}{j}\right)^{j+a-1/2}e^{-a}
 \sim\sqrt{2\pi}\,e^{-j}j^{j+a-1/2}
 \qquad\textnormal{as }j\longrightarrow\infty.
\end{align*}
Indeed, for fixed $a$ the logarithm of the factor after
$j^{j+a-1/2}$ in the first expression is
\begin{align*}
 (j+a-1/2)\log(1+a/j)-a
 =(j+a-1/2)\big(a/j+O(j^{-2})\big)-a=O(j^{-1}).
\end{align*}
Consequently $\Gamma(j+a)/\Gamma(j+b)\sim j^{a-b}$.
Since each quotient in \eqref{spec:Sj} is asymptotic to $j^{2h-1}$
and $P_j\sim j^2$, by \textbf{Claim I} we obtain
\begin{align*}
 S(j)\sim 4^s j^{2h-1}j^{2h-1}j^2=4^s j^{4h},
 \qquad p_{2j}(\gamma_*)\sim 4^s(j^{2h})^2=4^s j^{4h}.
\end{align*}
Dividing the second asymptotic formula by the first one, we obtain
\textbf{Claim II}.

\Needspace{5\baselineskip}
\noindent\textbf{Claim III.} The recurrence relations \eqref{spec:ratio}
and \eqref{spec:R} hold for all $j\geq0$.

By \textbf{Claim I} and $\Gamma(x+1)=x\Gamma(x)$, we have
\begin{align*}
 \frac{Z_{j+1}}{Z_j}
 &=\frac{j+5/2+h}{j+7/2-h}\,\frac{j+h}{j+1-h},&
 \frac{S(j+1)}{S(j)}&=\frac{Z_{j+1}}{Z_j}\frac{P_{j+1}}{P_j},\\
 \frac{p_{2j+2}(\gamma_*)}{p_{2j}(\gamma_*)}
 &=\left(\frac{j+7/4+h}{j+7/4-h}\right)^2 .
\end{align*}
The first line proves \eqref{spec:ratio}. On the other hand, by
the second line we have
\begin{align*}
 \frac{R_j}{R_{j+1}}
 &=\frac{p_{2j}(\gamma_*)}{p_{2j+2}(\gamma_*)}\frac{S(j+1)}{S(j)}
 =\left(\frac{j+7/4-h}{j+7/4+h}\right)^2 \frac{S(j+1)}{S(j)}.
\end{align*}
In order to prove the last equality in \eqref{spec:R}, by clearing
the denominator we only need to show that
\begin{align*}
 (j+7/4-h)^2(j+5/2+h)(j+h)P_{j+1}-B_j^*=hN_j.
\end{align*}

In order to use the symmetry of $P_j$ and $P_{j+1}$, let
$z=j+7/4$, $c_1=21/16$ and $e=h^2+5h/2-c_1$. In fact,
\begin{align*}
 j(j+5/2)&=(z-7/4)(z+3/4)=z^2-z-c_1,\\
 (j+1)(j+7/2)&=(z-3/4)(z+7/4)=z^2+z-c_1.
\end{align*}
Thus $P_j=z^2-z+e$ and $P_{j+1}=z^2+z+e$. Replacing $z$ by
$z+h$ in the first line and by $z-h$ in the second also gives
\begin{align*}
 (j+5/2+h)(j+h)&=(z+h)^2-(z+h)-c_1,\\
 (j+7/2-h)(j+1-h)&=(z-h)^2+(z-h)-c_1 .
\end{align*}
Hence, if we let
\begin{align*}
 \mathcal A(z)=(z-h)^2\big[(z+h)^2-(z+h)-c_1\big](z^2+z+e),
\end{align*}
$B_j^*=\mathcal A(-z)$, so the desired difference is
$\mathcal A(z)-\mathcal A(-z)$. Since the even powers of $z$ cancel,
it suffices to calculate the coefficients of the odd powers.
The first two factors give
\begin{align*}
 &(z^2-2hz+h^2)\big[z^2+(2h-1)z+h^2-h-c_1\big]\\
 &\qquad=z^4-z^3+q_2z^2+q_1z+q_0,
\end{align*}
where
\begin{align*}
 q_2&=h^2-2h(2h-1)+(h^2-h-c_1)=-2h^2+h-c_1,\\
 q_1&=h^2(2h-1)-2h(h^2-h-c_1)=h^2+2c_1h,\\
 q_0&=h^2(h^2-h-c_1).
\end{align*}
Multiplying by $z^2+z+e$, the terms $z^4\cdot z$ and $-z^3\cdot z^2$
cancel. The remaining odd coefficients yield
\begin{align*}
 \mathcal A(z)-\mathcal A(-z)&=2(q_1+q_2-e)z^3+2(q_0+e q_1)z,\\
 2(q_1+q_2-e)&=h(4c_1-3-4h),\\
 2(q_0+e q_1)&=h\big[-4c_1^2+6c_1h+(3+4c_1)h^2+4h^3\big].
\end{align*}
Put $\alpha=9/4-4h$ and
$\beta=-441/64+63h/8+33h^2/4+4h^3$. Substituting $c_1=21/16$
and $z=j+7/4$ gives
\begin{align*}
 \frac{\mathcal A(z)-\mathcal A(-z)}h
 &=\alpha z^3+\beta z\\
 &=\alpha j^3+\frac{21}{4}\alpha j^2
  +\left(\frac{147}{16}\alpha+\beta\right)j
  +\frac{343}{64}\alpha+\frac74\beta.
\end{align*}
In the last two terms the constants independent of $h$ cancel,
since $(343/64)(9/4)=(7/4)(441/64)$. Therefore
\begin{align*}
 \frac{147}{16}\alpha+\beta
 &=\frac{441}{32}-\frac{231}8 h+\frac{33}4h^2+4h^3,\\
 \frac{343}{64}\alpha+\frac74\beta
 &=-\frac{245}{32}h+\frac{231}{16}h^2+7h^3,
\end{align*}
which implies that $\mathcal A(z)-\mathcal A(-z)=hN_j$.
This proves \textbf{Claim III} and completes the proof.
\end{proof}

\subsection{Four polynomial inequalities}\label{spec:poly}

In order to apply the above recurrence relations, we establish
the following four inequalities. The first two are used to estimate
$F_j$ and $S(j)$, respectively. The third one gives a comparison for
all $j\geq20$, and the last one is used in the proof of
\textbf{Lemma~\ref{lem:spec-trial}}.

\begin{lemma}\label{lem:spec-poly}
For each of the following polynomials $Q(j,h)$ we have
\begin{align*}
 Q(j,h)\geq0\qquad\textnormal{for all }j\geq j_0
 \qquad\textnormal{and}\qquad 0\leq h\leq h_0,
\end{align*}
where $j_0$ and $h_0$ are given in the corresponding row.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}clcc@{}}
\toprule
 & $Q(j,h)$ & $j_0$ & $h_0$ \\
\midrule
1 & $N_j(j+5/2)^3-(9/4-4h)B_j^*$ & $1$ & $1/2$\\
2 & $(j+5/2+h)(j+h)P_{j+1}-(j+7/2-h)(j+1-h)P_j$
  & $1$ & $1/2$\\
3 & $(j+5/2)^2(L_{j+1}-14)-(j+7/2)^2(L_j-14)$
  & $20$ & $1/2$\\
4 & $(j+7/2-h)(j-h)L_{j+1}-(j+7/2+h)(j+h)L_j$
  & $12$ & $3/8$\\
\bottomrule
\end{tabular}
\end{center}
\end{lemma}

\Needspace{7\baselineskip}
\begin{proof}
We denote the four polynomials in the table by $Q_1,\ldots,Q_4$.

\noindent\textbf{Claim I.} We have $Q_1\geq0$ for all $j\geq1$
and $0\leq h\leq1/2$.

In order to estimate $N_j$ from below, we write
\begin{align*}
 N_j=a(j^3+21j^2/4)+b j+c,\qquad a=9/4-4h\geq1/4.
\end{align*}
We claim that $b\geq4a$ and $b+c\geq4a$. Indeed,
\begin{align*}
 32(b-4a)&=153-412h+264h^2+128h^3,\\
 32(b+c-4a)&=153-657h+726h^2+352h^3 .
\end{align*}
The quadratic part of the first expression has derivative
$-412+528h\leq-148$ on $[0,1/2]$ and takes the value $13$ at
$1/2$. The quadratic part of the second is positive, since
\begin{align*}
 726h^2-657h+153
 &=726\left(h-\frac{657}{1452}\right)^2
   +\frac{4\cdot726\cdot153-657^2}{4\cdot726}\\
 &=726\left(h-\frac{657}{1452}\right)^2+\frac{12663}{2904}.
\end{align*}
Both cubic terms are nonnegative. Hence for $j\geq1$,
\begin{align*}
 bj+c-4aj&=(b-4a)(j-1)+(b+c-4a)\geq0,\\
 N_j&\geq a(j^3+21j^2/4+4j)\geq a(j+7/6)^3.
\end{align*}
To see the last inequality, we calculate
\begin{align*}
 j^3+21j^2/4+4j-(j+7/6)^3
 &=\frac74j^2-\frac1{12}j-\frac{343}{216}\\
 &\geq\frac53j^2-\frac{343}{216}\geq\frac{17}{216}.
\end{align*}
On the other hand, $h(h+5/2)\leq3/2$ implies
$P_j\leq j^2+5j/2+3/2=(j+1)(j+3/2)$. With this substitution
$B_j^*$ is bounded by a product of six positive factors. Their
arithmetic mean is independent of $h$, since
\begin{align*}
 \frac{2(7/4+h)+(7/2-h)+(1-h)+1+3/2}6=\frac74 .
\end{align*}
By the arithmetic-geometric mean inequality,
\begin{align*}
 B_j^*&\leq(j+7/4+h)^2(j+7/2-h)(j+1-h)(j+1)(j+3/2)\\
 &\leq(j+7/4)^6 .
\end{align*}
Since
\begin{align*}
 \frac{(j+7/4)^2}{j+5/2}
 =j+1+\frac{9}{16(j+5/2)}
 \leq j+1+\frac9{56}\leq j+\frac76,
\end{align*}
we have $aB_j^*\leq a(j+7/6)^3(j+5/2)^3\leq N_j(j+5/2)^3$.
This proves \textbf{Claim I}.

\Needspace{5\baselineskip}
\noindent\textbf{Claim II.} We have $Q_k\geq0$ for $k=2,3,4$
in the corresponding ranges of the table.

\noindent\textbf{(a)} For $Q_2$, by the definition of $P_j$ we have
\begin{align*}
 (j+5/2+h)(j+h)&=P_j+2jh,\\
 (j+7/2-h)(j+1-h)&=P_{j+1}-(2j+7)h.
\end{align*}
The product $P_jP_{j+1}$ therefore cancels, leaving
\begin{align*}
 Q_2=h\big[2jP_{j+1}+(2j+7)P_j\big]\geq0.
\end{align*}
\noindent\textbf{(b)} For $Q_3$, we add and subtract
$(j+5/2)^2(L_j-14)$. Since
$L_j=4j^2+10j$ and $L_{j+1}-L_j=8j+14$, this gives
\begin{align*}
 Q_3&=(j+5/2)^2(8j+14)-(2j+6)(4j^2+10j-14)\\
 &=\big(8j^3+54j^2+120j+175/2\big)
   -\big(8j^3+44j^2+32j-84\big)\\
 &=10j^2+88j+343/2>0 .
\end{align*}
\noindent\textbf{(c)} For $Q_4$, we separate the terms that are
even and odd in $h$ by using the identity
\begin{align*}
 (j+7/2\pm h)(j\pm h)=j(j+7/2)+h^2\pm(2j+7/2)h .
\end{align*}
The even part is multiplied by $L_{j+1}-L_j=4(2j+7/2)$, and
the odd part contributes a multiple of $L_{j+1}+L_j$. Hence
\begin{align*}
 Q_4
 &=\big[j(j+7/2)+h^2\big](8j+14)
   -h(2j+7/2)(8j^2+28j+14)\\
 &=(2j+7/2)\big[(1-2h)(4j^2+14j)+4h^2-14h\big].
\end{align*}
For $h\leq3/8$ we have $1-2h\geq1/4$ and $14h\leq21/4$.
Thus for $j\geq12$,
\begin{align*}
 Q_4\geq(2j+7/2)\left(\frac{4j^2+14j}4-\frac{21}4\right)>0.
\end{align*}
This proves \textbf{Claim II} and completes the proof.
\end{proof}

\subsection{Lower bounds for the positive even degrees}\label{spec:positivedeg}

We first show that $D_j>0$ for all $j\geq1$. In order to control
the term corresponding to $j=0$, we will also need an estimate
of $D_j$ from below in terms of $L_j$.

\begin{lemma}\label{lem:spec-positive}
For all $j\geq1$, we have $S(j+1)\geq S(j)$ and
\begin{align*}
 R_j-1\geq\frac{h(9/4-4H)}{2(j+5/2)^2}.
\end{align*}
In particular, $D_j>0$ for all $j\geq1$.
\end{lemma}

\begin{proof}
By dividing the first inequality of \textbf{Lemma~\ref{lem:spec-poly}}
by $(j+5/2)^3B_j^*>0$ and applying the second inequality to
\eqref{spec:ratio}, we obtain
\begin{align*}
 F_j\geq\frac{9/4-4h}{(j+5/2)^3}>0
 \qquad\textnormal{and}\qquad S(j+1)\geq S(j)
 \qquad\textnormal{for all }j\geq1.
\end{align*}
Here we have used $9/4-4h\geq9/4-4H\geq1/4$. For any $n\geq j\geq1$,
by multiplying the equalities in \eqref{spec:R} we have
\begin{align*}
 R_j=R_{n+1}\prod_{k=j}^n(1+hF_k)
 \geq R_{n+1}\left(1+h\sum_{k=j}^n F_k\right).
\end{align*}
Indeed, all the terms containing at least two factors $hF_k$, such
as $h^2 F_j F_{j+1}$, are nonnegative. Since $(x+5/2)^{-3}$ is
decreasing, we have
\begin{align*}
 \int_k^{k+1}\frac{dx}{(x+5/2)^3}\leq \frac{1}{(k+5/2)^3}.
\end{align*}
In order to pass to the limit in the finite sums, we observe that
the coefficients of $N_k$ are bounded on $[0,1/2]$, which implies
that $|N_k|\leq Ck^3$ for $k\geq1$.
In $B_k^*$ the four linear factors are at least $k$ and
$P_k\geq k^2$. Consequently $0<F_k\leq C/k^3$ and
$\sum_{k=j}^{\infty} F_k$ converges. By
\textbf{Lemma~\ref{lem:spec-ratio}}, $R_{n+1}\to1$. Thus we may
pass to the limit on the right hand side of the finite product
inequality, without estimating any infinite product. Using
$\int (x+5/2)^{-3}\dd x=-1/[2(x+5/2)^2]$, we obtain
\begin{align}\label{spec:tail}
 \begin{aligned}
 R_j-1&\geq h\sum_{k=j}^\infty F_k
 \geq h(9/4-4H)\int_j^\infty\frac{dx}{(x+5/2)^3}\\
 &=\frac{h(9/4-4H)}{2(j+5/2)^2}.
 \end{aligned}
\end{align}
Since $S(j)>0$ and $D_j=S(j)(R_j-1)$, the assertion follows.
\end{proof}

For the first few indices we need a more precise estimate. Let $M=20$.
We use \eqref{spec:tail} at $j=M$ and apply \eqref{spec:R} successively
for $j=M-1,\ldots,1$, retaining the products which we discarded above.
For $1\leq j<M$, let $N_j^-$ be the expression obtained by replacing
$h$ by $l$ in each monomial of $N_j$ with positive coefficient and by
$H$ in each monomial with negative coefficient. In particular,
writing $N_j(x)$ for the value of $N_j$ at $h=x$, we have
\begin{align*}
 N_j^-={}&(9/4-4H)(j^3+21j^2/4)
        +(441/32-231H/8)j-245H/32\\
        &+(33j/4+231/16)l^2+(4j+7)l^3
        \leq N_j(h).
\end{align*}
It is useful to see explicitly that the loss from using the two
different endpoints cannot make this lower bound negative. Since
$H+l\leq1$, $H^2+Hl+l^2\leq3/4$ and $H-l=1/2000$,
\begin{align*}
 N_j(H)-N_j^-
 &=(33j/4+231/16)(H^2-l^2)+(4j+7)(H^3-l^3)\\
 &\leq\frac{j}{2000}
 \left(\frac{33}4+\frac{231}{16}+\frac34(4+7)\right)
 <\frac{31j}{2000}.
\end{align*}
In the proof of \textbf{Lemma~\ref{lem:spec-poly}} we showed
$N_j(H)\geq(9/4-4H)(j^3+21j^2/4+4j)\geq j$. Hence $N_j^->0$.
For the denominator, $P_j(H)-P_j(h)=(H-h)(H+h+5/2)\geq0$.
The two factors with $-h$ are largest at $l$, so
\begin{align*}
 F_j=\frac{N_j(h)}{B_j^*}\geq\frac{N_j^-}{B_j^*}
 \geq f_j^-:=\frac{N_j^-}
 {(j+7/4+H)^2(j+7/2-l)(j+1-l)P_j(H)}>0.
\end{align*}
The factor $h$ in $R_j/R_{j+1}-1=hF_j$ will be kept outside the
lower bound. Replacing it immediately by $l$ would lose the entire
estimate on the first cell, where $l=0$. In fact,
\begin{align*}
 \frac{R_j-1}{h}=F_j+(1+hF_j)\frac{R_{j+1}-1}{h}.
\end{align*}
Let $T_j$ and $W_j$ be defined by
\begin{align*}
 T_M&=\frac{9/4-4H}{2(M+5/2)^2},&
 T_j&=f_j^-+(1+l f_j^-)T_{j+1}\qquad (j=M-1,\ldots,1),\\
 W_1&=1,&
 W_{j+1}&=W_j\frac{(j+5/2+l)(j+l)P_{j+1}(l)}
       {(j+7/2-l)(j+1-l)P_j(H)}\qquad (1\leq j<M).
\end{align*}
We now prove the following two claims by induction, starting at
$j=M$ for $T_j$ and at $j=1$ for $W_j$.

\Needspace{5\baselineskip}
\noindent\textbf{Claim I.} We have $R_j-1\geq hT_j$ for all
$1\leq j\leq M$.

Indeed, the inequality holds for $j=M$ by \eqref{spec:tail}.
If it holds for $j+1$, then by \eqref{spec:R} we have
\begin{align*}
 R_j-1
 &=hF_j+(1+hF_j)(R_{j+1}-1)\\
 &\geq h\big[f_j^-+(1+l f_j^-)T_{j+1}\big]=hT_j.
\end{align*}
Here $T_j>0$ for every $j$ since $T_M>0$ and $f_j^->0$.
This proves \textbf{Claim I}.

\Needspace{5\baselineskip}
\noindent\textbf{Claim II.} We have $S(j)\geq W_jS(1)$ for all
$1\leq j\leq M$.

Since $W_1=1$, equality holds for $j=1$. On the other hand, since
$P_k(l)\leq P_k(h)\leq P_k(H)$, by \eqref{spec:ratio} we have
\begin{align*}
 \frac{S(j+1)}{S(j)}
 &\geq\frac{(j+5/2+l)(j+l)P_{j+1}(l)}
 {(j+7/2-l)(j+1-l)P_j(H)}
 =\frac{W_{j+1}}{W_j}
 \qquad\textnormal{for all }1\leq j<M.
\end{align*}
In particular, $S(j+1)/W_{j+1}\geq S(j)/W_j$, which implies
\textbf{Claim II}. Combining \textbf{Claims I} and \textbf{II},
we obtain
\begin{align*}
 D_j=S(j)(R_j-1)\geq h S(1) W_jT_j
 \qquad\textnormal{for all }1\leq j\leq M.
\end{align*}

For $j\geq M$, by using $S(j)\geq S(M)$ in \eqref{spec:tail},
we obtain a lower bound for $D_j$ proportional to $(j+5/2)^{-2}$.
Since $L_j=2j(2j+5)$, we will estimate $1/D_j$ by an affine function
of $L_j$. In this way we can estimate the sum over all $j\geq1$
by the $L^2$ norms of a function and its gradient on the sphere.

Let $K_0=hS(1)T_1>0$ and let $\theta$ be the maximum of zero and
the following numbers,
\begin{align*}
 \frac{T_1/(W_jT_j)-1}{L_j-14}\quad(2\leq j<M),\qquad
 \frac{T_1/(W_MT_M)}{L_M-14}.
\end{align*}
Since $L_1=14$, the function $1+\theta(L_j-14)$ takes the value one
at $j=1$. For $2\leq j<M$ the first set of numbers is obtained by
solving $T_1/(W_jT_j)\leq1+\theta(L_j-14)$ for $\theta$.
We will use the last number for all $j\geq M$.

\begin{lemma}\label{lem:spec-weight}
With $K_0$ and $\theta$ defined as above, we have
\begin{align}\label{spec:weight}
 D_j\geq\frac{K_0}{1+\theta(L_j-14)}
 \qquad\textnormal{for all }j\geq1.
\end{align}
\end{lemma}

\begin{proof}
We divide the proof into two cases.

\Needspace{5\baselineskip}
\noindent\textbf{Case I.} $1\leq j<M$.

Since $W_1=1$, we have $D_1\geq hS(1)T_1=K_0$. For $2\leq j<M$,
by the definition of $\theta$ we obtain
\begin{align*}
 \frac{K_0}{D_j}\leq\frac{T_1}{W_j T_j}
 \leq 1+\theta(L_j-14).
\end{align*}

\Needspace{5\baselineskip}
\noindent\textbf{Case II.} $j\geq M$.

By \textbf{Lemma~\ref{lem:spec-positive}}, we have
$S(j)\geq S(M)\geq W_M S(1)$. By \eqref{spec:tail} and the definition
of $T_M$, we obtain
\begin{align*}
 D_j&\geq W_MS(1)\frac{h(9/4-4H)}{2(j+5/2)^2}
 =hS(1)W_MT_M\,\frac{(M+5/2)^2}{(j+5/2)^2}.
\end{align*}
On the other hand, since $L_j-14>0$ for $j\geq M$, by dividing
the third inequality of \textbf{Lemma~\ref{lem:spec-poly}} by
$(L_j-14)(L_{j+1}-14)$, we have
\begin{align*}
 \frac{(j+7/2)^2}{L_{j+1}-14}\leq\frac{(j+5/2)^2}{L_j-14}
 \qquad\textnormal{for all }j\geq M.
\end{align*}
Since $j+7/2=(j+1)+5/2$, the right hand side is largest at $j=M$.
Consequently,
\begin{align*}
 \frac{K_0}{D_j(L_j-14)}
 &\leq \frac{T_1}{W_MT_M}
 \frac{(j+5/2)^2}{(M+5/2)^2(L_j-14)}\\
 &\leq \frac{T_1}{W_MT_M(L_M-14)}\leq\theta.
\end{align*}
Thus
$K_0/D_j\leq\theta(L_j-14)\leq1+\theta(L_j-14)$.
This is why we omit the subtraction of one in the last term defining
$\theta$. The proof is complete.
\end{proof}

\subsection{A lower bound for the constant term}\label{spec:zerodeg}

By \textbf{Lemma~\ref{lem:spec-ratio}}, since $P_0=h(h+5/2)$,
cancelling $h$ in $N_0/B_0^*$ gives
\begin{align*}
 F_0=\frac{-245/32+231h/16+7h^2}
 {(7/4+h)^2(7/2-h)(1-h)(5/2+h)}.
\end{align*}
Let $n=-245/32+231l/16+7l^2$. If $n\geq0$, we let $r=0$.
If $n<0$, we let
\begin{align*}
 g=\frac{n}{(7/4+l)^2(7/2-H)(1-H)(5/2+l)},\qquad
 d_0=\frac79\frac{(7/2+l)(1+l)}{(7/2-l)(1-l)}+\frac29,
\end{align*}
and define
\begin{align*}
 r=\max\left\{0,-\frac{g/T_1+1+Hg}{d_0}\right\}.
\end{align*}

\begin{lemma}\label{lem:spec-constant}
For $r$ defined as above, we have
\begin{align}\label{spec:constant}
 D_0\geq-rK_0 .
\end{align}
\end{lemma}

\begin{proof}
Since $h\geq l$, the numerator of $F_0$ is bounded below by $n$.
We consider the following two cases.

\Needspace{5\baselineskip}
\noindent\textbf{Case I.} $n\geq0$.

In this case $F_0\geq0$. By \eqref{spec:R} and
\textbf{Lemma~\ref{lem:spec-positive}} we have
$R_0=(1+hF_0)R_1\geq1$. Hence $D_0\geq0$, as desired.

\Needspace{5\baselineskip}
\noindent\textbf{Case II.} $n<0$.

Writing $F_0=N/B$, we have $N\geq n$ and
$B\geq B_{\min}:=(7/4+l)^2(7/2-H)(1-H)(5/2+l)>0$.
Since $n<0$, it follows that
\begin{align*}
 F_0=\frac{N}{B}\geq\frac{n}{B}\geq\frac{n}{B_{\min}}=g.
\end{align*}
This estimate holds even when $N$ changes sign on the cell.
On the other hand, by \eqref{eq:S} we have $S(0)=p_1(\gamma)$ and
$S(1)=(7p_3(\gamma)+2p_1(\gamma))/9$. Taking $j=0,1$ in the formula
for $p_{2j+1}(\gamma)$ in the proof of \textbf{Lemma~\ref{lem:spec-ratio}},
we obtain
\begin{align*}
 \frac{S(1)}{S(0)}
 =\frac79\frac{p_3(\gamma)}{p_1(\gamma)}+\frac29
 =\frac79\frac{(7/2+h)(1+h)}{(7/2-h)(1-h)}+\frac29\geq d_0.
\end{align*}
Here we have used the fact that both ratios of the linear factors
are increasing in $h$.

Furthermore, since $l\geq0$ and $H\leq1/2$,
\begin{align*}
 B_{\min}&\geq(7/4)^2\cdot3\cdot(1/2)\cdot(5/2)=735/64,\\
 0>g&\geq-\frac{245/32}{735/64}=-\frac23,\qquad
 1+hg\geq1+Hg\geq\frac23.
\end{align*}
Thus, multiplying the lower bounds for $1+hF_0$ and $R_1$, we obtain
\begin{align*}
 R_0=(1+hF_0)R_1\geq (1+hg)(1+hT_1).
\end{align*}
Expanding the right hand side and using $D_0=S(0)(R_0-1)$, we have
\begin{align*}
 D_0&\geq h S(0)T_1\left(\frac{g}{T_1}+1+hg\right)\\
    &\geq h S(0)T_1\left(\frac{g}{T_1}+1+Hg\right).
\end{align*}
Dividing by $K_0=hS(1)T_1>0$, we obtain
\begin{align*}
 \frac{D_0}{K_0}\geq \frac{S(0)}{S(1)}
 \left(\frac{g}{T_1}+1+Hg\right).
\end{align*}
We distinguish the following two subcases according to the sign of
the last factor.

\noindent\textbf{(a)} If $g/T_1+1+Hg\geq0$, then $D_0\geq0$ and
$r=0$.

\noindent\textbf{(b)} If $g/T_1+1+Hg=-a$ with $a>0$, then
multiplying $S(0)/S(1)\leq1/d_0$ by $-a$ reverses the inequality,
which implies that
\begin{align*}
 \frac{D_0}{K_0}\geq-a\frac{S(0)}{S(1)}\geq-\frac{a}{d_0}=-r.
\end{align*}
This proves \eqref{spec:constant}.
\end{proof}

\begin{remark}
If $r=0$, then by \textbf{Lemmas~\ref{lem:spec-positive}}
and \textbf{\ref{lem:spec-constant}} all the even eigenvalues of
$\mathcal D$ are nonnegative. In this case the program omits the
calculation of $\theta$ and returns zero as its second value.
We do not use \eqref{spec:weight} with $\theta=0$ in this case.
\end{remark}

\subsection{An estimate of the mean of the test function}\label{spec:mean}

In this subsection we assume that $r>0$. By the calculation in
\textbf{Subsection~\ref{spec:finite}}, $r=0$ for all $i>750$.
Hence $i\leq750$ and, by \textbf{Lemma~\ref{lem:spec-width}},
we have $b<A=A_*(2H)$. To estimate the mean of $G$, we need a
function supported on the caps whose gradient is square-integrable.
The characteristic function of the two caps has a jump at $|t|=A$.
We therefore take $\phi(\omega)=(|t|-A)_+$, where $t=\omega_7$,
and let
\begin{align*}
 v=\frac{\mathbb E\phi^2}{(\mathbb E\phi)^2}-1,\qquad
 d=\frac{\mathbb E|\nabla_S\phi|^2}{(\mathbb E\phi)^2},\qquad
 Y=\sum_{j\geq1}\frac{\|G_{2j}\|_2^2}{1+\theta(L_j-14)}.
\end{align*}
Since $A<1$, both caps have positive measure and $\mathbb E\phi>0$.
Here $v$ is the variance of $\phi$ divided by the square of its mean.
By the same normalization in $d$, both $v$ and $d$ remain unchanged
when we multiply $\phi$ by a positive constant.

\begin{lemma}\label{lem:spec-mean}
Under the assumptions of \textbf{Proposition~\ref{prop:spectral}},
if $r>0$, then $d\geq14v$ and
\begin{align*}
 |\mathbb E G|^2\leq Y[v+\theta(d-14v)].
\end{align*}
\end{lemma}

\begin{proof}
Since $b\leq A$, we have $\phi=0$ in $D$. On the other hand,
$G=0$ on $\mathbb S^6\setminus D$. By the evenness of $G$ and
$\phi$, we obtain
\begin{align*}
 0=\langle G,\phi\rangle
   =\mathbb E G\,\mathbb E\phi
    +\sum_{j\geq1}\langle G_{2j},\phi_{2j}\rangle .
\end{align*}
Since $\phi$ is Lipschitz, by Parseval's identity and the eigenvalues
of $-\Delta_S$ we have
\begin{align*}
 \sum_{j\geq1}\|\phi_{2j}\|_2^2
 &=\mathbb E\phi^2-(\mathbb E\phi)^2=v(\mathbb E\phi)^2,\\
 \sum_{j\geq1} L_j\|\phi_{2j}\|_2^2
 &=\mathbb E|\nabla_S\phi|^2=d(\mathbb E\phi)^2.
\end{align*}
Subtracting $14$ times the first equality from the second one yields
\begin{align*}
 (d-14v)(\mathbb E\phi)^2
 =\sum_{j\geq1}(L_j-14)\|\phi_{2j}\|_2^2\geq0.
\end{align*}
Here we have used $L_1=14$ and $L_j>14$ for all $j\geq2$.
This is where the evenness of $\phi$ is used. A degree one term,
if present, would have coefficient $6-14<0$.

Let $w_j=1+\theta(L_j-14)\geq1$ for all $j\geq1$. We choose
this weight since \eqref{spec:weight} gives $D_j\geq K_0/w_j$.
For any positive integer $N$, by applying the Cauchy--Schwarz
inequality first on the sphere and then to a finite sum, we obtain
\begin{align*}
 \left|\sum_{j=1}^N\langle G_{2j},\phi_{2j}\rangle\right|^2
 &\leq\left(\sum_{j=1}^N
   \frac{\|G_{2j}\|_2}{\sqrt{w_j}}\sqrt{w_j}\,\|\phi_{2j}\|_2\right)^2\\
 &\leq\left(\sum_{j=1}^N\frac{\|G_{2j}\|_2^2}{w_j}\right)
       \left(\sum_{j=1}^N w_j\|\phi_{2j}\|_2^2\right).
\end{align*}
Since $w_j\geq1$, the first factor increases to $Y\leq\|G\|_2^2$.
On the other hand, by the above equalities the second factor
increases to
\begin{align*}
 \sum_{j\geq1}w_j\|\phi_{2j}\|_2^2
 &=\sum_{j\geq1}\|\phi_{2j}\|_2^2
   +\theta\sum_{j\geq1}(L_j-14)\|\phi_{2j}\|_2^2\\
 &=[v+\theta(d-14v)](\mathbb E\phi)^2<\infty .
\end{align*}
Since the sum on the left hand side of the inequality before
squaring tends to $-\mathbb E G\,\mathbb E\phi$, letting
$N\longrightarrow\infty$ and dividing by $(\mathbb E\phi)^2>0$
gives the desired result.
\end{proof}

By \textbf{Lemma~\ref{lem:spec-mean}}, \eqref{spec:weight} and
\eqref{spec:constant}, we obtain
\begin{align}\label{spec:final}
 \begin{aligned}
 \langle G,\mathcal D G\rangle
 &=D_0|\mathbb E G|^2+\sum_{j\geq1}D_j\|G_{2j}\|_2^2\\
 &\geq K_0(Y-r|\mathbb E G|^2)\\
 &\geq K_0Y\big[1-r\{v+\theta(d-14v)\}\big].
 \end{aligned}
\end{align}
Consequently, in order to prove \textbf{Proposition~\ref{prop:spectral}}
in the case $r>0$, it suffices to show that
\begin{align}\label{spec:support}
 r[v+\theta(d-14v)]<1.
\end{align}

We now calculate $v$ and $d$. For $k=0,1,2$ let
\begin{align*}
 M_k&=\frac{15}{8}\int_A^1 t^k(1-t^2)^2\,dt\\
 &=\frac{15}{8}\left(\frac{1-A^{k+1}}{k+1}
 -2\frac{1-A^{k+3}}{k+3}+\frac{1-A^{k+5}}{k+5}\right).
\end{align*}
In particular,
\begin{align*}
 M_0&=1-\frac{15}8 A+\frac54 A^3-\frac38 A^5,\\
 M_1&=\frac{15}{8}
       \left(\frac{1-A^2}{2}-\frac{1-A^4}{2}+\frac{1-A^6}{6}\right)
      =\frac5{16}(1-A^2)^3,\\
 M_2&=\frac17-\frac58 A^3+\frac34 A^5-\frac{15}{56}A^7 .
\end{align*}
Since $\phi=|t|-A$ for $|t|>A$ and vanishes elsewhere, by expanding
$(t-A)^2=t^2-2At+A^2$ on $[A,1]$ we have
\begin{align*}
 \mathbb E\phi&=M_1-AM_0
 =\frac{5-16A+15A^2-5A^4+A^6}{16}
 =\frac{(1-A)^4(A^2+4A+5)}{16},\\
 \mathbb E\phi^2&=M_2-2AM_1+A^2M_0
 =\frac{(1-A)^5(A^2+5A+8)}{56}.
\end{align*}
Furthermore, $\phi'(t)=1$ for $t>A$ and $\phi'(t)=-1$ for $t<-A$,
while $\phi'(t)=0$ for $|t|<A$. Since $|\nabla_S t|^2=1-t^2$,
we obtain
\begin{align*}
 \mathbb E|\nabla_S\phi|^2
 &=\frac{15}8\int_A^1(1-t^2)^3\dd t=M_0-M_2 .
\end{align*}
The factor $15/8$ accounts for both caps. Thus all the terms in
\eqref{spec:support} are rational when $l$ and $H$ are rational,
since
\begin{align*}
 v=\frac{M_2-2AM_1+A^2M_0}{(M_1-AM_0)^2}-1,\qquad
 d=\frac{M_0-M_2}{(M_1-AM_0)^2}.
\end{align*}

\subsection{Verification of the inequalities}\label{spec:finite}

In this subsection we verify the inequalities used in the preceding
subsections. By the recurrence relations in
\textbf{Lemma~\ref{lem:spec-ratio}}, all the quantities needed for
this verification can be calculated by rational arithmetic.

\begin{lemma}\label{lem:spec-finite}
On each of the cells in \eqref{spec:cells} we have $f_j^->0$ for
all $1\leq j<20$. Furthermore,
$r=0$ for all $i>750$. For $1\leq i\leq750$, we have
\begin{align*}
 \mathcal T(A_*(2H),H)<-\frac1{100}.
\end{align*}
If $r>0$, we also have
\begin{align*}
 0\leq r[v+\theta(d-14v)]<\frac{915}{1000}.
\end{align*}
\end{lemma}

\begin{proof}
We give the details of the calculation in
\textbf{Appendix~\ref{app:code}}. We proceed as follows.

\begin{enumerate}[(a)]
\item By the recurrence relation preceding
\textbf{Lemma~\ref{lem:spec-zonal}}, we calculate $C_n$ for
$0\leq n\leq24$ and retain the polynomials of even degree.

\item For each $i$ we first calculate $T_{20}$ and then successively
$T_{19},\ldots,T_1$, verifying $f_j^->0$ at each step. We calculate
$r$ by the formulas in \textbf{Subsection~\ref{spec:zerodeg}}.
If $r>0$, we calculate
$W_1,\ldots,W_{20}$ and the maximum defining $\theta$.

\item For $i>750$ we obtain $r=0$. For $1\leq i\leq750$ we take
$A=A_*(2H)$ in \eqref{spec:trial} and verify
\begin{align*}
 a_0>0,\qquad E-\sum_{j=1}^{12}L_j a_j\geq0,
 \qquad\mathcal T(A,H)<-1/100.
\end{align*}

\item For $1\leq i\leq750$ we calculate $v$ and $d$ with $A=A_*(2H)$
and verify $v>0$ and $d\geq14v$. If $r>0$, we calculate the left
hand side of \eqref{spec:support}. If $r=0$, we record zero.
For all $1000$ cells we obtain values in $[0,915/1000)$.
\end{enumerate}

We list the largest values obtained in the last two steps in the
following table. For each exact maximum $m$, the last column gives
$q/10^{12}$, where $q$ is the integer satisfying
$q-1<10^{12}m\leq q$. Hence the last column gives an upper bound
also when $m<0$.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Quantity & Cell $i$ & Upper bound\\
\midrule
$\mathcal T(A_*(2H),H)$ & $121$ & $-0.010792124581$\\
Left side of \eqref{spec:support}, or zero & $306$ & $0.914264210010$\\
\bottomrule
\end{tabular}
\end{center}
This proves the asserted inequalities.
\end{proof}

\begin{example}\label{spec:example}
We give the calculation for $i=306$, where the maximum in the last
row of the table is attained. By \eqref{spec:cells} and \eqref{spec:opening},
we have
\begin{align*}
 l&=\frac{305}{2000},\qquad H=\frac{306}{2000},\\
 A&=0.31+0.185(0.306)+0.065(0.306)^2=0.37269634 .
\end{align*}
Hence we use the same test function for all $0.305\leq s\leq0.306$.
In the following calculation the finite decimals in the inequalities
are lower and upper bounds for the exact fractions.

\noindent\textbf{(a)} We first estimate the width of the belt.
By \eqref{spec:B} we have $B_1(H)=3653/3347$. Substituting
$A$ into the formulas for the projections and $E$, we obtain
\begin{align*}
 0.31059076&<a_0<0.31059077,&
 0.13613429&<a_1<0.13613430,\\
 11.32964166&<E<11.32964167,&
 4.12991575&<B_{12}(H)<4.12991576.
\end{align*}
Since $L_{12}=24\cdot29=696$, the two contributions in the
brackets in \eqref{spec:trial} satisfy
\begin{align*}
 0.28614373&<\sum_{j=1}^{12} B_j(H)a_j<0.28614374,\\
 0.01914268&<\frac{B_{12}(H)}{696}
 \left(E-\sum_{j=1}^{12}L_ja_j\right)<0.01914269.
\end{align*}
In particular, by using the lower bound for $a_0$ in the denominator
of the upper estimate, we have
\begin{align*}
 -0.01709
 &<-1+\frac{0.28614373+0.01914268}{0.31059077}
 <\mathcal T(A,H)\\
 &<-1+\frac{0.28614374+0.01914269}{0.31059076}
 <-0.01707.
\end{align*}
Consequently $b<A$.

\noindent\textbf{(b)} We next calculate the two weights $r$ and
$\theta$.
By the definition of $T_j$, we have
\begin{align*}
 T_{20}&=\frac{2.25-4(0.153)}{2(22.5)^2}
        =\frac{1.638}{1012.5},\\
 T_{19}&=f_{19}^-+(1+0.1525 f_{19}^-)T_{20}.
\end{align*}
Since $0.00018323<f_{19}^-<0.00018324$, we obtain
$0.00180105<T_{19}<0.00180107$. Continuing in this way to $j=1$,
we obtain $0.14734<T_1<0.14735$. On the other hand,
$-0.19443<g<-0.19442$ and $1.37627<d_0<1.37628$.
Using the exact fractions in the definitions of $r$ and $\theta$,
we have
\begin{align*}
 0.25380<r<0.25381,\qquad 0.02562<\theta<0.02563 .
\end{align*}
In fact, $L_2=36$, and the values at $j=2$ satisfy
\begin{align*}
 0.07467350&<T_2<0.07467351,\qquad
 1.26188854<W_2<1.26188855,\\
 0.02562003&<\frac{T_1/(W_2T_2)-1}{36-14}<0.02562004 .
\end{align*}
All the other candidates in the definition of $\theta$ are less
than $0.02366$. Thus the maximum is attained at $j=2$.

\noindent\textbf{(c)} Finally, by the formulas for the three
integrals $M_k$ we obtain
\begin{align*}
 0.064162959&<M_1-AM_0<0.064162960,\\
 0.017350205&<M_2-2AM_1+A^2M_0<0.017350206,\\
 0.247581032&<M_0-M_2<0.247581033 .
\end{align*}
Dividing the last two quantities by $(M_1-AM_0)^2$ and subtracting
one in the formula for $v$, we have
$3.21440<v<3.21441$ and $60.137<d<60.138$. Substituting the
lower bound for $v$ in $-14v$ and the upper bounds in the other
terms, we obtain
\begin{align*}
 r[v+\theta(d-14v)]
 &<0.25381\big[3.21441+0.02563(60.138-14\cdot3.21440)\big]\\
 &<0.91432<1 .
\end{align*}
By keeping the exact fractions until the last step, we obtain the
more precise upper bound in the table.
\end{example}

\begin{proof}[Proof of \textbf{Proposition~\ref{prop:spectral}}]
For each fixed $s\in(0,1)$, let $i$ be an index for which
$h=s/2$ satisfies~\eqref{spec:cells}. It follows from
\textbf{Lemma~\ref{lem:spec-positive}} that $D_j>0$ for all $j\geq1$.
We consider the following two cases.

\Needspace{5\baselineskip}
\noindent\textbf{Case I.} $r=0$.

By \eqref{spec:constant}, we have $D_0\geq0$. Hence
\begin{align*}
 \langle G,\mathcal D G\rangle
 = D_0|\mathbb E G|^2+\sum_{j\geq1}D_j\|G_{2j}\|_2^2\geq0.
\end{align*}

\Needspace{5\baselineskip}
\noindent\textbf{Case II.} $r>0$.

By \textbf{Lemma~\ref{lem:spec-finite}}, we have $i\leq750$.
By \textbf{Lemma~\ref{lem:spec-width}}, $b<A$.
Thus we can apply \textbf{Lemma~\ref{lem:spec-mean}}. Combining
\eqref{spec:final} with the last inequality of
\textbf{Lemma~\ref{lem:spec-finite}}, we obtain
\begin{align*}
 \langle G,\mathcal D G\rangle
  \geq K_0Y(1-0.915)=0.085\,K_0Y\geq0 .
\end{align*}
Here $0.085$ is a lower bound for the factor multiplying $K_0Y$
in this case. We do not need a uniform positive lower bound for
the individual $D_j$.

Since all our estimates hold on the closed cells, the argument
also applies at their common endpoints. Returning to the original
surface measure multiplies the quadratic form by $|\mathbb S^6|>0$.
This completes the proof.
\end{proof}

\subsection{The limiting opening}\label{spec:limit}

We now use the same multipliers to determine the limiting opening.
Let $m(b)=\mu(D_b)$. By the density calculated in
\textbf{Subsection~\ref{spec:test}}, for all $0\leq b\leq1$ we have
\begin{align*}
 m(b)=\frac{15}{8}\int_0^b(1-t^2)^2\dd t
 =\frac{15}{8}\left(b-\frac{2b^3}3+\frac{b^5}5\right)
 =\frac{15b-10b^3+3b^5}{8}.
\end{align*}
Here and below we set $D_b=\{|\omega_7|<b\}$ also for $b=0,1$.
In particular, $m(0)=0$, $m(1)=1$ and
$m'(b)=15(1-b^2)^2/8>0$ for $0<b<1$.

\Needspace{8\baselineskip}
\begin{corollary}\label{cor:opening}
For the openings chosen in \textbf{Proposition~\ref{prop:opening}},
$m(b_s)\geq(7+s)/14$ and $\lim_{s\downarrow0}m(b_s)=1/2$.
Consequently, $b_s\to b_0\in(0,29/100)$, where
$15b_0-10b_0^3+3b_0^5=4$.
\end{corollary}

\begin{proof}
We first fix $s$ and test the equation for the profile on $D_{b_s}$.
We then fix a test function and let $s\longrightarrow0^+$.
In this way we need no convergence of the profiles as $s$ varies.

\Needspace{5\baselineskip}
\noindent\textbf{Claim I.} We have $m(b_s)\geq(7+s)/14$ for all
$0<s<1$.

Let $U=u|_{\Sph^6}$ and $f_\epsilon=(U-\epsilon)_+$ for $\epsilon>0$.
Since $U$ is continuous and vanishes off $D_{b_s}$, the set
$\{U\geq\epsilon\}$ is a compact subset of $D_{b_s}$. By the
smoothness of $U$ in that belt, $f_\epsilon$ is Lipschitz continuous
and has compact support in $D_{b_s}$. Furthermore, $f_\epsilon$
is even since $-I\in\mathcal G$.

Although $U$ need not be Lipschitz across the boundary, by the same
symmetrization as in \textbf{Lemma~\ref{lem:spec-ground}} we obtain
\begin{align*}
 0=\langle f_\epsilon,P_sU\rangle
 &=p_0(s)\mathbb E(f_\epsilon U)
 +\frac{1}{2|\Sph^6|}\iint_{(\Sph^6)^2}
 Df_\epsilon\,DU\,J_s(\omega,\sigma)\dd\omega\dd\sigma ,
\end{align*}
where in this proof $Dv=v(\omega)-v(\sigma)$ denotes the
difference of the two values. Indeed, near the support of
$f_\epsilon$ both differences are bounded by $C_\epsilon|\omega-\sigma|$.
If one point is outside a fixed neighborhood of the support and
the integrand is nonzero, the two points are separated by a positive
distance.

Since $x\mapsto(x-\epsilon)_+$ is nondecreasing and $1$-Lipschitz,
we have $Df_\epsilon\,DU\geq0$ and $|Df_\epsilon|\leq|DU|$. Thus
\begin{align*}
 (Df_\epsilon)^2-Df_\epsilon\,DU
 =|Df_\epsilon|\big(|Df_\epsilon|-|DU|\big)\leq0 .
\end{align*}
On the other hand, $f_\epsilon-U=-\epsilon$ wherever $f_\epsilon>0$.
Subtracting the above identity from the quadratic form of
$f_\epsilon$ and using $J_s>0$, we obtain
\begin{align*}
 \langle f_\epsilon,P_s f_\epsilon\rangle
 &=\langle f_\epsilon,P_s f_\epsilon\rangle
  -\langle f_\epsilon,P_sU\rangle\\
 &\leq p_0(s)\mathbb E[f_\epsilon(f_\epsilon-U)]
 =|p_0(s)|\,\epsilon\mathbb E f_\epsilon .
\end{align*}
Since every extra factor in \eqref{spec:B} is greater than one,
$B_j(h)\geq B_1(h)=(7+s)/(7-s)$ for all $j\geq1$. Hence by
\textbf{Lemma~\ref{lem:positive}} and Parseval's identity we have
\begin{align*}
 \epsilon\mathbb E f_\epsilon
 &\geq\frac{\langle f_\epsilon,P_s f_\epsilon\rangle}{|p_0(s)|}
 =-(\mathbb E f_\epsilon)^2
   +\sum_{j\geq1} B_j(h)\|(f_\epsilon)_{2j}\|_2^2\\
 &\geq-(\mathbb E f_\epsilon)^2
  +B_1(h)\big[\mathbb E f_\epsilon^2-(\mathbb E f_\epsilon)^2\big].
\end{align*}
Since $0\leq U-f_\epsilon\leq\epsilon$, both $f_\epsilon$ and
$f_\epsilon^2$ converge uniformly to $U$ and $U^2$, respectively.
Letting $\epsilon\downarrow0$ in the two outer expressions yields
$B_1(h)\mathbb E U^2\leq(1+B_1(h))(\mathbb E U)^2$. Furthermore,
since $U=0$ off $D_{b_s}$, by the Cauchy--Schwarz inequality we have
\begin{align*}
 (\mathbb E U)^2=\langle U,\ind_{D_{b_s}}\rangle^2
 \leq\mathbb E U^2\,\mathbb E\ind_{D_{b_s}}^2=m(b_s)\mathbb E U^2 .
\end{align*}
Since $\mathbb E U^2>0$, we obtain
\begin{align*}
 m(b_s)\geq\frac{(\mathbb E U)^2}{\mathbb E U^2}
 \geq\frac{B_1(h)}{1+B_1(h)}
 =\frac{7+s}{(7-s)+(7+s)}=\frac{7+s}{14}.
\end{align*}
This proves \textbf{Claim I}.

\Needspace{5\baselineskip}
\noindent\textbf{Claim II.} If $s_k\longrightarrow0^+$ and
$b_{s_k}\longrightarrow b\in[0,1]$, then $m(b)=1/2$.

By \textbf{Claim I} and the continuity of $m$, we have $m(b)\geq1/2$.
In particular, $b>0$. To prove the reverse inequality, let $f$ be
a nonzero even smooth function compactly supported in $D_b$. Since
$\max_{\operatorname{supp}f}|\omega_7|<b$, for all sufficiently
large $k$ we have
\begin{align*}
 \max_{\operatorname{supp}f}|\omega_7|< b_{s_k},
\end{align*}
which implies that $\operatorname{supp} f$ is a compact subset
of $D_{b_{s_k}}$. By \textbf{Lemma~\ref{lem:spec-ground}} and
\eqref{spec:B}, we obtain
\begin{align*}
 0\leq-(\mathbb E f)^2+\sum_{j\geq1} B_j(s_k/2)\|f_{2j}\|_2^2.
\end{align*}
For each fixed $j\geq1$ the products in \eqref{spec:B} converge to
one as $k\longrightarrow\infty$. In order to pass to the limit in
the series, we use the upper bound at $h=1/2$. Indeed, the factors
in each of the two products cancel successively, giving
\begin{align*}
 \prod_{m=1}^j\frac{m+3}{m+2}
 &=\frac{4\cdot5\cdots(j+3)}{3\cdot4\cdots(j+2)}
 =\frac{j+3}{3},\\
 \prod_{m=1}^{j-1}\frac{m+1/2}{m-1/2}
 &=\frac{j-1/2}{1/2}=2j-1 .
\end{align*}
The second equality holds also for $j=1$ by the empty product
convention. Since $3L_j-(j+3)(2j-1)=10j^2+25j+3>0$, we have
\begin{align*}
 0<B_j(s_k/2)\leq B_j(1/2)
 =\frac{(j+3)(2j-1)}3\leq L_j .
\end{align*}
Since $\sum_{j\geq1}L_j\|f_{2j}\|_2^2=\|\nabla_S f\|_2^2<\infty$,
by the dominated convergence theorem and Parseval's identity we obtain
\begin{align*}
 0&\leq-(\mathbb E f)^2+\sum_{j\geq1}\|f_{2j}\|_2^2
  =\mathbb E f^2-2(\mathbb E f)^2 .
\end{align*}

We now approximate the characteristic function of $D_b$ from inside.
Let $\eta$ be smooth, $0\leq\eta\leq1$, $\eta=0$ on $(-\infty,1]$
and $\eta=1$ on $[2,\infty)$. For $n>2/b^2$, let
$f^{(n)}(\omega)=\eta(n(b^2-\omega_7^2))$. Then
\begin{align*}
 \ind_{\{\omega_7^2\leq b^2-2/n\}}
 \leq f^{(n)}\leq\ind_{\{\omega_7^2\leq b^2-1/n\}} .
\end{align*}
In particular, each $f^{(n)}$ is smooth, even and compactly
supported in $D_b$. Since $f^{(n)}$ and $(f^{(n)})^2$ both
converge pointwise to $\ind_{D_b}$, by dominated convergence we
obtain
\begin{align*}
 2m(b)^2
 =\lim_{n\longrightarrow\infty}2(\mathbb E f^{(n)})^2
 \leq\lim_{n\longrightarrow\infty}\mathbb E[(f^{(n)})^2]=m(b).
\end{align*}
Since $m(b)\geq1/2$, we must have $m(b)=1/2$. This proves
\textbf{Claim II}.

Finally, since $m$ is strictly increasing, there is a unique
$b_0\in(0,1)$ such that $m(b_0)=1/2$. By the formula for $m$,
\begin{align*}
 15b_0-10b_0^3+3b_0^5=4,\qquad
 8m(29/100)=4.1122633447>4,
\end{align*}
which implies that $b_0<29/100$. If $b_s$ did not tend to $b_0$,
there would exist $\epsilon_0>0$ and $s_k\longrightarrow0^+$ with
$|b_{s_k}-b_0|\geq\epsilon_0$. By the compactness of $[0,1]$,
a subsequence would converge to some $b$ with $|b-b_0|\geq\epsilon_0$,
contrary to \textbf{Claim II}. This proves \eqref{eq:limit-intro}
and hence $\displaystyle\lim_{s\longrightarrow0^+}m(b_s)=1/2$.
\end{proof}

\Needspace{0.94\textheight}
\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\begin{proof}[Proof of \textbf{Theorem~\ref{thm:main}}]
Let $0<s<1$ be fixed. By \textbf{Proposition~\ref{prop:opening}},
we can choose $b_s\in(0,1)$ such that $C_{b_s}$ admits a normalized
profile for every $\Lambda>0$. For any given $\Lambda>0$, let $u$
be such a profile.

\noindent\textbf{Proof of (I) and (II).} By
\textbf{Definition~\ref{def:profile}}, we have $\{u>0\}=C_{b_s}$,
$(-\Delta)^su=0$ in $C_{b_s}$ and $u=0$ on its complement.
Since $u/\delta^s$ extends smoothly up to each of the two sheets
away from the origin with boundary value $q$, we obtain
\begin{align*}
 \lim_{C_{b_s}\ni x\longrightarrow x_0}\frac{u(x)}{\delta(x)^s}
 =q=\frac{\Lambda}{\Gamma(1+s)}
 \qquad\textnormal{for all }x_0\in\partial C_{b_s}\setminus\{0\}.
\end{align*}
Thus $u$ solves~\eqref{eq:problem}. Its homogeneity, symmetry and
regularity follow from the same definition. Furthermore, we have
\begin{align*}
 e_1,-e_1\in C_{b_s},\qquad
 \frac{e_1+(-e_1)}{2}=0\notin C_{b_s},
\end{align*}
which implies that $C_{b_s}$ is not convex. Since every half-space
is convex, $u$ is nonflat. This proves (I) and (II).

\noindent\textbf{Proof of (III).} By \textbf{Proposition~\ref{prop:spectral}},
for every real-valued even Lipschitz function $f$ with compact support
in $D_{b_s}$, we have $\langle f,\mathcal D f\rangle\geq0$. This is
precisely the assumption \eqref{eq:target} of
\textbf{Proposition~\ref{prop:reduction}}. Applying that proposition
to the normalized profile $u$, we obtain
\begin{align*}
 F_\Psi'(0)=0,\qquad F_\Psi''(0)\geq0
 \qquad\textnormal{for all }\Psi\in C_c^\infty(\R^7;\R^7).
\end{align*}
In particular, the support of $\Psi$ may contain the origin.
This completes the proof.
\end{proof}

\appendix
\begingroup
\renewcommand{\baselinestretch}{1.15}\small
\section{Verification of the inequalities in Subsection~\ref{spec:finite}}\label{app:code}

In this appendix we give the details of the rational computations
in the proof of \textbf{Lemma~\ref{lem:spec-finite}}. We first
indicate the quantities calculated by each of the following functions.
Each bound holds for all $l\leq h\leq H$ in \eqref{spec:cells}.
\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}lp{0.63\linewidth}@{}}
\toprule
Function & Mathematical task\\
\midrule
\texttt{gegenbauer} &
Keep the coefficients of $1,t^2,\ldots,t^{2j}$ in
$C_{2j}^{5/2}$ and its squared norm.\\
\texttt{comparison\_weights} &
Compute $T_j$ backwards, find the constant-mode bound $r$,
then compute $W_j$ forwards if $r>0$ to obtain $\theta$.\\
\texttt{trial\_bound} &
Subtract $L_j a_j$ from the remaining gradient energy at each
step and use \eqref{spec:trial} for the tail.\\
\texttt{cap\_moments} &
Evaluate $M_0,M_1,M_2$ and return $v,d$ for
\eqref{spec:support}.\\
\texttt{upper\_decimal} &
Round the largest exact bound up for display.\\
\bottomrule
\end{tabular}
\end{center}

In \textbf{Example~\ref{spec:example}} we considered the cell on
which the largest value of the support comparison is attained.
Let us now consider the corresponding cell for the trial function
in \eqref{spec:trial}, that is, $i=121$. We have
\begin{align*}
 l=\frac{120}{2000},\qquad H=\frac{121}{2000},\qquad
 A=A_*(2H)=\frac{66667333}{200000000}.
\end{align*}
We use this same $A$ for all $0.120\leq s\leq0.121$.
Define $U_0=0$, $E_0=E$ and
\begin{align*}
 U_j=U_{j-1}+B_j(H)a_j,\qquad E_j=E_{j-1}-L_j a_j
 \qquad\textnormal{for all }1\leq j\leq12.
\end{align*}
Since $E=\sum_{k\geq1}L_ka_k$, by induction we have
\begin{align*}
 U_j=\sum_{k=1}^j B_k(H)a_k,\qquad
 E_j=\sum_{k>j}L_k a_k,\qquad
 \mathcal T(A,H)=-1+\frac{U_{12}+B_{12}(H)E_{12}/696}{a_0}.
\end{align*}
In particular, after the $j$-th step of \texttt{trial\_bound} the
variables \texttt{ratio}, \texttt{energy} and \texttt{remaining}
are $B_j(H)$, $-a_0+U_j$ and $E_j$, respectively.

For instance, taking $j=1$ in \eqref{spec:B} and using the formula
for $a_1$ in \textbf{Subsection~\ref{spec:projections}}, we have
\begin{align*}
 B_1(H)&=\frac{7/2+121/2000}{7/2-121/2000}=\frac{7121}{6879},
 & L_1&=2\cdot7=14,\\
 U_1&=\frac{7121}{6879}\cdot
 \frac{3}{100}\big[35A^2(I_2-I_8)-5(I_0-I_6)\big]^2,
 & E_1&=E-14a_1 .
\end{align*}
To pass to the second row, we use
\begin{align*}
 B_2(H)&=B_1(H)\frac{9121}{8879}\frac{2121}{1879},&
 U_2&=U_1+B_2(H)a_2,& E_2&=E_1-36a_2.
\end{align*}
Continuing in this way, we obtain the following table. Each entry
$x$ in the last four columns represents the interval
$(x-10^{-9},x]$. In computing the next row we always use the exact
fractions.

\begin{center}
\renewcommand{\arraystretch}{1.10}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$j$ & $a_j$ & $B_j(H)$ & $U_j$ & $E_j$\\
\midrule
1 & 0.125496187 & 1.035179532 & 0.129911085 & 11.943275013\\
2 & 0.056290256 & 1.200350188 & 0.197479103 & 9.916825831\\
3 & 0.015274288 & 1.303603937 & 0.217390725 & 8.908722829\\
4 & 0.000753569 & 1.382768174 & 0.218432735 & 8.830351697\\
5 & 0.001478771 & 1.448420139 & 0.220574617 & 8.608536069\\
6 & 0.004770340 & 1.505176428 & 0.227754819 & 7.635386812\\
7 & 0.004610812 & 1.555527138 & 0.234927062 & 6.408910828\\
8 & 0.002036043 & 1.600993806 & 0.238186753 & 5.724800630\\
9 & 0.000193395 & 1.642585771 & 0.238504420 & 5.644735439\\
10 & 0.000183948 & 1.681012705 & 0.238813637 & 5.552761886\\
11 & 0.000856326 & 1.716795691 & 0.240283773 & 5.044104527\\
12 & 0.000948488 & 1.750330400 & 0.241943939 & 4.383957487\\
\bottomrule
\end{tabular}
\end{center}

Since $a_0=(I_0-I_6)^2>0.255728758$, by the last row we have
\begin{align*}
 \frac{B_{12}(H)E_{12}}{696}
 &\leq\frac{1.750330400\cdot4.383957487}{696}<0.011024963,\\
 \mathcal T(A,H)
 &<-1+\frac{0.241943939+0.011024963}{0.255728758}
 <-0.01079<-\frac1{100}.
\end{align*}
This proves the desired inequality on the entire cell.

In the program, \texttt{low}, \texttt{high} and the local variable
\texttt{c} in \texttt{comparison\_weights} denote $l$, $H$ and $\theta$,
respectively. The function \texttt{check} raises an error if any
of the inequalities fails. All the comparisons are made before
conversion to decimals. Indeed, for $m=p/q$ with $q>0$,
$-\lfloor-10^kp/q\rfloor=\lceil10^km\rceil$, which gives an upper
bound after division by $10^k$ even when $m<0$.

\endgroup
\clearpage
\noindent\textbf{The program for the proof of Lemma~\ref{lem:spec-finite}.}
Save the following program as \texttt{axial\_certificate.py}
and run \verb|python3 axial_certificate.py| with Python~3.8 or
later. Only the standard library is needed.

\smallskip
\begingroup
\renewcommand{\baselinestretch}{1}
\setlength{\parskip}{0pt}
\fontsize{10}{12.3}\selectfont
\begin{verbatim}
#!/usr/bin/env python3
"""Exact arithmetic for the seven-dimensional angular comparison.

Use Python 3.8 or later. Only the standard library is needed.
Each cell covers a closed interval for h=s/2. All operations use
integers or fractions until the final upward rounding for display.

Index j means degree 2j. The program checks the trial bound for s<=3/4
and the estimate r*(v+c*(d-14*v))<1 whenever r>0, where c denotes theta.
For s>3/4 it verifies r=0, so no restriction on the support is needed.
"""

from fractions import Fraction as Q
from math import comb

CELLS = 1000
N = 12                  # highest retained trial degree is 2N
M = 20                  # first index controlled by the infinite tail
A5, A7 = Q(5, 2), Q(7, 2)
B7, B9 = Q(7, 4), Q(9, 4)


def check(condition, message):
    """Retain all checks even under python -O."""
    if not condition:
        raise ArithmeticError(message)


def L(j):
    return 2*j*(2*j+5)


def P(j, h):
    return j*(j+A5) + h*(h+A5)


def numerator(j, high, low):
    """Numerator of F_j. Unequal inputs give a lower bound on [low,high]."""
    return ((B9-4*high)*j**3 + (Q(189, 16)-21*high)*j**2
            + (Q(441, 32)-Q(231, 8)*high + Q(33, 4)*low**2 + 4*low**3)*j
            - Q(245, 32)*high + Q(231, 16)*low**2 + 7*low**3)


def denominator(j, high, low):
    """Positive denominator of F_j for j>=1, bounded from above."""
    return (j+B7+high)**2 * (j+A7-low) * (j+1-low) * P(j, high)


def gegenbauer():
    """Coefficients of C_{2j}^{5/2} and their squared probability norms."""
    current, previous = [Q(1)], [Q(0)]
    basis = [(current, Q(1))]
    for degree in range(1, 2*N+1):
        new = [Q(0)]*(degree+1)
        for i, u in enumerate(current):
            new[i+1] += Q(2*degree+3, degree)*u
        for i, u in enumerate(previous):
            new[i] -= Q(degree+3, degree)*u
        previous, current = current, new
        if degree % 2 == 0:
            check(not any(current[1::2]), "parity of Gegenbauer polynomial")
            norm = Q(5*comb(degree+4, 4), 2*degree+5)
            basis.append((current[::2], norm))
    return basis


def aperture(s):
    return Q(31, 100) + Q(37, 200)*s + Q(13, 200)*s*s


def trial_bound(a, high, basis):
    """Bound the trial form divided by |p_0(s)| times the squared trial mean.

    The trial is f=(1-(t/a)^6)_+. On [0,1], t=|xi_7| has probability
    density (15/8)(1-t^2)^2. Integrate each polynomial term exactly.
    """
    check(0 < a < 1 and 0 < high <= Q(3, 8), "trial domain")
    def moment(k):
        # Integral of (t/a)^k over [0,a] with this density.
        return Q(15, 8)*a*(Q(1, k+1) - 2*a*a/(k+3) + a**4/(k+5))

    moments = [a**k*(moment(k)-moment(k+6)) for k in range(0, 2*N+1, 2)]
    mean2 = moments[0]**2
    # Integral of (1-t^2) |f'(t)|^2, before removing the retained modes.
    remaining = 36*Q(15, 8)/a*(Q(1, 11)-3*a*a/13+3*a**4/15-a**6/17)
    energy = -mean2
    ratio = Q(1)
    for j in range(1, N+1):
        coeff, norm = basis[j]
        projection2 = sum(u*v for u, v in zip(coeff, moments))**2/norm
        # p_{2j}(s)/|p_0(s)| is increasing in h for j>=1. At j=1 the
        # two factors h cancel, giving the continuous value at h=0 too.
        ratio *= (j+A5+high)/(j+A5-high)
        if j > 1:
            ratio *= (j-1+high)/(j-1-high)
        energy += projection2*ratio
        remaining -= L(j)*projection2
    check(remaining >= 0 and mean2 > 0, "invalid trial projection")
    return (energy + remaining*ratio/L(N))/mean2


def cap_moments(a):
    """Variance and gradient energy of (|t|-a)_+ divided by its mean squared."""
    def moment(k):
        return Q(15, 8)*((1-a**(k+1))/(k+1) - 2*(1-a**(k+3))/(k+3)
                        + (1-a**(k+5))/(k+5))

    m0, m1, m2 = (moment(k) for k in range(3))
    mean2 = (m1-a*m0)**2
    v = (m2-2*a*m1+a*a*m0)/mean2 - 1
    d = (m0-m2)/mean2
    check(v > 0 and d >= 14*v, "invalid cap moments")
    return v, d


def comparison_weights(low, high):
    """Return the deficit r and a comparison weight c for the cell.

    If r=0 the second output is unused. T[j] bounds (R(j)-1)/h
    from below, and K=h*S(1)*T[1] is the comparison scale.
    """
    check(0 <= low < high <= Q(1, 2), "invalid interval")
    T = [Q(0)]*(M+1)
    # R(infinity)=1 by the gamma ratio asymptotic. The product for R(j)
    # dominates 1+h sum_{k>=j} F_k. Integrate the decreasing lower bound
    # (9/4-4h)/(x+5/2)^3 from j to infinity for j>=M.
    T[M] = (B9-4*high)/(2*(M+A5)**2)
    for j in range(M-1, 0, -1):
        f = numerator(j, high, low)/denominator(j, high, low)
        check(f > 0, "nonpositive F_j bound")
        T[j] = f + (1+low*f)*T[j+1]

    # At j=0 first cancel h from num and den. A negative numerator is
    # bounded from below by using the smallest possible denominator.
    g = -Q(245, 32)+Q(231, 16)*low+7*low**2
    if g >= 0:
        return Q(0), Q(0)
    g /= (B7+low)**2*(A7-high)*(1-high)*(A5+low)
    scale = Q(7, 9)*(A7+low)*(1+low)/((A7-low)*(1-low)) + Q(2, 9)
    # scale <= S(1)/S(0). R(0) >= (1+h*g)(1+h*T[1]).
    r = max(Q(0), -(g/T[1]+1+high*g)/scale)
    if not r:
        return Q(0), Q(0)

    W, c = Q(1), Q(0)
    for j in range(1, M):
        # Enclose S(j+1)/S(j) factor by factor from below.
        W *= ((j+A5+low)*(j+low)*P(j+1, low)
              / ((j+A7-low)*(j+1-low)*P(j, high)))
        k = j+1
        # For k>=M use monotonicity of S(k) and of (k+5/2)^2/(L(k)-14).
        # This explains why we omit the subtraction of 1 at k=M.
        inverse = T[1]/(W*T[k])
        c = max(c, (inverse-1 if k < M else inverse)/(L(k)-14))
    return r, c


def upper_decimal(value, places=12):
    """Smallest multiple of 10^(-places) greater than or equal to value."""
    scale = 10**places
    rounded = -((-value.numerator*scale)//value.denominator)
    whole, decimal = divmod(abs(rounded), scale)
    return ("-" if rounded < 0 else "") + f"{whole}.{decimal:0{places}d}"


def main():
    basis = gegenbauer()
    check(CELLS == 1000 and N == 12 and M == 20, "wrong proof parameters")
    trials, comparisons = [], []
    for i in range(1, CELLS+1):
        low, high = Q(i-1, 2*CELLS), Q(i, 2*CELLS)
        r, c = comparison_weights(low, high)
        if 4*i <= 3*CELLS:
            # Freeze a at the right endpoint for both the trial and the
            # cap estimate.
            a = aperture(2*high)
            trial = trial_bound(a, high, basis)
            check(trial < -Q(1,100), f"right aperture trial failed in cell {i}")
            trials.append((trial, i))
            v, d = cap_moments(a)
            bound = r*(v+c*(d-14*v))
        else:
            check(r == 0, f"constant mode requires support in cell {i}")
            bound = Q(0)
        check(0 <= bound < Q(915,1000), f"support comparison failed in cell {i}")
        comparisons.append((bound, i))

    check(len(trials) == 750, "incomplete trial coverage")
    check(len(comparisons) == CELLS, "incomplete support coverage")
    # Check the maximizing cells and both rounded upper bounds.
    for name, values, cell, ceiling in (
        ("Trial at right aperture", trials, 121, -10792124581),
        ("Support comparison", comparisons, 306, 914264210010)
    ):
        value, i = max(values)
        check(i == cell, "unexpected maximizing cell")
        check(ceiling-1 < value*10**12 <= ceiling, "decimal enclosure failed")
        print(f"{name} <= {upper_decimal(value)}  "
              f"(maximal bound on s in [{i-1}/{CELLS}, {i}/{CELLS}])")
    print(f"PASS. Checked {CELLS} closed cells covering 0 < s < 1.")


if __name__ == "__main__":
    main()
\end{verbatim}
\endgroup
\clearpage

\medskip
\noindent\emph{Note on references.}
For \cite{ARO,BSS,Bucur,CW,DFW,DKK,TTV} the equation, theorem and page
numbers in the text refer to the linked preprints.

	\smallskip
\noindent\textbf{Declaration of AI usage.}
ChatGPT 6.3 Astra was used to help explore the proof.
ChatGPT also helped combine the arguments and edit the exposition.
The author takes full responsibility for the contents of the paper.


\begin{thebibliography}{99}

\bibitem{ARO}
N. Abatangelo and X. Ros-Oton,
\href{https://doi.org/10.1016/j.aim.2019.106931}{\emph{Obstacle problems
for integro-differential operators: higher regularity of free boundaries}},
Adv. Math. \textbf{360} (2020), 106931.
\href{https://arxiv.org/abs/1909.10339}{arXiv:1909.10339}.

\bibitem{AC}
H. W. Alt and L. A. Caffarelli,
\href{https://doi.org/10.1515/crll.1981.325.105}{\emph{Existence and
regularity for a minimum problem with free boundary}},
J. Reine Angew. Math. \textbf{325} (1981), 105--144.

\bibitem{BSS}
K. Bogdan, B. Siudeja and A. St\'os,
\href{https://arxiv.org/abs/1403.6581}{\emph{Martin kernel for fractional Laplacian in narrow cones}},
arXiv:1403.6581.

\bibitem{Bucur}
C. Bucur,
\href{https://doi.org/10.3934/cpaa.2016.15.657}{\emph{Some observations
on the Green function for the ball in the fractional Laplace framework}},
Commun. Pure Appl. Anal. \textbf{15} (2016), no.~2, 657--699.
Preprint version, \href{https://arxiv.org/abs/1502.06468}{arXiv:1502.06468}.

\bibitem{CJK}
L. A. Caffarelli, D. Jerison, and C. E. Kenig,
\href{https://doi.org/10.1090/conm/350/06339}{\emph{Global energy
minimizers for free boundary problems and full regularity in three
dimensions}}, in \emph{Noncompact problems at the intersection of
geometry, analysis, and topology}, Contemp. Math., vol.~350,
Amer. Math. Soc., Providence, RI, 2004, pp.~83--97.

\bibitem{CRS}
L. A. Caffarelli, J.-M. Roquejoffre, and Y. Sire,
\href{https://doi.org/10.4171/JEMS/226}{\emph{Variational problems
with free boundaries for the fractional Laplacian}},
J. Eur. Math. Soc. (JEMS) \textbf{12} (2010), no.~5, 1151--1179.

\bibitem{CS}
L. Caffarelli and L. Silvestre,
\href{https://doi.org/10.1080/03605300600987306}{\emph{An extension
problem related to the fractional Laplacian}}, Comm. Partial Differential
Equations \textbf{32} (2007), no.~7--9, 1245--1260.

\bibitem{CW}
H. Chen and T. Weth,
\href{https://doi.org/10.1090/tran/8443}{\emph{The Poisson problem for the fractional Hardy operator:
distributional identities and singular solutions}},
Trans. Amer. Math. Soc. \textbf{374} (2021), 6881--6925.
\href{https://arxiv.org/abs/2009.10957}{arXiv:2009.10957}.

\bibitem{DJ}
D. De Silva and D. Jerison,
\href{https://doi.org/10.1515/CRELLE.2009.074}{\emph{A singular energy
minimizing free boundary}}, J. Reine Angew. Math. \textbf{635} (2009),
1--21.

\bibitem{DR}
D. De Silva and J.-M. Roquejoffre,
\href{https://doi.org/10.1016/j.anihpc.2011.11.003}{\emph{Regularity in
a one-phase free boundary problem for the fractional Laplacian}},
Ann. Inst. H. Poincar\'e Anal. Non Lin\'eaire \textbf{29} (2012),
no.~3, 335--367.

\bibitem{DSflat}
D. De Silva and O. Savin,
\href{https://doi.org/10.1016/j.jde.2012.06.021}{\emph{$C^{2,\alpha}$
regularity of flat free boundaries for the thin one-phase problem}},
J. Differential Equations \textbf{253} (2012), no.~8, 2420--2459.

\bibitem{DSlips}
D. De Silva and O. Savin,
\href{https://doi.org/10.4171/JEMS/531}{\emph{Regularity of Lipschitz
free boundaries for the thin one-phase problem}}, J. Eur. Math. Soc.
(JEMS) \textbf{17} (2015), no.~6, 1293--1326.

\bibitem{DSS}
D. De Silva, O. Savin, and Y. Sire,
\href{https://www.math.sinica.edu.tw/bulletins/20141/2014106.pdf}{\emph{A
one-phase problem for the fractional Laplacian: regularity of flat
free boundaries}}, Bull. Inst. Math. Acad. Sin. (N.S.) \textbf{9}
(2014), no.~1, 111--145.

\bibitem{DFW}
S. M. Djitte, M. M. Fall, and T. Weth,
\href{https://doi.org/10.1515/acv-2022-0003}{\emph{A generalized fractional
Pohozaev identity and applications}}, Adv. Calc. Var. \textbf{17}
(2024), no.~1, 237--253.
\href{https://arxiv.org/abs/2112.10653}{arXiv:2112.10653}.

\bibitem{DKK}
B. Dyda, A. Kuznetsov and M. Kwa\'snicki,
\href{https://doi.org/10.1007/s00365-016-9336-4}{\emph{Fractional Laplace operator and Meijer $G$-function}},
Constr. Approx. \textbf{45} (2017), 427--448.
\href{https://arxiv.org/abs/1509.08529}{arXiv:1509.08529}.

\bibitem{EKPSS}
M. Engelstein, A. Kauranen, M. Prats, G. Sakellaris, and Y. Sire,
\href{https://doi.org/10.1002/cpa.22011}{\emph{Minimizers for the thin
one-phase free boundary problem}}, Comm. Pure Appl. Math.
\textbf{74} (2021), no.~9, 1971--2022.

\bibitem{FRRO}
X. Fern\'andez-Real and X. Ros-Oton,
\href{https://doi.org/10.1353/ajm.2024.a928321}{\emph{Stable cones
in the thin one-phase problem}}, Amer. J. Math. \textbf{146} (2024),
no.~3, 631--685.

\bibitem{FTW}
B. Firester, R. Tsiamis, and Y. Wang,
\href{https://arxiv.org/abs/2601.16966}{\emph{Stability inequalities
for one-phase cones}}, preprint, arXiv:2601.16966 (2026).

\bibitem{HIK}
S. Hasegawa, N. Ikoma and T. Kawakami,
\href{https://doi.org/10.3934/cpaa.2021033}{\emph{On weak solutions
to a fractional Hardy--H\'enon equation: Part I: Nonexistence}},
Commun. Pure Appl. Anal. \textbf{20} (2021), no.~4, 1559--1600.

\bibitem{JS}
D. Jerison and O. Savin,
\href{https://doi.org/10.1007/s00039-015-0335-6}{\emph{Some remarks
on stability of cones for the one-phase free boundary problem}},
Geom. Funct. Anal. \textbf{25} (2015), no.~4, 1240--1257.

\bibitem{DLMF}
NIST Digital Library of Mathematical Functions,
\href{https://dlmf.nist.gov/18.3#T1}{Table~18.3.1} and
\href{https://dlmf.nist.gov/18.9#T1}{Table~18.9.1}, Chapter~18,
\emph{Orthogonal polynomials}.

\bibitem{RW}
X. Ros-Oton and M. Weidner,
\href{https://arxiv.org/abs/2403.07793}{\emph{Optimal regularity for
nonlocal elliptic equations and free boundary problems}},
arXiv:2403.07793 (2024).

\bibitem{TTV}
S. Terracini, G. Tortone, and S. Vita,
\href{https://msp.org/apde/2018/11-7/apde-v11-n7-p03-s.pdf}{\emph{On
$s$-harmonic functions on cones}}, Anal. PDE \textbf{11} (2018),
no.~7, 1653--1691.
\href{https://arxiv.org/abs/1705.03717}{arXiv:1705.03717}.

\end{thebibliography}
\end{document}